\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.12in,top=1.04in,bottom=1.07in,headheight=15pt,headsep=16pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{booktabs,enumitem,xcolor}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true,bookmarksopen=false]{hyperref}
\definecolor{ink}{RGB}{23,64,100}
\hypersetup{pdftitle={The Bollobás–Eldridge–Catlin conjecture for all sufficiently large orders},pdfauthor={Peiwei Wu and Qian Peng},pdfsubject={Extremal graph theory and graph packing}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\DeclareMathOperator{\avg}{avg}
\newcommand{\secref}[1]{Section~\ref{sec:#1}}
\newcommand{\appref}[1]{Appendix~\ref{sec:#1}}

\setlist{leftmargin=1.8em,itemsep=2pt,parsep=1pt,topsep=4pt}
\hypersetup{bookmarksdepth=3}
\title{\bfseries The Bollobás--Eldridge--Catlin conjecture\\ for all sufficiently large orders}
\author{Peiwei Wu and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 26, 2026}
\begin{document}
\maketitle

\begin{abstract}
We prove that for all sufficiently large \(n\), any two simple graphs of order \(n\) with maximum degrees \(a,b\) pack whenever \((a+1)(b+1)\le n+1\).
A packing is a bijection taking edges of the first graph to nonedges of the second.
For every pair of integers \(0\le a,b<n\) violating the bound, disjoint unions of cliques give a counterexample with these maximum degrees.
Our proof is self-contained.
When both degrees are large, with no restriction on their ratio, repeated exclusions reduce the problem to arranging dense parts in an array.
We prescribe class sizes while controlling the demands of the remaining vertices.
For one fixed positive degree bound, we give a recursive order threshold using a clique tiling with a parity correction or a balanced assignment to regular pairs.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let \(A\) and \(B\) be simple graphs of order \(n\).
A \emph{packing} is a bijection \(\pi:V(A)\to V(B)\) such that
\(xy\in E(A)\) implies \(\pi(x)\pi(y)\notin E(B)\).
Equivalently, \(A\) embeds in the complement of \(B\).
Bollobás and Eldridge~\cite{BE} and Catlin~\cite{Cat} conjectured that
\((\Delta(A)+1)(\Delta(B)+1)\le n+1\) suffices. See also Catlin~\cite{Cat74} and the historical account in~\cite[Conjecture~2.7]{Survey}.
We first give a uniform result for large degree bounds.

\begin{theorem}[Large degree bounds]\label{thm:main}
There is an absolute constant \(D_0\) such that if integers \(a,b,n\) satisfy
\[
       \min\{a,b\}\ge D_0,\qquad (a+1)(b+1)\le n+1,
\]
then any two simple graphs \(A,B\) of order \(n\) with \(\Delta(A)\le a\) and \(\Delta(B)\le b\) pack.
\end{theorem}

The ratio of the bounds is unrestricted.
For fixed \(a\ge1\), Theorem~\ref{thm:fixed} gives a recursive order threshold \(n_*(a)\) independent of \(b\).
Together these give our main conclusion.

\begin{theorem}[All sufficiently large orders]\label{thm:orders}
There is an absolute integer \(n_0\) such that for all \(n\ge n_0\) and all simple graphs \(A,B\) of order \(n\),
\[
  (\Delta(A)+1)(\Delta(B)+1)\le n+1
  \quad\Longrightarrow\quad A\text{ and }B\text{ pack}.
\]
\end{theorem}

\clearpage
\begin{proof}[Proof of Theorem~\ref{thm:orders}]
Put
\[
 D=\max\{2,\lceil D_0\rceil\},\qquad
 n_0=\max_{1\le i<D} n_*(i).
\]
Write \(a\le b\) for the two actual maximum degrees, interchanging the graphs if necessary.
The inverse of a packing packs the graphs in the other order.
If \(a=0\), any bijection works.
If \(1\le a<D\), then \(n\ge n_*(a)\), so Theorem~\ref{thm:fixed} applies with the original product bound unchanged.
If \(a\ge D\), both degrees meet the hypothesis of Theorem~\ref{thm:main}.
\end{proof}

This choice of \(n_0\) requires no monotonicity of \(n_*(i)\).
We obtain no numerical value for \(D_0\) or \(n_0\), and we leave the remaining finite orders open.

\begingroup
\makeatletter
\renewcommand*\l@section[2]{\addvspace{4.5pt}\@dottedtocline{1}{0pt}{2.3em}{#1}{#2}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\subsection{The endpoint and earlier bounds}\label{sec:history}

Put \(P=a+1\) and \(Q=b+1\).
The switching argument of Catlin and of Sauer and Spencer~\cite{Cat,SS} gives packing for \(2ab<n\).
Aigner and Brandt~\cite{AB} settled the case of maximum degree at most two on one side.
Csaba, Shokoufandeh and Szemerédi~\cite{CSS} proved the case of maximum degree three for large orders.
Kaul, Kostochka and Yu~\cite{KKY} proved sufficiency of \(PQ\le0.6n+1\) when both maximum degrees are at least \(300\).
Kun announced a large-order solution in 2009~\cite{Kun}, as recorded by Kim and Liu~\cite[p.~2]{KL}.

For one bounded maximum degree the exact large-order conclusion is already known from Lin and Yang~\cite[Theorem~1.1]{LY} and Kim and Liu~\cite[Theorem~1.3]{KL}.
Our proof in Sections~\ref{sec:fixed}--\ref{sec:embed} gives the order bound by a finite recursion.
The split according to the number of vertices outside complete components, the sparse parts and the matching obstruction have close counterparts in Part~I of~\cite{KL}.
For the underlying extremal argument for clique factors see Gan, Han and Hu~\cite{GHH}.
The movable vertices, perturbation of weights, two roles of an induced three-vertex path and truncation by distance are closely related to Section~3 of~\cite{LY}.
Here each vertex perturbs the prices independently and draws uniformly from several of the cheapest permissible classes.
At the first critical price cut we compare two orders at a path endpoint.
We give the full spanning embedding argument.
Neither bounded-degree theorem is needed as an input.

Kim and Liu~\cite[Theorem~1.4]{KL} prove that \(ab\le(1-\varepsilon)n\) suffices when both degrees are sufficiently large in terms of fixed \(\varepsilon>0\).
Kang, Kim and Zhang~\cite[Theorem~1.4]{KKZ} give the general bound \(ab\le (1-\min(a,b)^{-1/100})n\) for sufficiently large minimum of the two maximum degrees.
At \(n=PQ-1\), however, \(1-ab/n=(a+b)/n\), on the scale of \(1/a+1/b\).
Theorem~\ref{thm:main} reaches this point even when one degree grows more slowly than every positive power of the other.
Substituting this varying slack into a fixed-parameter result would require uniform control of the degree threshold.

The bound is necessary for a guarantee at each pair of maximum degrees.
Indeed, let \(1\le P,Q\le n\) and \(n\le PQ-2\).
Form \(A\) from as many disjoint \(K_P\)'s as possible and a clique on any remaining vertices, and form \(B\) likewise with \(Q\).
Their maximum degrees are exactly \(P-1,Q-1\).
If \(n\le(P-1)Q\), a full clique of \(A\) cannot meet \(P\) distinct components of \(B\).
The transposed argument applies if \(n\le(Q-1)P\).
Otherwise write \(n=PQ-h\), where \(2\le h<\min(P,Q)\).
Each of the \(Q-1\) full cliques of \(A\) must use one vertex of every component of \(B\), but its shortest component has only \(Q-h\) vertices.
At \(h=2\) this is the classical short-clique example~\cite[Example~2.8]{Survey}.
For the more general question of which individual unions of cliques pack with every graph of a given degree bound, see Kim and Xiang~\cite[Theorem~1.1 and Corollary~1.4]{KX}.

We also recall the parity example in \cite[Section~14.1]{KL}, cf.~\cite[Examples 2.8--2.9]{Survey}. Take \(P\ge 3\) and even \(Q\ge4\) and put
\[
  A=(Q-1)K_P\sqcup(P-2)K_1,\qquad
  B=K_{Q-1,Q-1}\sqcup(P-2)K_Q .
\]
Both graphs have \(PQ-2\) vertices.
Each full clique of \(A\) must use at least two vertices of the bipartite component of \(B\), since it can use at most one from each \(K_Q\).
Counting forces exactly two from that component, on the same side, for every clique.
This would partition each side of odd size into pairs.
The same parity obstruction will arise in choosing the class sizes in \appref{margins}.

The short-clique example and Theorem~\ref{thm:main} together give the exact threshold in the all-orders question of Kim and Liu~\cite[Section~14.3]{KL}.
For \(0<\varepsilon<1\) let \(D_*(\varepsilon)\) be the least positive integer such that, for every order
\(n\), two graphs with actual maximum degrees \(a,b\ge D_*(\varepsilon)\) and \(ab\le(1-\varepsilon)n\)
pack.

\begin{corollary}\label{cor:slack}
For all sufficiently small \(\varepsilon>0\),
\[
 D_*(\varepsilon)=
 \left\lfloor\frac{1-\varepsilon+\sqrt{(1-\varepsilon)(1-2\varepsilon)}}{\varepsilon}\right\rfloor+1
 =\frac{2}{\varepsilon}+O(1).
\]
\end{corollary}
\begin{proof}
Set \(R(a,b)=(a+b-1)/(ab+a+b-1)\).
It decreases in each argument for \(a,b>1\), as \(R/(1-R)=1/a+1/b-1/(ab)\).
Let \(d\) be the least integer at least two satisfying \(R(d,d)<\varepsilon\).
For sufficiently small \(\varepsilon\), we have \(d\ge D_0\).
If \(a,b\ge d\), \(ab\le(1-\varepsilon)n\) and \(n\le ab+a+b-1\), then
\[
  \varepsilon\le 1-ab/n\le R(a,b)\le R(d,d)<\varepsilon.
\]
Thus Theorem~\ref{thm:main} applies.
Conversely, at \(a=b=d-1\) the short-clique example has \(1-ab/n=R(d-1,d-1)\ge\varepsilon\).
Hence \(D_*(\varepsilon)=d\).
Solving \(\varepsilon d^2-2(1-\varepsilon)d+1-\varepsilon>0\) gives the stated rounding, including the case of an integral larger root.
\end{proof}

In this lower bound the order of the short-clique example depends on \(\varepsilon\).
Allowing the minimum order to depend on \(\varepsilon\) changes the question, as in \cite[Section~14.2]{KL}.

\subsection{Where the difficulty lies}\label{sec:guide}

Imagine first that \(A\) consists of \(Q\) cliques of size \(P\) and \(B\) of \(P\) cliques of size \(Q\).
Their packing is a rectangular array, one vertex per cell.
Shorten one clique in each graph by one and delete the corresponding corner.
For general graphs near this example, even deciding which cells should be empty is less immediate. A row
longer than \(P\) needs a pair of nonadjacent vertices in one column.
Other vertices may have no natural row.
They have to be assigned to columns in numbers that depend on the holes and pairs on both sides.

To see why approximate structure alone is insufficient, start with two full columns.
Delete a \(d\)-regular graph inside each and join them by a \(d\)-regular bipartite graph.
If both columns are retained, the cost of their interaction is \(d/Q\).
If only one is retained, each of the \(Q\) outside vertices in the other column makes a demand of \(d/Q\) on it.
These demands can add up to \(d\) if concentrated in one row.
They must be controlled at the rows actually chosen. A family of such examples at many scales is given in \secref{examples}.

Davis~\cite[Section~5 and the main theorem]{Davis} gives a triangle stability result that already implies the reduction to one graph with
vanishing average neighborhood defect in a growing sequence of counterexamples.
Davis also studies grids with prescribed parts and capacities~\cite{DavisGrid,DavisPairs}.
We give a self-contained reduction in \appref{reduction}.
The rest of the proof starts with arbitrary graphs, extracts the parts, and controls both kinds of
interaction even when one remainder occupies a positive fraction of its graph.

\paragraph{The large-degree argument.}
\secref{extract} separates the two types of weights. \secref{targets} states the coloring requirements and
explains the integer constraints proved in \appref{margins}.
For bounded class sizes, we construct independent sets with exact marginal probabilities and then permute the classes (\secref{bounded} and \appref{tilings}).
For large classes, we split the color set while preserving the required totals.
We describe the last coloring step first in \secref{terminal}, then verify its hypotheses in
\secref{propagate} and Appendices~\ref{sec:plain} and~\ref{sec:board}.
The extra placement needed when only one remainder is small is treated in \secref{mixed} and
\appref{sparse}. \secref{finish} constructs the final bijection and completes the proof of
Theorem~\ref{thm:main}.

\paragraph{The fixed-degree argument.}
Write \(r=a+1\) for the fixed number of colors.
A copy of \(K_r\) in a graph of maximum degree \(a\) is a whole component.
When such components cover almost all vertices, \secref{few} arranges them in rows.
A sparse part of the host may require a row to take two vertices there, or none.
The one-vertex difference between \(rP\) and \(rP-1\), now with \(P=\lfloor(n+1)/r\rfloor\), determines where a short color class can go.
In the other case many vertices have a missing edge in their neighborhood or have lower degree.
In \secref{prices} this gives enough freedom to balance an assignment to dense regular pairs.
\secref{embed} turns the assignment into a bijection.

The two arguments share the tiling lemma of \appref{tilings}.
We include proofs of equitable coloring~\cite{HS}, Hall's criterion~\cite{Hall} and the fixed point theorem~\cite{Brouwer} in \appref{classical}.
For equitable coloring we follow DeBiasio's cut proof~\cite[Section~2]{DB}.

\subsection{Notation}\label{sec:notation}
Write \([m]=\{1,\ldots,m\}\), \(N_G(v)\) for the open neighborhood and \(N_G[v]=N_G(v)\cup\{v\}\).
For a set \(U\), \(N_G(U)\) is the union of the open neighborhoods of its members.
We use \(e(G)\) for the edge count, \(e_G(U)=e(G[U])\), \(e_G(U,V)\) for the number of edges between disjoint sets, and \(d_G(v)\) for degree.
We omit subscripts when the graph is specified.
Write \(z_+=\max(z,0)\), \((z)_j=z(z-1)\cdots(z-j+1)\), and use \(x\pm y\) for a quantity in \([x-y,x+y]\).
All logarithms are natural unless a base is specified. A balanced list of integer counts has entries differing by at most one.

For a graph \(G\) of order \(n\) with a positive degree bound \(D\), put
\[
 w_{G,D}(v)=1-\frac{2e(G[N_G(v)])}{D^2},\qquad
 W_{G,D}=\frac1n\sum_{v\in V(G)} w_{G,D}(v).
\]
We call these the neighborhood defect and the mean defect.
Thus \(1-W_{G,D}\) is six times the triangle count divided by \(nD^2\).
For \(A,B\) use \(w_A,W_A,w_B,W_B\) with bounds \(a,b\), even if the actual degrees are smaller. A claim
about the transposed construction interchanges the graphs and all their row and column data.

\section{Reduction and extraction of dense parts}\label{sec:extract}

\subsection{Two possible limits}\label{sec:reducer}
For the large-degree argument we return to \(P=a+1\) and \(Q=b+1\).
Suppose Theorem~\ref{thm:main} fails.
There is a sequence of counterexamples with \(\min(a,b)\to\infty\).
We use the two assertions of Proposition~\ref{prop:reduction} in \appref{reduction}.
The first rules out \(ab/n\le1-\varepsilon\) for any fixed \(\varepsilon>0\).
The second rules out
\[
 \Omega=\min\{\min_x w_A(x)+W_B,\ \min_y w_B(y)+W_A\}\ge\rho
\]
for any fixed \(\rho>0\) when \(ab/n\le1\).
In particular two mean defects bounded away from zero suffice for this second assertion.
Since \(ab<n\) and \(PQ/ab\to1\), we have \(n\sim PQ\).
As \(\Omega\ge\min(W_A,W_B)\), after passing to a subsequence and interchanging the graphs if necessary, \(W_A\to0\).
There are two cases.
\begin{itemize}
\item In the \emph{small case}, \(W_B\to0\).
\item In the \emph{mixed case}, \(W_B\ge\omega\) for some fixed \(\omega>0\).
\end{itemize}
Throughout the array construction \(C_1,\ldots,C_p\) denote disjoint dense parts of \(A\), called row cores, with remainder \(R\).
The column cores of \(B\) are \(D_1,\ldots,D_q\), with remainder \(S\).
We first describe how parameters for these parts are chosen.

Write \(s_A,s_B\) for the two extraction scales, \(s\) for the active one.
Use a small dyadic number \(t\), eventually tending to zero.
The scales on the two sides will be \(s=t\) or \(s=t^\kappa,\ \kappa=10^{10}\).
Limits in graph order at fixed scales come first.
All powers below are fixed, including powers of \(\kappa\).
Pass to subsequences for all fixed-scale choices.
More explicitly, take \(t_j=2^{-j}\).
For each \(j\) we may use a separate subsequence of the original failing sequence.
At the end choose one sufficiently late pair on each such subsequence.
The only simultaneous requirements at that selection are finitely many inequalities for that \(j\), and the limits \(p/Q,q/P\to1\) when both sides are small.
These ratios are used in the cut proof in \appref{margins}. A quantity called negligible in order tends to
zero at fixed scales, uniformly in the indicated indices.
We can always make finitely many such terms smaller than any prescribed positive function of \(t\) before taking a diagonal.
All other small errors are bounded explicitly in \(t\).

The parameters are
\begin{equation*}
 \begin{gathered}\delta_B=t^{1/10000},\quad\delta_A=t^{1/2000},\quad \tau=t^{1/200},\quad\theta=t^{1/50},\\
 \quad \sigma=t^{1/20000},\quad L(s)=\lceil s^{-100000}\rceil,\quad H_0(s)=L(s)^{10000}.\end{gathered}
\end{equation*}
Use \(\delta\) for the current side.
In the small case use \(t^{1/10000}\) for both \(\delta_A,\delta_B\) throughout extraction and re-extraction.
In the mixed case keep the two displayed values.
In particular \(s^{1/4}<\theta<\tau<\delta_A\le\delta_B<\sigma\).
The exponents separate the tolerances needed for the two colorings.
Constants may depend on \(\omega\) in the mixed case.

\subsection{Closed neighborhoods and the coarse partition}\label{sec:coarse}

For the row construction abbreviate \(N_A\) to \(N\) and \(w_A\) to \(w\). For \(U=N[v]\), counting the edges inside \(U\) gives
\begin{equation}
  \sum_{z\in U}(P-|N[z]\cap U|)
   =(w(v)-1/(P-1))(P-1)^2-(P-3)(P-|U|).                    \label{eq:closed}
\end{equation}
Indeed the left side is \(|U|(P-1)-2(|U|-1)-2e(A[N(v)])\).
It dominates the number of edges leaving \(U\) since \(|N[z]|\le P\) for all \(z\).
If \(w(v)\le r\), then \(|U|\ge (1-2r)P\) and at most \(\sqrt r P\) of its members have fewer than \((1-\sqrt r)P\) closed neighbors there.
Two such neighborhoods meeting in at least \(P/3\) have intersection at least \((1-2\sqrt r)P\) for small \(r\), by a member passing both tests.

The coarse picture at \(\rho_0=10^{-12}\) can be obtained by taking centers with \(w\le\rho_0\) and
separating their closed neighborhoods at intersection \(P/3\) as follows.
Two low centers are equivalent when their closed neighborhoods meet in at least \(P/3\) vertices.
Transitivity follows from the stronger intersection estimate and the triangle inequality for set differences.
Choose a minimum-defect representative from each class.
In the coarse part take vertices with at least \(2P/3\) closed neighbors in the center neighborhood \(U\).
These sets are disjoint (a common member forces intersection at least \(P/3\)) and cover all the low centers.
For a low center \(x\) assigned to \(U\), \(|N[x]\setminus U|\le 2\sqrt{\rho_0}P\).
Each neighbor outside the coarse part has fewer than \((2/3+2\sqrt{\rho_0})P\) closed neighbors in \(N[x]\).
Write \(d_{\rm ext}(x)\) for the degree outside the part under consideration.
Thus \eqref{eq:closed} at \(x\) gives \(w(x)\ge d_{\rm ext}(x)/(4P)\).
This estimate concerns the coarse part.
It would be unsafe to use it after arbitrary trimming.

\subsection{Cores at the working scale}\label{sec:clean}

We split the low centers into clean ones \(w\le s\) and intermediate ones \(s<w\le\rho_0\).
Only the former demand a core.
Within each coarse neighborhood class containing a clean center use a representative of minimum \(w\), and use its closed neighborhood \(U\).
Equivalently choose the clean centers greedily in increasing order with the same intersection rule.
The intersection estimate just used makes the equivalence immediate by the triangle inequality for set differences.
Take
\begin{equation*}
 C_i=\{x: |N[x]\cap U|\ge(1-\delta/4)P\}.
\end{equation*}
All clean centers are covered, since \(2\sqrt s<\delta/4\).
The cores are disjoint by the coarse partition.
Other vertices including intermediate ones can be absorbed in these cores.
Leave all remaining vertices in \(R\).
At fixed \(s\), \eqref{eq:closed} gives
\begin{equation*}
 \big||C_i|-P\big|\le O(s/\delta)P,\quad
 \sum_{u\in C_i}d_{\rm ext}(u)\le O(s/\delta)P^2,\quad
 \max_{u\in C_i}d_{\rm ext}(u)\le\delta P.
\end{equation*}
Indeed the losses from \(U\) are at most \(4sP/\delta\), the additions at most \(2sP\).
Each outside vertex has fewer than \((1-\delta/5)P\) neighbors in any one core for small \(t\).
Every retained member has \(w=O(\delta)\) by the missing edges in \(U\).
We use \(D_j\) for the transposed construction in \(B\), with \(Q\) in place of \(P\).
Empty sums are zero, and tests with empty support can be omitted.
The estimates are vacuous on a side with no cores.

\subsection{Pairs, singleton objects and their demands}\label{sec:objects}

Put
\begin{equation*}
 |C_i|=P+x_i-d_i,\quad |D_j|=Q+y_j-f_j,\qquad
 x_i d_i=y_j f_j=0
\end{equation*}
with nonnegative deviations.
In \(C_i\) select \(x_i\) disjoint nonedges.
The complement of the induced graph has minimum degree at least \(x_i\) when \(x_i>0\).
If a maximum matching leaves two vertices exposed, their degree sum is at most twice the matching size by the absence of an augmenting path of length three.
With at most one vertex exposed the size is sufficient since \(x_i<P/2\).
Select \(y_j\) pairs similarly.

Let \(X\) consist of the vertices of \(R\) as singletons and the selected pairs in the rows.
Define \(Y\) from \(S\) and the selected pairs in the columns.
For \(x\in X\) let \(U_x\) denote its set of one or two vertices.
Write
\begin{equation*}
 A_i(x)=|N_A(U_x)\cap C_i|/P
\end{equation*}
using a union of open neighborhoods, except that a pair has entry \emph{one} at its own row.
Write \(B_j(y)\) on the other side.
This marker bounds the normalized contribution of each endpoint separately.
The sum over both endpoints uses the bound \(2P\) in a row and \(2Q\) in a column.
We never bound the union at the own core of a pair by the marker times the line size.

For the entry totals, endpoints outside a row charge its boundary edges only once.
Its own markers add at most the number of pairs there. A pair in a different row has entry at most
\(2\delta\) and a singleton at most \(1-\delta/5\) by the membership cutoff.
The own marker together with the two endpoints' exterior contributions costs at most \(1+2\delta\).
The exterior and size estimates hold with \(s^{0.95}\) replacing \(O(s/\delta)\).
Call a core member ordinary if its exterior degree is at most \(t^{0.2}P\), otherwise a satellite.
The satellite fraction is at most \(t^{0.7}\).
Before adding edges, two different objects are adjacent if an edge of the original graph joins their endpoint sets. A pair has no internal edge.

On a side of vanishing mean defect, the remainder, total size errors and number of pair endpoints are \(o(n)\) even at fixed scale.
Indeed \(|R|\le nW_A/s_A\) on the row side.
For the errors use \eqref{eq:closed} with the actual least defect in each core class.
Each representative has at least \(P/2\) vertices in its coarse part, all of defect at least that of the representative.
Indeed a vertex of smaller defect there would itself be a clean center of the same class.
The coarse parts are disjoint.
Thus \(P\) times the sum of the representative defects is at most \(2nW_A\), and using the actual defects in the loss and addition bounds gives the assertion.
Thus \(p=\#\{C_i\}\sim Q\), and \(q=\#\{D_j\}\sim P\) when both sides are small.

\subsection{Two kinds of boundary}\label{sec:boundary}

Separate the two boundaries.
Denote by \(s_A,s_B\) the scales used for rows and columns.
On the column side put \(\mathcal W_{jl}=e(D_j,D_l)/Q^2\) off the diagonal, zero on it, reserving \(W_B\) for mean defect.
This matrix has row sums at most \(s_B^{0.95}\).
The weights to \(S\), together with incidences at other paired endpoints and own markers, satisfy
\begin{equation*}
 \sum_y B_j(y)\le s_B^{0.9}Q,\qquad \sum_j B_j(y)\le2 .
\end{equation*}
For example, in a dyadic band \((b,2b]\) of the first boundary the number of other columns per column is at most \(s_B^{0.95}/b\).
In the same band of the second it is at most \(s_B^{0.9}Q/b\) objects per column.
We treat these weights differently.
On the second boundary join all objects of weight at least \(u=s_B^{1/4}\) in the same column into a clique.
Leave the lower bands as weighted tests, including arbitrarily small weights.
On the first boundary use neighbor tests at the actual assigned colors.
In the bounded construction we test the tail below an inverse polynomial by weighted permutations and the rest by multiplicity.
In the large construction we test the full first boundary, peeling by coefficient size.

For concreteness index bands by \(2^{-r-1}<b'\le 2^{-r}\), for an actual weight \(b'\).
At the split \(s_B^{1/4}\) separate the two portions of a straddling band.
On the object boundary the joined bands consume at most \(s_B^{0.9}/s_B^{1/4}\) times \(Q\) neighbors per
column, and one object participates in at most \(2/s_B^{1/4}\) of those cliques.
For the other bands the estimates use the total weight and a bound on the individual weight.
The certificate thresholds below allocate a summable share proportional to \((r+1)^{-2}\) after rescaling by the applicable maximum.
Thus one never adds a constant error per occupied dyadic level.

In particular an intact pair of full blocks with \(d\) crossing neighbors per member contributes \(d/Q\) to the first boundary and nothing to the second.
There is no multiplication of all its incidences by a terminal palette size.

Write \(G_X,G_Y\) for the graphs of actual object adjacencies together with the indicated joins on each side.
The joins use the degree saved by removing core neighbors from objects with large entries.
With \(s=s_A\), \(G_X\) has maximum degree at most \(P-1\). A joined singleton loses at least
\(s^{1/4}P-2s^{0.95}P\) original neighbors from one core, and the extra degree is at most
\(2s^{0.9-1/2}P\).
Singletons with entry at least \(\theta\) have degree at most \((1-\theta/2)P\), and pairs have degree at most \(2\delta P+2s^{0.95}P+2s^{0.4}P\).
In particular
\begin{equation*}
             w_{G_X,P-1}(x)\ge s^2\qquad(x\in X).
\end{equation*}
Indeed all pairs and all singletons incident with a join have degree at most \((1-s^{1/4}/3)P\), for small \(t\) and large order.
They cannot be a center of defect below \(s^2\).
For any other such center, summing degree deficiencies inside its neighborhood shows there are at most \(O(s^{2-1/4})P\) such neighbors.
Delete them.
All surviving edges and center incidences are original singleton edges.
They witness original defect at most \(s^2+O(s^{2-1/4})<s\), which would have put the center into a core.
The same proof applies to \(G_Y\).
The assertions on \(Y\) persist after deleting any subset of singleton objects.
The interrow matrix is \(\mathcal V_{il}=e_A(C_i,C_l)/P^2\) for \(i\ne l\), with zero diagonal.

\section{Coloring requirements and integer capacities}\label{sec:targets}

Think of a cell \((i,j)\in[p]\times[q]\) as a prospective match between the two cores. A \emph{hole}
suppresses one such match. A pair in a row can occupy two places in one column because its endpoints are
nonadjacent.
We refer to this use of a cell as a \emph{double}. A singleton outside the rows needs one place in a column, with no row specified.
The precise cancellation of a double with a hole is described in \secref{positions}.

Write \(\chi_X:X\to[q]\) for the column labels of the row-side objects, \(\chi_Y:Y\to[p]\) for the row
labels on the other side, with integer counts \(h_j,g_i\), respectively.
In the mixed case we also use temporary column labels on \(X\), whose endpoints will be placed directly in
\(S\). A \emph{board} is a set of forbidden object--label assignments. A position with exactly one free
end is called private.
The degree scale \(N\) of a side is \(P\) for \(X\) and \(Q\) for \(Y\).
The number of its labels, including temporary ones, is \(N+o(N)\).

The table records the contribution of each surviving position to the two free populations. A double
occupies a single cell and gives two private positions. A singleton uses a place on only one line.
\begin{center}
\small
\begin{tabular}{@{}lrrl@{}}
\toprule
Configuration & Free in row & Free in column & Specified vertices \\
\midrule
Ordinary cell & 1 & 1 & None \\
Hole & 0 & 0 & None \\
Row double & 0 & 2 & A nonedge of \(C_i\) \\
Column double & 2 & 0 & A nonedge of \(D_j\) \\
Singleton of \(X\) & 0 & 1 & A vertex of \(R\) \\
Singleton of \(Y\) & 1 & 0 & A vertex of \(S\) \\
\bottomrule
\end{tabular}
\end{center}
When a hole and a double coincide we remove both, free the two specified vertices and use an ordinary cell.
The table then applies to the remaining configurations.

\subsection{Loads and marks}\label{sec:loads}
We will construct colorings meeting three requirements. The neighbor relation is that of the object graph including the added clique edges.

\begin{itemize}

\item Color properly, with the specified counts.
For each core and color, entries \emph{below} \(s^{1/4}\) in that color have sum at most \(t^{0.1}\).
There is at most one larger entry.
In particular the sum below \(\theta\) is at most \(2\theta\) and the entire load at most \(1+t^{0.1}\).
\item For each object \(x\), require
\begin{equation}
                   \sum_{z\sim x} \mathcal W_{\chi_X(x)\chi_X(z)}\le t^{0.1} .             \label{eq:neighbor}
\end{equation}
We impose this also on pairs that might later be canceled.
For temporary colors extend \(\mathcal W\) by zeros.
Use the transposed test on \(Y\), replacing \(\mathcal W\) by \(\mathcal V\) and \(\chi_X\) by \(\chi_Y\).
\item Mark \(i\) at \(x\) when \(A_i(x)\ge\theta\), and \(j\) at \(y\) when \(B_j(y)\ge\theta\).
Two opposite marks must avoid the same cell.
In symbols, \(\chi_Y(y)=i\) and \(\chi_X(x)=j\) cannot both hold for these marks.
Impose this by a board on the second coloring.
\end{itemize}

In the small case take both extractions first at \(t\).
If both object means (number divided by degree scale) have limits less than \(H_0(t)\), use the bounded construction on both.
Otherwise call one of the large sides \(Y\), interchanging graphs if necessary, keep it at \(t\), and extract \(X\) at \(t^\kappa\).
Use either construction on \(X\) according to the limit at its new scale. A mean whose limit is at least
\(H_0(s)\) is large, so for that construction the actual mean is at least \(H_0(s)/2\).
In the mixed case always take \(s_B=t,\ s_A=t^\kappa\).
Then \(Y\) is large, since \(W_B\ge \omega\) and the removed cores have defect \(O(\delta)\).
The fixed power \(\kappa\) ensures that the first coloring can meet the much smaller board budget of the second one.

\paragraph{Order of construction.}
For a bounded side the counts determine the sizes of the classes, with some labels fixed and the others assigned at the end.
On a large side the counts are fixed before splitting the labels.
In either case \(X\) is colored first.
Only then do we impose the forbidden assignments on \(Y\).
In the mixed case the temporary images are also chosen before coloring \(Y\).

\subsection{Integer margins when both remainders are small}\label{sec:counts}

For the small case let \(e_i\) and \(z_j\) be the numbers of holes in row \(i\) and column \(j\) before cancellation. Put
\begin{equation*}
 \begin{gathered}
 D=n-PQ\ge-1,\quad k=P-q,\quad l=Q-p,\quad M=D+kl,\\
 D_A=\sum d_i,\quad D_B=\sum f_j,\quad
 |X|=lq+M+D_A,\qquad |Y|=kp+M+D_B,\\
 a_i'=g_i-k,\qquad b_j'=h_j-l .
 \end{gathered}
\end{equation*}
The hole set must be simple, with at most one hole in any cell. The required margins and total \(H\) are
\begin{equation}
 e_i=d_i+a_i',\qquad z_j=f_j+b_j',\qquad
 H=\sum e_i=\sum z_j=M+D_A+D_B .                                  \label{eq:b4}
\end{equation}
For example, in row \(i\) the number of vertices needed is \(q-e_i+x_i+g_i=P+x_i-d_i\), counting a double
as an extra position and an outside vertex of \(Y\) as a separate position. A hole and a double at one
cell will cancel.

The rules and the proof that a zero--one hole matrix exists are given in \appref{margins}.
Counts are balanced except for forced short labels and a possible parity correction at class size two. A
forced label is one with a prescribed deficit relative to a balanced baseline.
An ordinary label may be chosen during the permutation of the classes.
In the bounded case the forced short labels are placed first.
If both sides are bounded, name the side with forced labels \(X\) and color it first.
If neither has forced labels, either can be first.
If \(Y\) is large, \(X\) goes first even if \(Y\) has short labels.
For clarity we give several details concerning the use of these rules.

When \(M<-1\), orient the transfer locally so that \(k=P-q=-K_0<0,\ l=Q-p>0,\ c_0=-M\le K_0l+1,\ D_B\ge K_0p+c_0\).
Write \(r_j\) for units transferred from column \(j\), with \(0\le r_j\le\min(f_j,l)\) and \(\sum_j r_j=c_0\).
We may choose this vector supported on \(o(q)\) labels even for large mean.
If at least \(\lceil c_0/l\rceil\) columns have \(f_j\ge l\), that many suffice.
Otherwise those columns contain at most \(K_0\max f_j\) deficiency, and the others have total at least \(K_0p/2+c_0\).
Taking the largest of the latter needs at most \(1+2qc_0/(K_0p)=o(q)\) more labels since \(l=o(Q)\).
For \(l\le2\) use distinct labels as proved in \secref{transfers}.

A forced count is \(l-r_j+b_j^*\), the other counts are \(l+b_j^*\), with \(b^*\) balanced of sum \(D_A\),
smaller values preferentially assigned to forced labels.
All counts outside the forced support differ by at most one.

A forced count is at most the least ordinary count.
The other possible short rule, for offset sum \(-1\), needs just one such label.
Positive offset exclusions when the ratio is below \(10^{-5}\) and the bounded matching repairs are as in \secref{repairs}.
The all-two repair involving an empty label is decided before choosing any nonempty forced class.

The cut inequality \eqref{eq:b6} requires maximum relative size errors tending to zero.
Apply it \emph{on the diagonal} after choosing the colorings, with the fixed small-ratio exclusion just
specified, and with the auxiliary \(M=0\) data for a transfer.
At fixed \(t\) the ratios \(p/Q,q/P\) tend to one and all means and signs can be decided by subsequences.
No diagonal rate for a tiling lemma is required. A parity change with exactly two vertices per color and
too few colors is permitted only as in \appref{margins}.
In the transferred case on the unforced opposite side, \(k<0\) so the singleton offset is still positive.
These are precisely the hypotheses of the signed cut argument.

\subsection{The board imposed by the first coloring}\label{sec:budget}

Write \(F_j\) for the number of \(Y\) objects marking \(j\) before any singleton deletions, \(M_*\) for the number marking at least one color.
In the bounded-bounded case put \(w_j=F_j/\max(Q,M_*)\).
If \(Y\) is large put \(w_j=F_j/|Y|\).
We require
\begin{equation}
 \sum_{x:\ i\text{ marked}} w_{\chi_X(x)}
 \le\begin{cases}t^{0.1}&\text{both bounded},\\
                   L(t)^{-1000}&Y\text{ large}.
    \end{cases}                                                   \label{eq:budget}
\end{equation}
The weights have sum at most \(2/\theta\) and maximum at most \(t^{0.9}/\theta\) or \(3t^{0.9}/(\theta H_0(t))\), respectively.
Use zero at temporary names.
For a fixed \(y\) the \(X\) classes at its marks forbid only \(o(Q)\) labels since each class has size \(o(Q)\) at fixed scales.
The number of objects forbidden at each label is bounded by \eqref{eq:budget} times the denominator.
For \(Y\) large we may additionally forbid a negligible fraction per vertex and per color, or at most
\(L(t)^{-900}\) of all objects per color and \(L(t)^{-900}\) of the colors at a vertex.
For bounded \(Y\) the extra board is not used.
The board for a fixed object is the union of the forbidden labels resulting from its marks.
In either case this upper bound is used before removing any temporary images.

In the mixed case write \(\alpha=\lim |S|/n\), \(\lambda=\lim (P-q)/P\) along a fixed-scale subsequence.
We will have \(\alpha\ge\omega/2\) and \(\lambda=\alpha+O(t^{0.95})\).
We use \(P\) balanced labels for \(X\), with \(P-q\) temporary names.
Their actual endpoints form a set \(Z\).
In addition to the conditions above we need \(\Delta(A[Z])\le(\lambda+O(t^{0.1})+o(1))P\).
After fixing their images \(b_z\in S\), delete the used singletons from \(Y\).
The precise board, counts and additional input estimates for the remaining \(Y\) are given in \secref{ycounts} and \secref{private}.
This order of choices will be used even though we establish the coloring estimates first.

\section{Colorings with bounded mean class size}\label{sec:bounded}

Here \(N\) is the degree scale, \(m\sim N\) the number of labels, \(h\) a class size bounded by a fixed polynomial in \(1/t\).
Bounds denoted by \emph{smaller than every power} below mean \(O_J(t^J)\) for each fixed \(J\), with
constants independent of graph order once it is sufficiently large at fixed \(t\). A finite hierarchy of
powers can equivalently be used throughout.
Let \(h_{\max}\) be a common polynomial upper bound on the class sizes of the bounded sides, including the possible sizes after the parity correction.
Write \(R_0=t^{-0.04}\). A vertex is bad for a class if it has more than \(R_0\) neighbors there.
An original vertex in this section is a vertex of the object graph before any preassignment or deletion.
There are at most \(N\) times a fixed polynomial in \(1/t\) such vertices.
The basic target is a tiling by independent classes with the prescribed sizes, light load less than
\(t^{0.1}/2\), and two further properties for a sufficiently small inverse-polynomial tolerance
\(\epsilon\).

\begin{enumerate}

\item For each class at most \(\epsilon N\) original vertices are bad for it.
\item Each original vertex is bad for at most \(\epsilon N\) classes.
\end{enumerate}

We may demand these properties also with \(R_0/2\) in place of \(R_0\), allowing a bounded number of later changes per class.
The tolerance may be any fixed sufficiently high power of \(t\).
The proof uses the following selection rule.

\subsection{Stationary deletion}\label{sec:stationary}

Suppose the currently available vertices have at most \(D\) closed neighbors each, with at least \(D\) vertices available.
For each \(v\) complete its closed neighborhood arbitrarily to a deletion set \(E_v\) of size \(D\).
Choose one vertex with a stationary probability vector \(p\) of the Markov chain that from \(v\) moves uniformly into \(E_v\), and delete \(E_v\).
For a transition matrix \(T\) and any initial probability row vector \(u\), the averages
\(p_j=j^{-1}\sum_{i=0}^{j-1}uT^i\) have a convergent subsequence in the probability simplex.
Since \(p_jT-p_j=(uT^j-u)/j\to0\), its limit is stationary.
At each step, conditionally on the past,
\begin{equation*}
        \Pr(x\text{ chosen})=\Pr(x\text{ deleted})/D .
\end{equation*}
Choices are independent in the graph-theoretic sense.
Thus the probability of ever choosing a specified vertex is at most \(1/D\).
If a last step chooses uniformly from \(D'\) remaining vertices, the bound becomes \(1/\min(D,D')\).
Each particular ordered sequence has probability at most the product of these point bounds.

For weights \(0\le a_x\le u\) with total at most \(\mathcal B_0 D\), consider only complete stationary deletion steps of size \(D\).
When \(u=\mathcal B_0=0\) the sum is identically zero.
Otherwise the probability that the weight chosen at these steps exceeds \(b\) is at most
\begin{equation}
             \exp((-b+6\mathcal B_0)/\max(u,10\mathcal B_0)) .                       \label{eq:tail}
\end{equation}
Indeed, let \(\mathsf X\) be the chosen weight, \(\mathsf Z\) the deleted weight divided by \(D\).
The means are equal given the past.
With \(v=\max(u,10\mathcal B_0)>0\),
\(\mathbb E\exp((\mathsf X-6\mathsf Z)/v)\le1\), since \(e^{\mathsf X/v}\le1+2\mathsf X/v\) and \(e^{-6\mathsf Z/v}\le1-3\mathsf Z/v\).
Multiply and use \(\sum \mathsf Z\le \mathcal B_0\).
For use with a neighborhood indicator of total at most \(2D\), the same proof with \(v=20\) gives an exponential tail in the threshold.
If there are \(j\) additional choices, including a possible short final block, replace \(b\) by \(b-ju\) to bound the tail of the full sum.
Those choices need no stationary law.

In each application light weights have maximum \(s^{1/4}\) and total \(O(s^{0.9}D)\). A violation at
threshold \(t^{0.1}/10\), or a neighborhood count exceeding \(R_0/10\), therefore has probability smaller
than every power.
To take the union over light tests, truncate entries below \(t^{0.1}/(1000(h+5))\), paying at most \(t^{0.1}/500\) per class.
After truncation each vertex participates in only polynomially many tests since its entry sum is at most two.
Thus only \(O_t(N)\) truncated tests have nonzero support.
Expose each test at its \emph{first} nonzero choice.
The conditional future still has the same bounds on the total unexposed weights, so a union over these first choices costs only a polynomial.
The same estimates hold with deterministic choices of at most a constant number of additional vertices by reserving their maximum weights.
By summing the neighborhood tails over original vertices, the probability of violating property 1 is
smaller than every power even after division by \(\epsilon\).

\subsection{Uniform inclusion probabilities under load restrictions}\label{sec:uniform}

We give details because conditioning on successful small loads would spoil exact marginals.
Fix the scale \(t\), take \(r\) sufficiently large for that scale, and retain the original \(N\) as denominator in properties 1 and 2.
At a stage on \(hr\) vertices, \(h\ge3\), suppose each closed neighborhood has size at most \((1+\xi)r\)
and every set of size at least \((1-\beta)r\) contains at least \(\beta r^2\) nonedges, \(0<\beta<0.01\).
Here \(h,1/\beta\) are polynomial in \(1/t\).
Take
\begin{equation*}
 d=\beta^5/(10^8h^6),\qquad \xi=d^2/(100 h^3).
\end{equation*}
The designated tests are indexed by the original vertices, at most \(N\) times a fixed polynomial in \(1/t\).
Light totals are at most \(3s^{0.9}r\), and the designated neighborhoods (one test per original vertex,
including deleted vertices) have remaining totals at most \(2r\).
There is a probability law on independent \(h\)-sets of the required light load and property 1, giving
\emph{every} vertex probability \(1/r\), and each designated neighborhood probability at most
\(\epsilon/10\) of being bad.
We use tightened tolerances, leaving room for single-vertex changes.

To prove it, give the vertices arbitrary scores, subtract them from their maximum to get nonnegative costs \(z_x\) with minimum zero and total \(S\).
First suppose \(S>0\), and put \(D=\lceil(1+\xi)r\rceil\).
We can prescribe a first independent selection of \(k=1\) or 2 vertices and delete \(kD\) including all
their closed neighborhoods, saving at least \((d^2/2)S/r\) against the deleted cost divided by \(r\).

Here are the details.
For a minimum-cost vertex \(v\), if its closed neighborhood costs at least \(d^2 S\) the singleton \(v\) suffices.
If its closed neighborhood has size at most \((1-d)r\), pad by the most expensive remaining vertices.
This deletes at least \(d S/(2h)\) in cost.
Otherwise among its neighbors discard those with cost exceeding \(d S/r\), at most \(dr\) of them.
If one of the remaining neighbors has a closed neighborhood of cost at least \(2d S\), use that neighbor alone.
If one has size at most \((1-\beta/10)r\), use it alone, padding by highest costs.
Both choices save at least \(d S/r\).

In the remaining case the closed neighborhood of \(v\) contains at least \(\beta r^2\) missing edges.
Summing the degrees of the retained neighbors shows at least \(\beta r^2\) edges from them to vertices
outside \(N[v]\), since deleting \(dr\) vertices loses at most \(2dr^2\) incidences and the total size and
degree errors cost at most \((\beta/10+4\xi)2r^2+O(r)\).
At least half this lower bound remains at outside vertices with at least \(\beta r/(2h)\) common neighbors with \(v\).
The cost summed with multiplicity at the outside ends is at most \(3dr S\).
Choose such a vertex of cost at most \(6dS/(\beta r)\) with \(v\).
Padding the union of their closed neighborhoods by highest costs deletes cost at least \(\beta S/(3h^2)\), giving the required saving.

Continue with the stationary rule at \(D\), except that the last remaining block of size \(r-(h-1)(D-r)\) is sampled uniformly.
Its size is at least \(r(1-2h\xi)\) for large \(r\).
Thus the expected total cost is at most \((1-d^2/4)S/r\), by the point bound.
The same procedure with no cost optimization works when \(S=0\).
The probability of failing the load or property 1, and separately the probability of excess in each
designated neighborhood, are smaller than every power by \secref{stationary}.
The arbitrary initial choices and the last vertex have already been allowed in the thresholds.
Consequently we may require the load and property 1 and still have expected cost at most \(S/r\) and each
bad probability below \(\epsilon/10\), by conditioning, since costs are nonnegative.
This law can depend on the scores.

Take the convex hull of the vertex marginal vectors of laws meeting these restrictions, including the probability restrictions.
It is compact and nonempty.
Separation from the constant vector \(1/r\) would give scores contradicting the construction.
This proves the assertion.
The separation is in the ordinary finite-dimensional real vector space. A closest point in the compact
convex set, if distinct from the target, would give a separating score by taking the displacement towards
the target.

\subsection{From the marginal law to an exact tiling}\label{sec:exact}

For an order \(hm\) with \(m/N=1+O(\gamma)+o(1)\) as specified below, use the absorption scheme of \secref{absorbers} in the complement.
We spell out the additional conditions.
Near the start we have the degree and nonedge conditions of \secref{uniform} with slack, by the local gap \(s^2\) and \secref{pairs}.
In fact we may take \(\beta=s^2/10^5\) before small perturbations.
The proof works with any inverse-polynomial local gap and the corresponding smaller \(\beta\).

For each ordered \(h\)-tuple there are \(\Omega_t(N^{h^2})\) ordered absorbing blocks, with property 1 and the light bound in both tilings.
Choose the independent \(w\)-set by the stationary rule for \(h-2\) choices and finish with an independent pair.
At least \((1-\beta)N\) candidates remain, giving \(\Omega_t(N^2)\) such pairs.
For each \(L_i\) of size \(h-1\) in the common nonneighborhood of \(w_i\) and the target, start with at
least \((h-2)N-O(h\gamma N)-o(N)\) vertices and take \(h-3\) stationary choices and one pair.
Small initial perturbations here must cost less than \(\beta N/4\) in available size, and the density threshold can be taken with a factor two of room.
The last pair, the specified vertex and bounded exclusions cost only the constant allowances of \secref{stationary}.
The point probabilities there and a uniform final pair give the claimed count.

Sample and discard intersecting blocks exactly as in \appref{tilings}, taking the block fraction arbitrarily small in terms of \(\epsilon,\beta,\xi,h\).
The available disjoint absorbers suffice for any leftover of size at most \(\zeta N\) divisible by \(h\),
for some fixed \(\zeta>0\), possibly much smaller than any power of \(t\).

On the rest delete one class at a time with the law of \secref{uniform} until that size is reached.
Here \(r\) is the remaining order divided by \(h\), decreasing by one at each deletion.
The requisite estimates persist with positive probability.
Indeed fractions of remaining vertices in any fixed test, and light-weight averages, are martingales by uniform marginals.
Track the original neighborhood tests, the closed neighborhoods, and the truncated light arrays.
For each original center also track the number of original edges still present among its original neighbors.
Each such edge is lost with probability exactly \(2/r\) because the class is independent.
Divide the count by \(r(r-1)\), giving another martingale.
Thus the local gap and hence the nonedge condition persist with room.

Stop at the first loss of any required bound.
Up to this stop, increments are \(O_{t,\zeta}(1/N)\), and there are only polynomially many tests in \(N\).
The bounded-increment exponential estimate of \secref{probability} makes failure probability tend to zero.

For each designated neighborhood the number of bad classes is a sum of indicators of conditional means at
most \(\epsilon/10\), so the same argument with normalization by \(N\) gives property 2, leaving room for
absorbing and preliminary classes.
The initial block removal is chosen small enough to preserve all starting tolerances.
Absorb the leftover in arbitrary ordered tuples.
In particular the maintained upper bound \(2e(N(v))\le (1-s^2/2)r^2\), with the smaller gap substituted in
the dummy case, implies the nonedge estimate by the same subset count as \secref{pairs}.
That count uses only the edge bound, even at stages with a small relative excess in the current degree cap.
The untruncated tiny entries can still be paid for deterministically.
This proof uses no quantitative lower bound on \(\zeta\).

We specify the rounding for general bounded means.
The details for sizes at most three are in \secref{rounding}.
For a mean within a sufficiently small inverse polynomial \(\gamma\) of an integer \(h\), first choose the exceptional classes of sizes \(h-1\) or \(h+1\).
Use the stationary rule up to the final two choices and then the nonedge density, just as for the absorbers.
Empty and single classes are immediate.
Their number is at most \(2\gamma N\), so they cost at most this much in property 2.
Take \(\gamma\) sufficiently small for the \emph{original} gap and \secref{uniform} tolerances after all these deletions, and below \(\epsilon/100\).
Only an inverse-polynomial value of \(\gamma\) is needed.

For a mean farther from the integers add independent vertices in the complement, complete to the originals there, as in \secref{rounding}.
Equivalently they are an isolated clique in the object graph of size at most \((1-\gamma/2)N\).
This gives a polynomial local gap, and deleting the dummies produces the desired two sizes.
The designated tests ignore the dummies.
For the degree and local edge-count martingales in the augmented graph include all dummy vertices and all dummy edges.
Means up to one use only singletons and empty classes.

If the unforced counts are at most three, one may always pass to their limiting mean at fixed \(t\) and use \secref{rounding} directly.
In particular use the matching argument of \secref{pairs} at a limiting mean of two, including the parity and restoration rules of \secref{repairs}.
All classes of size at most three automatically obey the load and bad-class requirements.
The dummy matching case is connected in the complement.
The constants just used can be chosen in order, with a smaller \(\beta,\xi\) for the dummy case after choosing \(\gamma\).

\subsection{Special labels and permutations of the classes}\label{sec:perm}

We detail how to respect \eqref{eq:neighbor}, \eqref{eq:budget} and the second board.
Choose a reciprocal-polynomial cutoff \(b_0\) so small that for the bound \(h_{\max}\), \(h_{\max}b_0<t^{0.2}\).
This inequality by itself does not justify discarding the many small entries of \(\mathcal W\).
For \emph{all} entries below \(b_0\) we will use a weighted permutation test.
For entries at least \(b_0\) require every ordered pair of classes on those labels to be good, that is, no vertex of the first bad for the second.
This costs at most \(R_0\max_j\sum_l \mathcal W_{jl}<t^{0.8}\) in \eqref{eq:neighbor}.
The maximum degree of the relation on labels is polynomial.
Each class has at most \((1+h_{\max})\epsilon N\) bad partner classes in either direction by properties 1 and 2.
Take \(\epsilon\) smaller than any of the finitely many required inverse polynomials below.
In particular one can first fix \(b_0\) arbitrarily small in terms of the size bounds and \(t\), then \(\epsilon\) in terms of these.

Before tiling the first side there may be \(o(N)\) forced labels.
At each independently draw a class with the stationary rule.
The sizes are at most the integer lower unforced size, with \(N+o(N)\) labels and negligible relative perturbations from the forced support.
For a size \(h'\) under this rule the original order is at least \(h'N-o(N)\), so use \(D=N\) and, if
needed, a uniform last choice among at least \(N-o(N)\) remaining vertices.
Thus before conditioning every vertex is included with probability at most \(2/N\).
Require the load and property 1 in each draw by conditioning, costing a factor at most two and leaving a
point bound \(O(1/N)\). A possible replacement of a forced singleton in the matching case is harmless,
since then all classes have size at most three.
Forced empty classes need no draw.

After labeling the first side, if the second is bounded, write \(F_i'\) for the forbidden set at color \(i\).
Preassign all labels with \(|F_i'|>N/100\).
There are \(O_t(1)\) of them by the per-vertex board bound (at most \(4h_{\max}/\theta^2\) here).
Such labels cannot occur near mean two, as the lower bound on \(M_*\) below shows.
Their sizes can be chosen from the usual balanced counts respecting the unary offset rule.
Indeed if the small-ratio exclusion applies there are linearly many smaller counts, and otherwise some size has linearly many available labels.

Now \eqref{eq:budget} implies \(M_*/N\ge t^{-0.1}/100\) if any such label exists, and each forbidden set has size at most \(t^{0.1}M_*\).
All its members are marked.
For a prescribed size \(h'\) first greedily sample \(\lfloor M_*/(5N)\rfloor\) marked vertices in the
allowed set, each uniformly among the remaining eligible ones, deleting closed neighborhoods.
There are at least \(M_*/2\) possibilities per step.
Each deletion uses at most \((1-\theta/3)N\) vertices, so the savings exceed \(|F_i'|+3N\) for small \(t\).
Indeed \(\theta=t^{0.02}\), and \(h'\) differs from the mean by at most one.
The number sampled is less than \(h'\).
Finish with stationary deletions of size \(N\).
All point inclusion probabilities are \(O(1/N)\).

The initial segment also satisfies the tails in \secref{stationary}.
With each step conditional point probabilities at most \(2/M_*\), the conditional exponential moment at
\(1/u\) for weights bounded by \(u\) is at most \(1+4\sum a_x/(u M_*)\).
Multiplying gives the indicated tails for both light and neighborhood tests.
Make the same independent draws with conditioning as before.

After these preassignments the remaining means for \secref{exact} are taken on the unassigned labels. All ordinary counts are consecutive.

\subsection{Simultaneous avoidance}\label{sec:avoid}

\begin{lemma}[Conditional avoidance]\label{lem:avoid}
Consider a finite family of bad events and a graph on that family.
Suppose each bad event \(E\) has probability at most \(p_E\) conditional on avoiding any set of its nonneighbors.
If \(0\le t_E<1\) and \(p_E\le t_E\prod_{F\sim E}(1-t_F)\), the probability of avoiding all the events is at least \(\prod_E(1-t_E)>0\).
\end{lemma}
\begin{proof}
Induct on the number of events conditioned away.
First avoid the nonneighbors, then divide by the probability of avoiding the neighbors, bounded below by
the product using the induction hypothesis successively.
This proves the conditional bound \(t_E\).
Multiplying successive complementary conditional probabilities gives the assertion.
\end{proof}

For independent variables one may join events sharing a variable.
For a uniform permutation and events specifying some entries, join events sharing an input or an output.
To justify the conditional bound by the unconditional probability, plant the entries by swapping each required image into place in turn.
The resulting permutation is uniform conditional on those entries, by equal fiber counts at each step.
Any nonneighbor that held previously still holds.
Consequently avoiding all nonneighbors after planting implies their avoidance before planting, as required by Bayes' rule.
Further independent choices can be handled in the same experiment.
For the restricted bijections in \secref{finish} we prove the conditional bound by a separate exchange.

Apply this principle, sharing a variable for independent draws and an input or output for a permutation.
When we specify \(k\) permutation entries among \(m'\sim N\) labels, use weight \((2\mathrm e/m')^k\).
For independent atomic draws use \(2^k\) times the product of their probabilities. A bounded small total
incident weight per coordinate, say below \(1/16\), suffices, since the product at neighbors is then at
least \(2^{-k}\). A draw means an entire class, and conditions on its contents can be expanded into atoms.

\begin{itemize}

\item In the independent draws exclude intersections, charging \(O_t(1/N)\) per pair and hence \(o(1)\) per variable.
For a prescribed pair of labels with \(\mathcal W_{jl}\ge b_0\), condition on one of the two classes.
The probability that the other hits its set of bad vertices is \(O(\epsilon)\).
Do this in both orders.
After the draws the special classes themselves cause no problem for property 2 because there are \(o(N)\) of them.
\item In the permutation of all remaining classes enforce the unary size rules and, for bounded \(Y\), avoid the board.
Here the labels of larger and smaller classes are free subject to the exclusions. A label loses at most
\(N/100\) classes from its board and a class loses \(O_t(1)\) labels.
The small-ratio condition loses at most \(10^{-5}q+O(1)\) for column labels or \(10^{-5}p+O(1)\) for row labels, hence \(10^{-5}N+o(N)\) at either end.
Enforce both directions of the heavy \(\mathcal W\) condition by unary restrictions against the fixed classes and two-entry restrictions otherwise.
At a given label at most \(O((1+h_{\max})\epsilon N/b_0)\) classes are lost from the unary rule.
At a given class the number of labels so affected is \(o(N)\) because the fixed labels have bounded relation degree at fixed \(t\) and are \(o(N)\) in number.
With one assignment pinned the total other-entry charge for two-entry restrictions is \(O((1+h_{\max})\epsilon/b_0)\).
\item For a future class opposite \emph{fixed} classes, impose one more unary restriction.
Forbid \(C\mapsto j\) if some \(x\in C\) receives more than \(t^{0.2}\) from fixed labels below \(b_0\), counting \(\sum_l \mathcal W_{jl}|N(x)\cap C_l|\).
At a given \(j\) the good terms total at most \(R_0 t^{0.95}\) per \(x\).
By property 1 summed over the bad terms this eliminates \(O(t^{-0.2}h_{\max}\epsilon N)\) classes.
For a given class, summing over \(j\) first and using symmetry and \(o(N)\) fixed labels eliminates \(o(N)\) labels.
\item For \eqref{eq:budget} apply the following weighted test separately to the independent draws and permutation, allocating one third of its target to each.
Each row is marked at most once per class by the joins.
In the independent draws the total probability of marking a given row at a single label is at most
\(O(s^{0.9}/\theta)\), and the same bound holds under the permutation by the number of marking classes.
Consequently the expected load with the above inflated one-entry weights is \(O(s^{0.9}/\theta^2)\), polynomially below its target in both regimes.
The maximum weight is also polynomially below the target. A changed singleton in \secref{repairs} costs at most one maximum weight.
\item For the remaining \(\mathcal W\) tail tests use a root assignment \(C\mapsto j\), a vertex \(x\in
C\) and the assignments to other labels with \(0<\mathcal W_{jl}<b_0\), with charges \(\mathcal
W_{jl}|N(x)\cap C_l|\).
In the independent phase only fixed-to-fixed pairs are tested.
In the permutation phase include all roots, with contributing labels only among the permuted labels.
At fixed root the inflated expected charge is \(O(t^{0.95})\) by the point probabilities or the permutation, since the total degree is at most \(N\).
The maximum single charge is \(h_{\max}b_0\), which we take below \(t^{10}\).
Use target \(t^{0.2}\) in each phase.
\end{itemize}

\subsection{Weighted tests on prescribed assignments}\label{sec:levels}

We use the same elementary count for independent draws, the permutation of classes and the sparse placement of \appref{sparse}.
The probability estimates for these experiments differ.
The counting step only needs weights on individual assignments and a product bound for their joint charge.

\begin{lemma}[Weighted assignments]\label{lem:certificate}
In a level of a nonnegative test let the contributions \(a_e\) of possible assignments lie in \((u/2,u]\)
with \(u>0\), and give the assignments weights \(w_e\ge0\).
Suppose \(\sum_e w_e a_e\le\mu\).
For prescribed sets of \(k\ge2\) different assignments, fix either none or one of them.
If \(j\) assignments remain unspecified, the sum of the products of their weights over all completions is at most
\[
 \frac{(2\mu/u)^j}{j!}\le \left(\frac{2\mathrm e\mu}{uj}\right)^j .
\]
In particular it is at most \(4^{1-k}\) when \(k\ge50\mu/u\).
\end{lemma}
\begin{proof}
The weights sum to at most \(2\mu/u\).
Expand the \(j\)-th power of that sum, omit repeated and inadmissible choices, and divide by \(j!\).
The second inequality follows from \(j!\ge(j/\mathrm e)^j\).
Finally \(j\ge k/2\) and \(4\mathrm e/50<1/4\).
\end{proof}

For a test with target \(T\) and upper bound \(b\ll T\) on a contribution, split its positive contributions into levels \((b2^{-r-1},b2^{-r}]\).
Let \(\mu_r\) bound the total inflated one-entry weighted contribution at that level for that root, with \(\sum\mu_r=o(T)\).
Forbid
\begin{equation*}
 k_r=\left\lceil (b2^{-r})^{-1}\left(100\mu_r+T/(10(r+1)^2)\right)\right\rceil
\end{equation*}
distinct contributing assignments in the level along with the root if present.
Avoidance suffices.
Fix the root if present and at most one contributing assignment.
Lemma~\ref{lem:certificate} with \(u=b2^{-r}\) bounds the unpinned sum by \(4^{1-k_r}\).
The ceilings leave the total allowed load below \(T\), since avoiding the certificate permits strictly
fewer than \(k_r\) assignments and \(\sum_{r\ge0}(r+1)^{-2}<2\).

For the unconditioned permutation probabilities used above, \((m')_k\ge (m'/\mathrm e)^k\) follows by
comparing the average logarithm of the largest \(k\) positive integers up to \(m'\) with that of all of
them and integrating the logarithm.
Here the minimum \(k_r\) grows as a positive power of \(1/t\).
For \eqref{eq:budget} a pinned assignment marks at most \(2h_{\max}/\theta\) rows.
For \(\mathcal W\) a pinned root offers at most \(h_{\max}\) vertices. A pinned contributing assignment at
\(l\) requires \(\mathcal W_{jl}>b2^{-r-1}/h_{\max}\), so only \(O(2^r h_{\max}/b)\) root labels are
possible, each of bounded total assignment weight.
These polynomial factors times \(2^r\) are harmless.
This proves the asserted charges even for extremely small weights.
The remaining unary charge is at most \(2\mathrm e(0.01002)+o(1)<1/16\) with room for the other terms after choosing \(\epsilon\).
Thus the avoidance principle proves \eqref{eq:neighbor}, \eqref{eq:budget} and all the required label constraints.

\subsection{Temporary labels in a bounded coloring}\label{sec:tempbounded}

In the mixed case with bounded \(X\) also require degree at most \((\lambda+t)P\) among the actual
endpoints of the temporary classes, where \(\lambda=\lim(P-q)/P\).
Take the fixed-scale index large enough that the error in the temporary proportion is below \(t/4\).
There is no positive-offset rule or board at this labeling.
In bounding the success probability the total weight of all permutation events is at most the number of coordinates times the maximum incident charge.
We can make this charge below one hundredth of the transposition tail rate.
For the one-unit shortage use the forced label at a temporary name.
At fixed scales every class has bounded size. A uniform permutation gives the degree estimates except with
probability \(\exp(-\Omega_t(P))\) by transposition exposure and the \(O_t(P)\) tests.

In detail, expose which classes occupy the temporary labels in sequence.
Each endpoint-neighborhood count has expected value at most \((P-q)+O_t(1)\) and a swap of classes changes it by at most \(2h_{\max}\).
The conditional means corresponding to two choices in the next exposure can be coupled by one such swap, so \secref{simult} gives the claimed estimate.

To combine with avoidance we need a little care if this exponent is tiny.
Take the heavy-pair tolerance \(\epsilon\) so its charge is smaller than this exponent (which may be taken of order \(t^2/(100h_{\max}^2)\)).
The tail tests have superpolynomially small charge.
Therefore the product lower bound from Lemma~\ref{lem:avoid} for success of the permutation is larger than
the failure probability. A fixed short class changes each count by only \(O_t(1)\).

\section{Exact coloring within the last palettes}\label{sec:terminal}

A palette is a set of possible colors.
We will partition the labels and the vertices into corresponding palettes, each containing as many vertices as the sum of its required class sizes.
Edges between different palettes are automatically proper, but they contribute to the load tests.
We first establish the following assertion for the final palettes.
Use \(L=L(s)\), and palette sizes \(d\in[L-1,2L]\).
Within one palette denote the number of vertices by \(m\), with \(m/d\ge L^{9900}\).
Write \(g_i\) for the target count of color \(i\) in this argument, using the \(Y\)-side notation for either side.
Assume
\begin{equation}
 \begin{split}
 \Delta&\le (1+L^{-0.01})d,\qquad
        2e(N(v))\le(1-s^2/4)d^2,\\
 g_i&=(1\pm L^{-100})m/d,\quad\sum_i g_i=m .
 \end{split}                                                       \label{eq:leaf}
\end{equation}
The degrees here are within the palette. A forbidden board costs each vertex at most \(L^{-0.005}d\) colors, each color at most \(L^{-400}m\) vertices.
We claim there is a simultaneous proper coloring, respecting the board and the exact counts, with the two bounds below.
The construction below proves this assertion.
Additional tests may involve more than one palette.
Constants in polynomial estimates are fixed independently of \(t\).
For a polylogarithmic loss we mean \(O((1+\log L)^{C})\) for a fixed \(C\).
Such losses are smaller than every fixed negative power of \(t\) for small \(t\).

There are two kinds of additional tests.

\begin{enumerate}

\item For a coloring \(\varphi\), consider nonnegative linear loads \(\sum_v a_{v,\varphi(v)}\), with coefficients supported on the palette of \(v\).
For each test suppose \(\max a_{vi}\le \mathcal B,\ \sum_{vi}a_{vi}\le L \mathcal B,\ \max_v\sum_i a_{vi}\le \mathcal B L^{0.01}\).
Here \(\mathcal B\) can be enlarged by constant factors.
The sum over tests and colors at any one vertex after dividing each test by its own positive bound \(\mathcal B\) is at most a fixed polynomial in \(L\).
For each such load the required upper bound is \(\mathcal B\) times a polylogarithmic factor.
\item In the mixed \(Y\) application, nonnegative linear and quadratic sums over color assignments to one or two \emph{distinct} vertices.
In a normalized test, sum the coefficients over all arguments, including colors, and suppose the result is
at most \(L^3\), the sum incident with a particular vertex tends to zero in graph order, and the sum
incident with a vertex across all tests is bounded by a polynomial in \(L\).
We give a bound of a polylogarithmic loss times the sum of the coefficients divided by \(L^k\), plus \(L^{-30}\), for arity \(k=1,2\).
Only pure arities are used.
The condition on a single vertex is uniform over tests and vertices.
In the applications all test coefficients are fixed before the experiment.
\end{enumerate}

There is no restriction on the number of palettes.
We first establish simultaneous concentration estimates.
Repetition of colors in an initial batch then gives a supply of available colors even near the end of the coloring.
We retain some vertices in reserve so that the remaining small errors in class sizes can be corrected by a matching.

\subsection{Simultaneous estimates on different supports}\label{sec:supports}

All independent-variable choices at a stage will be grouped by vertex. A palette-wide failure of
probability at most \(\exp(-m L^{-150})\) can be avoided simultaneously with local events of polynomial
support, of polynomial incidence at a vertex and probability smaller than every inverse power of \(L\).
This follows by giving the palette failure the square root of its probability bound, requiring that all other events charge \(o(L^{-160})\) per vertex.
One can include weighted tests as follows.

For a normalized nonnegative linear sum over independent variables, a variable contributes at most one.
Suppose its total expectation is at most \(A\), and the sums over tests of the maximum contributions of a variable are polynomial.
Require an upper bound \(100A+\log^3 L\).
Use the level certificates at \secref{levels} with \(b=1\), expected bounds inflated by a constant, or
directly allocate \(50\,\mathbb E_r+\log^3 L/(10(r+1)^2)\) in level \(r\).
In the latter case use weights twice the point probabilities per entry.
Lemma~\ref{lem:certificate} applies since \(4\mathrm e/50<1/4\), with the ceiling tending to infinity.
Pinned incidences cost at most a polynomial times \(2^r\).
Thus the charge is smaller than every inverse power.
One can also impose lower and upper deviations \(L^{-0.01}\) on sums of polynomial total change with
per-variable change tending to zero, and in particular deviations \(L^{-100}\) in the second kind of
tests.
For clarity here is the stronger general estimate we use for these small changes.

For any fixed polynomial bound on total changes per test and per variable across tests, suppose the
largest change is smaller than \(L^{-C}\) for \emph{any} required fixed \(C\) (eventually in graph order
at fixed \(L\)).
Group changes in \((b2^{-r-1},b2^{-r}]\), \(b=L^{-C}\).
Reveal by decreasing sizes in a test.
With \(N_r\) variables in this level and \(M_r\) in this and earlier ones, the conditional expectation increment has bounded-difference tail at tolerance
\begin{equation*}
       L^{-J} b2^{-r}\sqrt{N_r M_r}+L^{-J}2^{-r/2}.
\end{equation*}
Its failure probability is at most \(2\exp[-c(L^{-2J} M_r+L^{C-2J}2^{r/2})]\) by the square and cross term.
The support size is \(M_r\), and at each variable the number of level-\(r\) events is at most \(2^r\) times a polynomial by the change sum across tests.
As in \secref{flips}, the tolerances sum to at most \(O(L^{-J})\) times one plus the polynomial total change.
Choose \(J\) large enough and then \(C>3J+1000\).
Square-root weights prove avoidance for these tests.
In this argument a test of very large support needs a charge per variable \(o(L^{-2J})\), which the other
events supply, including the palette events since \(m\ge L^{9900}\).
The small-change argument also applies after fixing all earlier choices and for a finite polynomial number
of sums derived from a test by restrictions and summation over some of its arguments.
Increasing the exponents absorbs such factors.

\subsection{Batches and a saving from repeated colors}\label{sec:batches}

Put \(\gamma_0=L^{-0.001}\) and \(\pi_1=s^5\).
First schedule a proportion \(\pi_1\) of the vertices.
For later batches, if the nominal fraction remaining is \(r\), schedule a fraction \(\min(r,\max(r,\gamma_0)/\log^5 L)\) of the original population.
Thus the number of batches is polylogarithmic.
For the first batch set \(r=1\), and in each batch put \(r'= \max(r,\gamma_0)\).
The schedule uses independent categorical choices with these probabilities.
Require the numbers of earlier and same-batch neighbors and of scheduled vertices in the palette to be
within \(L^{-0.02}\) times \(d\) and \(m\) respectively of expectation, at every batch and vertex.

For the first batch require also that each vertex of degree above \((1-2\gamma_0)d\) has at least \(c_1
s^2 \pi_1^2 d^2\) unordered nonedges in its first-batch neighborhood, for an absolute \(c_1>0\).
These conclusions follow by bounded differences with superpolynomial tails from \eqref{eq:leaf}.
To avoid using a palette event of insufficient strength for the schedule counts, their failure has probability at most \(2\exp(-c m L^{-0.04})\).
The other tests use polynomial local supports.

For linear loads also bound the total coefficient in each batch by \(O(r' L \mathcal B)\), using
\secref{supports} on the coefficient sums divided by \(\mathcal B L^{0.01}\).
For the small-change tests require the sums of coefficients on specified batches in each vertex argument
to be at most the product of their batch fractions times the initial sum, plus \(L^{-100}\).
This is the small-change estimate applied to independent scheduling, using distinct vertices.
Fix such a schedule.

Give first-batch vertices independent uniform colors in their palette.
Keep the proposals that are allowed by the board and have no adjacent equal proposal in the batch.
Every vertex above the degree threshold can be required to see at least \(10\gamma_0 d\) different colors twice among retained neighbors.
Here are details of the local failure estimate.
In its first-batch neighborhood of size at most \(2\pi_1 d\), count colors hit exactly twice by a nonadjacent pair with both proposals allowed.
Each eligible pair contributes in expectation at least \(1/(2d)\), by the board and the probability that all other neighbors miss that color.
Changing one proposal changes the count by at most two.
With failure probability \(\exp(-\Omega(s^4\pi_1^3 d))\) there are at least \(b=c_2 s^2\pi_1^2d\) such colors.
The pairs are disjoint.
If at least \(b/2\) are spoiled, pick a conflicting first-batch witness adjacent to one endpoint of each.
The witnesses are outside all these pairs since the pair colors are distinct, and are distinct for the same reason.
For \(k=\lfloor b/3\rfloor\) the probability of such disjoint triples is at most
\begin{equation*}
             \frac{((2\pi_1 d)^3/d^2)^k}{k!}
               \le (C \pi_1/s^2)^k.
\end{equation*}
Indeed orient the pair toward the endpoint with the witness and require equality of three proposals.
Both tails are smaller than every power of \(L^{-1}\).
The tests use only distance-two variables, and \(b/2>10\gamma_0 d\) for small \(s\).
This stage can include all the proposal tests in \secref{realize} below.

\subsection{A symmetric experiment and global counts}\label{sec:symmetric}

After the initial proposals process the unkept first-batch vertices and then the later batches in fixed
orders, choosing uniformly among currently available allowed colors.
At every step on the desired outcomes there are at least \(r'd/4\) choices.
For \(r\ge 2\gamma_0\) use the schedule and maximum degree, and when \(r\) is smaller use the repeated
colors at high-degree centers or the degree loss at the other centers.
Indeed the schedule error \(L^{-0.02}\), the excess \(L^{-0.01}\), and the board fraction \(L^{-0.005}\) are all \(o(\gamma_0)\).
The same saving leaves at least \(\gamma_0 d\) colors at every vertex after the coloring, counting its own color as available.

We need a global estimate before imposing local events.
Use the following extension of this experiment on unfavorable histories.
At an individual step let \(A\) be the available colors and \(k=\lfloor r'd/4\rfloor\).
For \(|A|\ge k\) use the uniform distribution there.
Otherwise give mass \(1/k\) to each member and distribute the remaining mass uniformly over all colors.
This distribution changes in total variation by at most \(2/k\) per color change in the set.
At the end, at each vertex select uniformly \(k_0=\lfloor \gamma_0 d/2\rfloor\) of its available colors, padding uniformly if needed.
Write \(L_v\) for this smaller list.
With \emph{no} board, permutation symmetry gives expectations
\begin{equation*}
 m/d,\quad m k_0/d,\quad m k_0(k_0-1)/(d(d-1))
\end{equation*}
for class sizes, incidences of a color in the lists, and joint incidences of two different colors.
The board and conditioning to be imposed require estimates on the errors.

Expose the initial proposals, individual selections in order, then the independent final list choices.
One change to an initial proposal changes at most \(1+2\Delta\) retained assignments, counting a change of status as well.
Couple the subsequent choices maximally one at a time. A discrepant vertex can cause an additional
discrepancy at a later neighbor with conditional cost at most \(20/(r'd)\), summed over its discrepant
predecessors.
At vertices with different initial retention status the discrepancy is already charged.
In batch \(j\) of nominal size fraction \(\pi_j\), each existing discrepancy has total further cost at most
\begin{equation*}
                   a_j=20(\pi_j+3L^{-0.01})/r'_j .
\end{equation*}
This also bounds propagation within that batch.
Each \(a_j<1/2\) and \(\sum a_j\le 50(1+\log(1/\gamma_0))\), by the schedule (use the integral of \(1/\max(r,\gamma_0)\)).
Summing all paths, or bounding new discrepancies by \(a_j\) times the old and new total, gives amplification at most \(\prod(1-a_j)^{-1}\le L^2\) eventually.

A final vertex discrepancy affects at most \(1+\Delta\) lists.
Thus each exposure changes each conditional expected count by at most \(L^6\), including the effect of a proposal.
The board touches at most \(d mL^{-400}\le2mL^{-399}\) vertices.
The same coupling costs at most \(L^7\) per touched vertex, so the total drift of any of the three expectations is at most \(2mL^{-392}\).
This also covers different initial retention at a touched vertex, since the collision test uses all proposals.
Therefore all three types of counts differ from the displayed expectations by at most \(m L^{-40}\),
except with probability at most \(\exp(-m L^{-100})\) per palette by the bounded-increment inequality and
a union bound.
These estimates are unconditional for the smoothed experiment, with the schedule fixed.

More explicitly, there are at most \(3m\) exposures in a palette. A count deviation of \(mL^{-40}/2\)
costs at most \(2\exp(-c mL^{-92})\), leaving room for the stated bound after union over \(O(d^2)\)
counts.
In the coupling a changed earlier color can remove one color and add one color, so the total variation cost used above is at most \(4/k\).
One need only couple the final lists identically at vertices whose available sets agree.

Fix one palette and let \(\mathcal F_j\) record its first \(j\) stages after scheduling.
If \(E\) is the final count failure, put \(q_j=\Pr(E\mid\mathcal F_j)\) under the original law of the remaining random choices.
Thus \(q_0\le\exp(-mL^{-100})\).
At stage \(j\) exclude the event \(q_j>q_{j-1}\exp(mL^{-120})\).
Its conditional probability is at most \(\exp(-mL^{-120})\) by Markov's inequality, with failure impossible if \(q_{j-1}=0\).
This event depends only on the current variables of the palette once the earlier choices are fixed.
After \(J\) stages we then have \(q_J\le\exp(-mL^{-100}+JmL^{-120})<1\) since \(J\) is polylogarithmic.
At the final exposure \(q_J\) is an indicator and hence zero.
There is no conditioning on future avoidance.
Tests across palettes can be imposed at each stage by \secref{supports}.

\subsection{Implementing the experiment and the extra tests}\label{sec:realize}

The proposals in \secref{batches} are one independent stage.
At the start of each greedy batch, for each vertex still to be processed independently take a uniform
random permutation of its available allowed colors, and use the first still available color when its turn
comes.
This samples precisely the required conditional law on good histories.
For the extension in \secref{symmetric} use fresh auxiliary randomness if the current set falls below
\(k\). A permutation at an unprocessed vertex is independent of earlier choices in this batch.
Include a local failure if all the first \(b'=\lceil\log^2 L\rceil\) entries of a permutation appear in the first \(b'\) entries at same-batch neighbors.
Condition on the neighbors' lists.
They cover at most \((\pi_j+3L^{-0.01})db'\) colors, an \(o(1)\) fraction of the initial available set.
The failure probability is smaller than every power.
The support and incidence are polynomial.
On avoiding failures the first \(b'\) entries suffice by induction.
This also applies to the second pass over the first batch.
Thus the global exclusions of \secref{symmetric} can be imposed at each of these stages using independent per-vertex variables.

For a linear test of kind 1, at a vertex take the maximum coefficient among the first \(b'\) entries, or
the coefficient for the proposal at the proposal stage.
Its expectation is at most \(5b'/(r'd)\) times the coefficient sum at that vertex.
By the schedule the total is \(O(b' \mathcal B)\).
Apply \secref{supports} at each stage after division by \(\mathcal B\), and add the bounds.

For kind 2, test each ordered choice of stages for its arguments, restricting a color argument to the corresponding list or proposal by an indicator.
Sum the coefficients over all remaining arguments.
When a stage is processed, an argument in that stage costs in expectation at most \(5b'/(r'd)\) times its
previous sum, and two cost the product by independence at distinct vertices.
Carry this bound with additive \(L^{-100}\) error by the small-change estimate, both for the intermediate and final sum.
The original scheduled sum had a factor at most \(r'\) for each such argument.
This proves the type 2 bounds before the reserve step.
The number of restrictions used is polylogarithmic.
Incidence and change estimates hold by bounding every restriction by the full nonnegative coefficient sum.
If a vertex can be in two stages, such as a first-batch vertex, count both, which only doubles the bound per argument.

\subsection{Correcting the counts on a reserve}\label{sec:reserve}

Finally take a reserve by independent choices of probability \(r_*=L^{-5}\).
Require the reserve order, its counts in each existing color and its incidences and joint incidences in
the thinned lists to be within \(m L^{-40}\) of their conditional expectations.
These palette events have probability below \(\exp(-m L^{-100})\).
Require residual maximum degree at most \(\log^2 L\) by the elementary binomial tail with polynomial dependence.
For type 1 charge every reserve vertex its largest possible coefficient.
The expected sum is at most \(r_* L \mathcal B\) and \secref{supports} applies.
For type 2 count every term with a reserve argument at full weight, without any color restriction on
either argument, with expected sum at most \(2r_*\) times the coefficient sum and error \(L^{-100}\).
Thus the previous bounds, including the stated final additive error, hold under \emph{arbitrary} reserve reassignment.

Uncolor the reserve, of order \(m'=(1+O(L^{-35}))r_*m\).
Let \(n_i\) be the number of nonreserve vertices of color \(i\).
The reserve must fill \(g_i-n_i\) slots of color \(i\).
These counts equal \(m'/d\) within \(O(mL^{-40})\), hence are positive.
Give each vertex the slots for its list \(L_v\).
All vertex and slot degrees divided by \(m'\) differ from \(q=k_0/d\) by \(O(L^{-33})\).
Every pair of slots has at least \(\gamma_0^2 m'/10\) common vertices by the joint counts, also for the same color.
Apply Lemma~\ref{lem:rotation} with slots as rows, \(c'=\gamma_0^2/100,\ \eta=(c')^{10}/10^6\), and the
residual graph of disjoint cliques of slots versus the graph on the reserve.
The residual maximum degrees are at most \(2m'/d\) and \(\log^2 L\), so the product is less than \(\eta m'\), as is the first degree.
Thus for any matching the unsafe counts are within the required budget in both directions.
Indeed, \(\eta\) has order \(L^{-0.02}\) and \(q=k_0/d\sim\gamma_0/2\), so even after these losses each slot retains at least \((q-O(L^{-33})-\eta)m'>c'm'\) choices.
The resulting matching preserves properness on the reserve and across its cut because the lists excluded all previously adjacent colors.
This finishes the construction under \eqref{eq:leaf}.

If there is one exceptional short label in some palettes (only type 1 tests needed there), first run this
construction with all counts balanced to the true total in each palette.
Keep as many vertices as requested at the short label, possible since its count is at most the floor of the mean.
Remove the entire label and just those vertices, then run the construction on the rest with the true ordinary counts.
Palettes without a short label need only be colored once.
Provided the other labels are consecutive counts and all ordinary means are sufficiently large, their target condition follows.
The change by one in palette size and the restriction to an induced graph preserve the degree, gap and board bounds when these were given with room.
The type 1 tests add over the two runs.
In the second run keep all tests on the remaining vertices, even those indexed by a root fixed in the first run.
Their coefficients are unchanged on surviving arguments.
This bounds both parts of every load involving that root.
No two assigned vertices from different runs in the same palette use the same color.

\section{From the full color set to the last palettes}\label{sec:propagate}

We now produce the palettes needed in \secref{terminal}.
Without a board use the bisection in \appref{plain}.
With a board the split probabilities depend on the vertex, and the inverse weights in \appref{board} compensate for this dependence.
We need errors smaller than the neighborhood gap but only a polylogarithmic loss on the final weighted loads.

\subsection{Capacities and degrees}\label{sec:capacities}

With no board, bisect by number of colors and balance capacities by sorting at each division and sending one of each consecutive pair to each side.
For a short-label support of negligible fraction pair the shortest counts consecutively, so at each split
each child has at most the ceiling of half the parent's number of such labels.
Thus each leaf has at most one for sufficiently large graph order at fixed scales.
If a forced size ties an ordinary minimum, put the forced ones first.
In the board case use the randomized sorted divisions of \secref{prune} with the same convention.
The child capacity fractions are \(1/2+O(1/T)\) at size \(T\).
In a leaf with an exceptional size use the leaf mean for each color's \emph{fractional} target during the splits, keeping the true leaf total.
The target weights \(p g_i/|Y|\) of \secref{matrix}, with these replacements, are within \(O(1/L)+o(1)\) of one in the small case.
In the mixed case we will have the stronger uniform count estimates below. A fixed-scale negligible fraction of the colors has short counts.
Hence all terminal means are at least \(L^{9900}\), also after omitting a short label.

With a board take \(\chi=L^{-0.005}/10\) as the admission threshold at a leaf and \(b=1/100\) as the pruning exponent.
By \secref{targets} the forbidden fractions at the root are below \(L^{-800}\) for sufficiently small \(t\).
The exceptional fraction at size \(T\) will be at most \(T^{-2000}\).
Indeed \(2T^{-1/8}/\chi=o(T^{-b})\) uniformly for \(T\ge L\) as \(L\) grows.
The root loss is \(O(L^{-800}/\chi)\), which need not vanish in graph order at fixed \(L\).
Use the mean class size \(\bar h\) as the unit of a column target.
Individual fractional totals within a leaf may be nonintegral, since the totals over leaves and their ancestors are integral.
The construction in \secref{matrix} has terminal upper factor \(1+\upsilon=1+O(1/L)+o(1)\).
Inverse-weight tests for each excluded color start at \(O(L^{-2000})\), and those for exceptional sets at size \(T\) start at \(O(T^{-2000})\).
The concentration argument in \secref{flips} works for any fixed polynomial incidence bound because the sums of weights at each block are exponentially small.

For every color of the board, on its path test membership in the column forbidden set with weight \(L^{600}/\bar h\), where \(\bar h\) is the mean class size.
These are admissible coefficients since \(\bar h\ge L^{9900}\). \eqref{eq:e12} gives terminal fraction \(O(L^{-800}+L^{-600-1/2})\) including inverse factors.
At a vertex the board bound holds by admission of its leaf.
For the ordinary degree and neighborhood tests of \secref{plaindeg} or \secref{boarddeg} the accumulated
normalized errors down to leaves are \(O(L^{-1/20})+o(1)\), plus the terminal factor error just noted.
Starting with defect at least \(s^2\) and the number of colors asymptotic to the degree scale, these imply
\eqref{eq:leaf} with room, including the potential deletion of one label.
We only use the bisections up to this point and the extra tests below.

For mixed \(X\) take \(P\) colors, some temporary, in balanced counts as specified in \secref{targets}.
The one short label in the one-unit shortage can be treated as an ordinary balanced count here, fixed at a temporary name.
We want actual endpoints in temporary colors to have induced maximum degree at most \((\lambda+O(t^{0.1}))P\).
If the real fraction \(q/P\le2t^{0.1}\) this follows from the original bound.
Otherwise split the labels at the root into real and temporary ones.
For every endpoint count its actual neighbors assigned to the temporary group, using as coefficient at an
object half the number of its endpoints adjacent to that endpoint.
These coefficients are at most one and their row and column sums are \(O(P)\).
Here the real fraction may be small at fixed \(t\), so the following implementation avoids any precision loss.
The class counts can differ by one, and \(\bar h\ge L^{9900}\).
The two capacity fractions differ \emph{relatively} from color fractions by \(O(L^{-9900})\).
At the root the independent rounded blocks of \secref{simplebisect} with those probabilities therefore
give all normalized degree and edge-count estimates to \(O(L^{-9900})+o(1)\) (constants from dividing a
vanishing error by a fixed positive fraction are allowed).
Then bisect within each group normally.

For estimates involving colors use all-zero coefficients on temporary colors where specified.
In using the split, counts on both sides of it are balanced.
The bounded construction supplied the corresponding endpoint estimate in \secref{bounded}.

\subsection{Linear tests across palettes}\label{sec:linear}

For a vertex \(x\) write \(\mathcal P(x)\) for its current palette.
For a node \(C\) put \(F_x(C)=1\) in \appref{plain}.
In \appref{board} it is the corrected probability mass of \(C\) at \(x\) divided by the fraction of labels in \(C\), as defined in \secref{matrix}.
Use the abbreviation \(F_x=F_x(\mathcal P(x))\) at an assigned vertex.
For a light entry divided by \(s^{1/4}\), the initial sum divided by palette size is at most
\(2s^{0.65}\). \eqref{eq:e12} or \eqref{eq:d12} bounds its normalized descendant sums by
\(O(s^{0.65}+L^{-1/2})\).
For a specified leaf color, test that one entry at each member choosing that color, a type 1 test with \(\mathcal B=O(s^{1/4})\).
The incidence bound follows by summing over colors in the leaf and the entry sum of two at each object.
This proves the requested light load.

For \eqref{eq:neighbor} propagate \eqref{eq:d13}, with inverse denominators as in \secref{boarddeg}, using
\(\mathcal W\) divided by its maximum row sum (omit zero \(\mathcal W\)).
Write \(s_{\rm opposite}=s_B\) when coloring \(X\), and \(s_A\) in the transposed argument.
For every object \(x\) and possible color \(j\) at the leaf,
\begin{equation*}
       \sum_{z\sim x}\avg_{l\in \mathcal P(z)} \mathcal W_{jl}
             \le C s_{\rm opposite}^{0.95}.
\end{equation*}
The column estimate follows by symmetry exactly as in \secref{plaindeg}.
Apply the type 1 test with coefficients \(\mathcal W_{jl}\) for \(z\) and \(l\) in this sum, zero elsewhere, and \(\mathcal B=O(s_{\rm opposite}^{0.95})\).
The total per \(z\) for the one test is at most the row sum.
Across all tests the incident coefficient sum is polynomial in \(L\) after normalization, by the same symmetry calculation at the leaf.
This gives \eqref{eq:neighbor} regardless of how the mass is distributed among paired blocks.

For \eqref{eq:budget} on a large first side, for each \(i\) propagate the average-weight test of \secref{plaindeg}.
Here the initial value is \(O(s_A^{0.9}/\theta^2)\).
One can use \(8/(\theta T)\) as the rescaling bound at every node size \(T\).
The accumulated additive error is \(O(1/(\theta\sqrt L))\) by geometric summation and the multiplicative factor is bounded.
In the possible initial split of mixed \(X\) use the same averaging calculation with its two different
fractions, increasing the rescaling by a fixed factor depending on \(t\) at the root only.
The error there vanishes in order apart from the relative count error already noted.
At the leaves use the type 1 test for entries \(w_j\) at objects marking \(i\).
With \(L=L(t^\kappa)\), take \(\mathcal B=L(t)^{-2000}\).
The maximum entry and total sum conditions follow from the weight bounds in \secref{targets} and the displayed propagation estimates.
In particular \(s_A^{0.9}/\theta^2=o(\mathcal B)\) and \(1/(\theta\sqrt L)=o(\mathcal B)\).
The per-vertex coefficient sum is at most \(2/\theta\le \mathcal B L^{0.01}\) and the number of marks per object is at most \(2/\theta\).
Thus even after the polylogarithmic loss \eqref{eq:budget} holds.

In both cases of the initial split the bisection tests just described have the required polynomial incidence.
For the unequal split one may take one root division followed by synchronized halving of the two groups while their sizes are above the leaf threshold.
For the averaging tests of \eqref{eq:neighbor}, which are the only neighbor tests crossing palettes, entries with any temporary argument are zero.
For \eqref{eq:budget} temporary weights vanish as well.
Thus the two groups can equally be finished separately.

\subsection{Input estimates for private positions in the mixed case}\label{sec:private}

In addition to \eqref{eq:neighbor} on \(Y\) we need estimates at the free inputs of \(A\).
Consider the coloring of the remaining \(Y\) after the temporary assignments \(z\mapsto b_z\).
Here \(s_A=t^\kappa,\ L=L(t),\ p\sim Q\), and \(|Y|=(\alpha+O(t^{0.8})+o(1))PQ\) with \(\alpha\) bounded away from zero.
These size bounds follow from \secref{ycounts} and the bound on the total number of pairs.
In the application the mean is comparable to \(P\), and the true counts differ from their mean by at most \(o(P)+O(s_A^{0.9})P\).
Use the notation
\begin{equation*}
 r_{u,l}=|N_A(u)\cap C_l|/P\ (l\ne i,\ u\in C_i),\qquad r_{u,i}=0 .
\end{equation*}
Let \(\nu_u=t^{0.2}\) on ordinary inputs, \(\nu_u=\delta_A\) on satellites.
For \(u\in C_i\) define \(S_u=\{y\in Y:\exists z\in Z\cap N_A(u),\ U_y\cap N_B(b_z)\ne\varnothing\}\).
We take the union over all such \(z\) before counting.
We obtain
\begin{equation}
 \begin{split}
 \frac1P\sum_{y:\chi_Y(y)=i}\sum_{z\sim y} r_{u,\chi_Y(z)}&\le \nu_u\,(\log L)^{O(1)},\\
 \#\{y\in S_u:\chi_Y(y)=i\}
              &\le P \nu_u\,(\log L)^{O(1)} .                     \label{eq:input}
 \end{split}
\end{equation}
Here \(b_z\) are the fixed images of temporary endpoints. Also the number of paired \(Y\) objects in each color is at most \(t^{0.2}P\).

For the second bound use the fixed-subset test \eqref{eq:e12} with coefficients \(\mathbf{1}_{S_u}(y)/(P \nu_u)\).
Indeed \(|S_u|\le(\nu_u+2s_A^{0.95})PQ\).
At the root its normalized total is bounded by the exterior degree and at most \(2s_A^{0.95}P\) own paired endpoints, each allowing at most \(Q\) objects.
The same test with weights \(1/P\) on all paired \(Y\) objects starts at \(O(t^{0.95})\).
Thus \eqref{eq:e12} gives sums at the leaves \(O(L)\) and \(O(L(t^{0.95}+L^{-1/2}))\), respectively.
These linear tests at actual color \(i\) are of kind 2, since \(P\) grows at fixed \(t\), and there are at most \(O(PL)\) active inputs at a vertex.
This proves both assertions.

For the first bound put \(\mathcal R_{u,l}=r_{u,l}/\nu_u,\ \mathcal U=\mathcal V/t^{0.2}\).
Their row sums are at most one, \(\mathcal U\) is symmetric and \(\sum_{u\in C_i} \mathcal R_{u,l}\le P \mathcal U_{il}\).
For each \(i\in\mathcal P(y)\) and \(u\in C_i\), track
\[
 \begin{aligned}
 Z_{yi}&=\sum_{z\sim y}F_z^{-1}\avg_{l\in\mathcal P(z)}\mathcal U_{il},\\
 H_u&=\frac1P\sum_{y:i\in\mathcal P(y)}\sum_{z\sim y}
 (F_yF_z)^{-1}\avg_{l\in\mathcal P(z)}\mathcal R_{u,l}.
 \end{aligned}
\]
Here \(\avg\) denotes the arithmetic mean.
The propagation of these two sums is proved in \secref{boarddeg}.
It gives \(Z_{yi}\le3\) and \(H_u=O(T)\) at palette size \(T\).
Thus the raw coefficients in the type 2 test at the leaves
\begin{equation*}
             P^{-1}\mathbf{1}_{j=i}\mathcal R_{u,l}
       \quad(y\sim z,\ j\in \mathcal P(y),\ l\in \mathcal P(z))
\end{equation*}
sum to \(O(L^2)\).
The column estimates in \secref{boarddeg}, or summing first over \(u\) and using symmetry of \(\mathcal
U\) and the \(Z\) bounds, give polynomial total incidence at a vertex.
We supply the additional argument needed for \emph{vanishing} individual changes. A bounded effect per vertex would be insufficient here.

During the bisections down to size \(T_0\asymp P^{1/4}\) include extra linear tests.
If the root already has size smaller than this, use the trivial root bounds below.
First, for every \(y\) and every \(u\) in a row of its palette track the \(Z\) test using \(\mathcal R_{u,l}\) instead of \(\mathcal U_{il}\).
The recurrence of \secref{boarddeg} uses just row sums at most one.
Its column cost is at most \(P\) times the corresponding cost for \(\mathcal U\), by summing over \(u\).

Next form a symmetric relation \(E\) on colors, joining \(i,l\) if \(\mathcal R_{u,l}\ge P^{-3}\) for some \(u\in C_i\), or the reverse.
It has degree at most \(2P^4\) by \(\sum_{u\in C_i}\mathcal R_{u,l}\le P \mathcal U_{il}\) and symmetry.
Include the \(Z\) tests for \(E/(2P^4)\), and the individual tests at \(z\) for \(l\in \mathcal
P(z),\ i\in E(l)\) counting its neighbors in the palette of \(i\) with inverse denominators.
The latter have bounded normalized initial value and use \eqref{eq:e12}.
Their column cost is polynomial in \(T\).
In fact at \(y\) sum over \(z\sim y,\ l\in \mathcal P(z),\ i\in \mathcal P(y)\cap E(l)\), bounded by
\(O(P^4 T)\) times the sum of the normalized \(E\) tests at \(y\) before the inverse factors.
Here \(P=O(T^4)\) throughout.
These extra tests have the same block changes as ordinary linear degree or \(Z\) tests, and only enlarge polynomial incidence bounds.

At the stopping size it follows that \(\sum_{z\sim y}\sum_{l\in \mathcal P(z)}\mathcal R_{u,l}=O(T_0)\)
for the indicated \(u\) and that \(z\) has \(O(T_0)\) neighbors in the palette of \(i\) for every
indicated pair.
Both statements persist by restriction.
At the root if smaller, the total degree bound suffices.
Thus the raw incidence at a single \(y\) in the first role is \(O(T_0/P)\), and at a \(z\) in the second role it is \(O(T_0/P)+O(T_0^2 P^{-3})\).

For the latter use the individual bound if even one relevant \(l\) has large entry, otherwise there are
\(O(PT_0)\) possible \(y\)'s and the sum of entries is at most \(O(T_0P^{-3})\) before multiplication by
the population bound divided by \(P\).
This proves the required vanishing for type 2, without comparing \(P\) and \(Q\).
Applying \secref{terminal} proves \eqref{eq:input}.
The reason to estimate these sums at actual colors is that bounding every contribution by its largest
value on the two terminal palettes could cost \(L^2\delta\).

\section{Temporary vertices in the mixed case}\label{sec:mixed}

Take limits at fixed \(t\), writing \(|S|/n\to\alpha,\ k=P-q,\ k/P\to\lambda,\ l=Q-p=o(Q)\).
The extracted \(B\) cores have full-graph defect \(O(\delta)\) at every member, by \secref{extract}, so \(\alpha\ge \omega/2\).
Their size bounds imply \(|\lambda-\alpha|=O(t^{0.95})\).
Use \(P\) names on \(X\), of which \(k\) are temporary.
Color \(X\) as above with balanced counts and \(h_j\ge l\) on the real names.
Indeed \(|X|=n-pP+\sum d_i\ge lP-1\), and in a one-unit shortage use a temporary name.
No parity exception arises with \(P\) names since in the all-two case the complement has minimum degree at least half its order.
Let \(Z\) be the actual endpoints in temporary classes.
We have \(|Z|=o(n)\) in order, and
\begin{equation*}
                 \Delta(A[Z])\le(\alpha+O(t^{0.1})+o(1))P .
\end{equation*}
Use all endpoints at a pair. We do not need a gap on \(A[Z]\).

\subsection{A sparse placement using repeated exclusions}\label{sec:place}

For \(v\in S\) put \(T_j(v)=|N_B(v)\cap D_j|/Q\).
Discard as possible images those \(v\) with \(\sum_j T_j(v)>t^{0.4}\).
By \secref{extract} this removes \(O(t^{0.55})n\) vertices.
On the remaining \(m\) vertices the induced graph \(F\) has
\begin{equation*}
         m=(\alpha+O(t^{0.55})+o(1))PQ,\qquad W_{F,Q}\ge \omega/3 .
\end{equation*}
This follows by deletion monotonicity and the defect contribution of the cores.
Complete the target as in \secref{completion} to degrees between \((1-\beta)Q'\) and \(Q'=(1+O(\beta))Q\), retaining mean defect at least \(\omega/4\).
Take \(\beta>0\) arbitrarily small in terms of \(\omega\).
Write \(F^+\) for the completed graph.
All original \(T_j\) tests use the uncompleted graph.
Put \(d=m/Q'\).
The source bound is at most \((1+O_{\omega}(\beta+t^{0.1})+o(1))d\).

We use the weighted placement argument proved in \appref{sparse}.
Fix a small sampling probability \(\mu>0\) depending only on the mixed-case lower bound.
At high-degree source vertices \(x\), of degree at least \(0.9d\), seek \(g_0 m\) target centers with two
retained neighbor images, for \(g_0>0\) depending only on \(\omega\).
Choose a subset of the source meeting every neighborhood in at most \(2\mu d\) vertices and each high
neighborhood in at least \(\mu d/2\), by independent sampling at rate \(\mu\).
Each failure has probability \(\exp(-\Omega_\mu(d))\) by \secref{probability}, since the source degree is at most \(1.1d\) for sufficiently small errors.
It shares a variable with \(O(d^2)\) others, so Lemma~\ref{lem:avoid} applies with weights \(d^{-3}\).
Let \(T\) be the sampled set.
As in \secref{tickets}, each of its members proposes an independent uniform target. A ticket at a pair of
inputs records a common neighbor of their proposals with mass \(1/Q'\).
In the ticket argument take \emph{all} pairs of distinct sampled neighbors but allow a ticket only if their proposals are distinct and nonadjacent.
Then even an adjacent source pair can be retained.
Expected unconstrained ticket mass per pair is
\begin{equation*}
    \frac{\sum_v ((d_{F^+}(v))_2-2e(F^+[N(v)]))}{m^2 Q'}
             \ \ge\ c_{\rm pair}/d ,
\end{equation*}
where the neighborhoods are in \(F^+\) and \(c_{\rm pair}>0\) depends only on \(\omega\). The mean defect of \(F^+\) gives the first of the estimates
\[
 \frac1m\sum_v \frac{2e(F^+[N(v)])}{(Q')^2}\le1-\omega/4,\qquad
 \frac{(d_{F^+}(v))_2}{(Q')^2}\ge1-O(\beta+1/Q').
\]
The second follows from the degree completion.
The lower bound is uniform in sufficiently small \(\beta\).
The truncation of centers and inputs costs \(O(\mu^3 d)\) in expectation by the falling factorial and conditional overlap estimates of \secref{tickets}.
Changing a proposal costs at most one unit in maximum feasible mass.
The conflict-loss proof there uses only that the two endpoints of any actual ticket cannot conflict with each other.
Conditioning on outside witnesses still bounds each oriented pair factor by \((Q'/m)^2\), since dropping the restriction on their images increases it.
The ordered disjoint-pair estimate follows.
Choose \(\mu\) sufficiently small in terms of \(\omega\) and then \(g_0\) from that estimate.
Choose \(\beta\) and \(t\) small enough that the relative excess in the source bound is below \(g_0/4\).
Once the preliminary placements are kept, each further vertex has at least \(2\gamma m\) options with
\(\gamma>0\) depending only on \(\omega\), since at high vertices repeated exclusions save \(g_0m\), at
others the degree slack suffices, and used images cost only \(o(n)\).

Put \(U_i(z)=|N_A(z)\cap C_i|/P\) with a one in the own row at a paired endpoint. For the placement \(z\mapsto b_z\) require
\begin{equation}
 \begin{split}
  &|N_B(v)\cap b(Z)|/Q \le L(t)^{-1500}\quad(v\in B),\\
  &\sum_{z} U_i(z) T_j(b_z)\le t^{0.2}\quad(i,j),\\
  &\sum_{z\sim_A u,\ z\in Z} T_{\chi_X(x)}(b_z)\le t^{0.2}
                   \quad(u\in U_x,\ x\text{ real}).             \label{eq:placement}
 \end{split}
\end{equation}
The first family satisfies \eqref{eq:f3} in order, including the bound on total tests per input.
For the others \(\sum_z U_i(z)\le 3s_A^{0.9}P,\ \sum_i U_i(z)\le2,\ \sum_v T_j(v)\le t^{0.95}Q\).
Each coefficient is at most \(t^{0.4}\), each expected sum for independent uniform images is
\(O_{\omega}(t^{0.95})\), and the sum of expectations per input across the tests is \(O_{\omega}(1)\).

For the last family count at most \(P\) adjacent centers per \(z\) and use the average \(O_{\omega}(t^{0.95}/P)\) for each prescribed column.
In \secref{certs} use the indicated tolerances divided by four, and \(K_1\ge\max(4,1/\gamma)\) independent of \(t\).
For the first family the minimum occupied level tends to infinity at fixed \(t\).
For the other two the lower bound on the certificate length is of order at least \(t^{-0.2}/(1+|\log t|)^2\), since \(2^{-j}\le 2t^{0.4}\).
Hence their incident weight tends to zero as \(t\) decreases, and the sum of expected contributions times
the constant in \secref{certs} is below the tolerance.
These are precisely the estimates needed in the conditional induction and counting extension of \secref{tickets} and \secref{extension}.
In particular the loss \(\exp(o_t(1)d)\) in the preliminary exponential estimates can be made smaller than the fixed mixed-case rate.
This proves \eqref{eq:placement} together with injection and absence of conflicts on \(Z\).
The transposed saving avoids a constant depending on the very small gap on \(X\).

\subsection{The remaining board and the row counts}\label{sec:ycounts}

Remove the used singletons from \(Y\).
Impose the opposite-mark prohibition budgeted in \eqref{eq:budget} and forbid \(i\) at \(y\) if \(\sum_{z:b_z\in N_B(U_y)}U_i(z)\ge\theta\).
The latter costs at most \(4L(t)^{-1500}Q/\theta\) colors per object and at most \(3s_A^{0.9}PQ/\theta\) objects per color.
Thus the board meets the bounds of \secref{targets}, since the deletion is negligible in order and \(\alpha\ge \omega/2\).

In real column \(j\) put \(z_j=f_j+h_j-l\) holes.
Starting at row one, use the next \(z_j\) consecutive rows in cyclic order, resuming at the following row for the next column.
They are nonnegative and at most \(t^{0.95}Q+o(Q)\).
Write \(e_i\) for the resulting row totals, differing by at most one, and \(t_i\) for the number of temporary pairs of row \(i\).
Use
\begin{equation*}
                         g_i=k+e_i-d_i-t_i .
\end{equation*}
All counts are at least \(\alpha P/2\), and their distance from their mean is at most \(2s_A^{0.95}P+O(1)\).
In particular the relative error is below \(L(t)^{-100}\) for sufficiently late indices.
The identities
\begin{equation*}
  q-e_i+x_i-t_i+g_i=|C_i|-2t_i,\qquad
  p-z_j+y_j+h_j=|D_j|
\end{equation*}
show that the total is exactly the remaining \(|Y|\).
Indeed \(|Z|=\sum_{j>q}h_j+\sum_i t_i\), so summing the two identities and eliminating the number of
nonholes gives \(\sum_i g_i=n-|Z|-\sum_j|D_j|+\sum_j y_j\).
This uses the \emph{object} count on \(Y\), including one per pair, and the removal of both endpoints of each temporary pair.
Use Sections~\ref{sec:terminal} and~\ref{sec:propagate} to color \(Y\). A row has at most \(t^{0.2}P\) blue doubles before cancellation by \secref{private}.
Thus even after cancellations it has at least \(\alpha P/3\) private \(Y\) positions, since only a double can disappear this way.

\section{Completing the packing}\label{sec:finish}

\subsection{Holes, doubles and private positions}\label{sec:positions}

Use the hole set of \eqref{eq:b4} in the small case or the cyclic one of \secref{ycounts} in the mixed case.
Treat a real row-side object as red and a column-side object as blue.
Only real objects enter the cells.
Place a red double for each pair in \(X\) at its own row and assigned column.
Place a blue double for each pair in \(Y\) at its assigned row and own column.
Two of the same color cannot coincide by properness.
Opposite colors cannot coincide by the opposite-mark prohibition and the two markers.
Cancel a double on a hole together with the hole, returning both endpoints as free core vertices.
From now on keep only uncanceled objects in the placement.
All upper bounds on loads and weighted costs persist by restriction.

A regular cell outside the holes and doubles pairs one free vertex from each core. A red double pairs its
two endpoints in a fixed order to two free vertices of the column. A singleton object of \(X\) has one
private position in its column for a free vertex there.
Use the transpose for blue.
If a double was canceled, its cell is a regular cell.
By the margin identities in \secref{targets} and \secref{ycounts} the number of positions in each line equals its free population.
For example canceling a red double and its hole raises the number of free row positions by two and does not change the free column count.
We use the following names for the resulting positions.

\begin{itemize}

\item A grid position has two free ends.
\item An \(X\)-position has a specified endpoint of \(U_x\) and a free end in \(D_{\chi_X(x)}\), including both positions of a red double.
\item A \(Y\)-position is its transpose.
\end{itemize}

In the mixed case the fixed temporary pairs never cancel.
All upper bounds on loads survive dropping canceled objects.
Opposite doubles cannot coincide by the marks.
Free populations are within \(O(t^{0.9})\) in relative size of \(P\) and \(Q\).
The number of private \(X\) positions per column is negligible in units \(Q\), and similarly for \(Y\) per row in the small case.
In the mixed case the private \(Y\) count lies between \(\alpha P/3\) and \(2P\).
Call a free core vertex an input and a position for it on its line an output.
An assignment of one input to one output on that line is a claim.
For clarity the estimates in this section are taken on the diagonal with negligible-in-order terms smaller than all fixed powers in use.

\subsection{Allowed assignments and their probabilities}\label{sec:claims}

Build a bipartite graph of allowed claims on each line.
First, in row \(i\) disallow at grid or blue double positions in column \(j\) neighbors of specified \(X\) endpoints colored \(j\).
Second, at a private \(Y\)-position of object \(y\) disallow neighbors of specified \(X\) endpoints of objects \(x\) with \(B_{\chi_X(x)}(y)\ge\tau\).
Impose the transpose.
At private positions also disallow conflicts with any fixed temporary endpoint by rejecting a claim that
would form an edge on both sides against a fixed match \(z\mapsto b_z\).

At a grid output in a row these rules lose at most \(1-\delta_A/5+t^{0.1}\) in units \(P\), since an own marker cannot be retained there.
At a private \(Y\) output the mark test and the light bound give at most \(4\theta/\tau\) for the second rule and \(2\theta\) for the first (when applicable).
The fixed matches cost at most \(\theta\) by the board.
At a private \(X\) output the latter cost is at most \(t^{0.2}\) by \eqref{eq:placement}.
The other bounds transpose.

At an input the first two rules cost at most four times its number of adjacent specified object endpoints,
using the uniqueness of an entry at least \(\tau\) per cell.
Own paired endpoints cost at most \(2t^{0.95}P\) in the adjacency count, or its transpose.
Fixed-match costs are negligible at column inputs by the private count, and bounded at row inputs by twice the second bound of \eqref{eq:input}.

For a possible free end \(v\in D_j\) and an \(X\)-position belonging to \(x\) there, define
\begin{equation*}
 \mathcal L(v,x)=\frac1Q\sum_{x'\sim x}|U_{x'}|\,|N_B(v)\cap D_{\chi_X(x')}| .
\end{equation*}

Reject claims with \(\mathcal L(v,x)>\sigma\). In the mixed case sum only over real objects here. The other private positions use the transpose.

For this last restriction the lost fraction at an output is at most \(2t^{0.1}/\sigma\) by \eqref{eq:neighbor}.
At a mixed row input the loss fraction is bounded by \(4\nu_u(\log L)^{O(1)}/\sigma\) by \eqref{eq:input}.
Elsewhere the input cost is at most the negligible private count.
For ordinary inputs the total loss fraction is \(o(\delta_A)\) or \(o(\delta_B)\), and for satellites it
tends to zero before the satellite rule, since \(\delta_A/\sigma\to0\).

Here and below an estimate in units of the line scale converts to one in the free population by a factor \(1+O(t^{0.9})\).
In particular the missing fraction of either free population is much smaller than the guaranteed grid choice fraction.
For a row input the mixed loss before imposing its satellite restriction is bounded, in units of \(P\), by
\begin{equation*}
 O_{\omega}\big(t^{0.95}+\nu_u(1+\log L)^{C_{\rm log}}(1+\sigma^{-1})\big)
\end{equation*}
for some absolute \(C_{\rm log}\), using the two different tests in \eqref{eq:input}.
For an ordinary input this is \(o(\delta_A)\).
For a satellite it is \(o(1)\) and thus smaller than \(\alpha/40\) eventually.
In particular there is no palette-size power in this loss.

In the small case send satellites only to grid outputs retaining at least half the line scale in ordinary inputs.
Use this rule also in mixed columns.
These outputs comprise all but a vanishing proportion of the line, by summing first-rule losses over the line and using \secref{extract}.
In a mixed row send satellites only to private \(Y\) positions, with at least \(\alpha P/4\) choices.
The relative output losses there tend to zero.
All grid outputs retain at least \(\delta_A P/10\) or \(\delta_B Q/10\) ordinary choices.
Lemma~\ref{lem:hall} now gives a bijection on each line.
More explicitly, small input sets have enough outputs at one input, larger ones include an ordinary
member, and those missing fewer than the minimum output count see the whole line.
At an ordinary claim one may exchange with at least half the available inputs at that output since the
ordinary input loses less than one third of this number elsewhere.
At a satellite claim at least a fixed positive fraction of the line is available for exchange, even after
excluding four other claims and auxiliaries, by the prescribed output type.

Use masses \(2/b_e\) for an ordinary claim at output \(e\) with \(b_e\) allowed inputs, \(16/N\) for a
grid satellite and \(16/(\alpha P)\) for a private satellite.
For example, at a prescribed mixed satellite claim the set of inputs currently occupying its allowed private outputs has size at least \(\alpha P/4\).
The output of the claim excludes only \(o(P)\) of these, leaving at least \(\alpha P/8\) even after omitting the bounded set of used auxiliaries.
For a satellite at a grid claim the corresponding intersection has size at least \(N/3\), since it can use
all but \(o(N)\) outputs and its prescribed output admits at least \(N/2\) ordinary inputs.

At any output the sum of the indicated masses is bounded by three.
At an input the sum is bounded in terms only of \(\omega\), since the exceptional grid outputs with fewer
than half the scale in allowed inputs have fraction \(O(t^{0.9})\) by the total first-rule load.
Every point mass on a line of scale \(N\) is bounded by \(C/N\), \(C=O_{\omega}(t^{-1/2000})\), with the
stronger \(C_B/Q,\ C_B=O_{\omega}(1/\delta_B)\) in columns and \(O_{\omega}(1/N)\) at all private
positions.
Satellite mass at a given output is \(O_{\omega}(t^{0.7})\).
Choose independently on every line a uniform bijection among those obeying the lists.

For an event prescribing at most four consistent claims, the product of their masses bounds the
probability conditional on avoiding any collection of events using none of the same inputs or outputs.
Indeed, in each bijection exchange each prescribed entry with a distinct auxiliary entry outside the prescription.
For \(u\mapsto t\) choose a current input allowed at \(t\) whose current output is allowed at \(u\).
The numbers of choices are the reciprocals of the upper masses or larger, by the preceding estimates.
The new entries all involve prescribed coordinates, so no avoided nonneighbor is created.
The new preimages of the prescribed outputs recover the auxiliaries and hence the original outcome.
Counting in these uniform finite spaces gives the bound.

\subsection{Avoiding all conflicts}\label{sec:conflicts}

Forbid the simultaneous claims specifying two matches whose two ends form an edge on each side.
For two grid cells on the same row forbid the two column claims already if the specified \(B\) ends are adjacent, and use the transpose on the same column.
Ignore inconsistent prescriptions.
Two events are adjacent if they share any input or output of any of their claims. A charge is the sum of
the products just described at an individual coordinate.
We record how every estimate is paid for, because a bound proportional to a large inverse palette tolerance times a fixed interface would be insufficient.

\begin{itemize}

\item Fixed pairs against each other have already been checked, and against private positions are covered by lists.
Against the grid the cost at an output is \(O(C^2 t^{0.2})\) by \eqref{eq:placement}.
At a row input use \(\sum_j T_j(b_z)\le t^{0.4}\) per neighboring endpoint, at a column input use at most
\(L(t)^{-1500}Q\) neighboring images and \(\sum_i U_i(z)\le2\).
Thus both charges vanish.
\item Two grid positions on a shared line use the two-claim events just defined.
At an ordinary input the cost is \(O_{\omega}(Ct^{0.2})\).
At a satellite sum the neighboring input's total mass first and use the satellite point bound at its column or row.
This gives \(O_{\omega}(\delta_A+\delta_B)\).
At the output use the ordinary estimate and the satellite fraction with at most \(O(C)\) cost per satellite claim before its own mass.
For distinct lines in both directions, at a claim with its possible mate summed, the product of relative
exterior degrees times \(C^2\) is \(O(C^2 t^{0.2})\) when the mate is ordinary.
Otherwise use \(O_{\omega}(C^2t^{0.7})\) after the mate's mass.
This calculation is symmetric in the side of the fixed claim.
Indeed at a grid cell with chosen inputs \(u\in C_i,v\in D_j\), the two other claims are determined by the
two exterior neighbors \(u',v'\) if the corresponding cell exists.
Their mass sum is at most
\begin{equation*}
       C^2\frac{d_{\rm ext}(u)}P\frac{d_{\rm ext}(v)}Q .
\end{equation*}
For a shared row and a column satellite input \(v\in D_j\), sum instead over its exterior neighbors \(v'\) first.
Each \(v'\) lies in a specific column and its total mass over rows is bounded.
At each such row the prescribed input \(v\) has mass at most \(16/Q\), giving a constant times \(d_{\rm ext}(v)/Q\).
The row version is identical.
\item At two private positions of one type, the two endpoints of the same object form a nonedge.
Different adjacent objects have different colors.
At an output sum over the two endpoint claims, costing at most \(2 C^2 t^{0.1}\) by \eqref{eq:neighbor}.
At a private input the other-end mass per permitted claim is \(O_{\omega}(\sigma)\) by the final list test
and the \emph{private} point bound, and the input mass is bounded.
\item A private \(X\) position opposite the grid on the same column is dealt with by the first rule.
For different columns, the private input is ordinary.
At a private claim the cost is \(O(C^2 t^{0.2})\) by its exterior degree.
At a grid output or grid row input the calculation below costs \(O(C^3 t^{0.95})\), by the \(\mathcal W\) row sums and cell load at most \(1+t^{0.1}\).
At a grid column input it costs \(O(C^3\max_j h_j/Q)\), negligible in order.
The transpose applies to \(Y\) in the small case.
In the mixed case for \(Y\) the transposed estimate at a grid row input uses its ordinary exterior degree
and costs \(O(C^3 t^{0.2})\) since the private counts are \(O(P)\).
At a private output use the ordinary estimate plus \(O_{\omega}(C^2 t^{0.7})\) for satellite mass.

At a mixed private row satellite input \(u\) sum first over each neighboring grid input in another row and its claim in a column \(j\).
In that column the sum over private positions in \(u\)'s row, including the private and grid column
claims, is bounded by \(O_{\omega}(C_B/P)\sum_{y:\chi_Y(y)=i} B_j(y)\).
This follows by summing over possible adjacent vertices of \(D_j\) for each specified endpoint.
The grid row input has bounded total mass.
There are at most \(\delta_A P\) such neighbors, giving \(O_{\omega}(\delta_A/\delta_B)=o(1)\).
This last calculation is the reason for taking the smaller satellite cutoff on \(A\) in the mixed case.
\item For opposite private positions either large entry at threshold \(\tau\) excludes the event by the second rule.
At either output sum the two entries over the other color classes as detailed below.
The cost is \(O_{\omega}(\tau+\theta)\) by the light bounds and entry sum at most two.
At an input sum over neighboring specified endpoints, using the bounded cell load and the two private point bounds.
Their number is at most the exterior degree plus the paired endpoints in its own core.
This gives \(O_{\omega}(\delta_A+\delta_B+t^{0.95})\).
\end{itemize}

To check the private side of the \(X\) versus grid estimate directly, let the private claim use \(v\in D_j\) opposite a specified endpoint \(u\).
There are at most \(P\) choices of adjacent row input, and at most \(d_{\rm ext}(v)\) choices of adjacent column input outside \(j\).
Together they specify the grid cell.
The cost before the mass of the private claim is at most \(C^2 d_{\rm ext}(v)/Q\), which explains why it suffices that \(v\) be ordinary.
When transposed in the mixed case this estimate is used for ordinary claims and for the total satellite
contribution at an output. A satellite input there needs the different sum given above.

The \(X\) versus grid estimate at a grid output \((i,j)\), with the distinct column named \(l\), is at most
\begin{equation*}
  2C^3\sum_{l\ne j} \mathcal W_{jl}\sum_{x:\chi_X(x)=l} A_i(x).
\end{equation*}
At a grid row input, for each adjacent specified endpoint in column \(l\) the bound is \(C^3\sum_{j\ne
l}\mathcal W_{jl}/P\), with at most \(P\) such endpoints.
At a grid column input \(v'\in D_j\) it is bounded by
\begin{equation*}
 \frac{2C^3}{Q^2}
  \sum_{l\ne j}|N_B(v')\cap D_l|\sum_{x:\chi_X(x)=l}\sum_i A_i(x).
\end{equation*}
The transpose of this last expression in the mixed case keeps the factor for the ordinary exterior degree.
For opposite private claims at a fixed \(X\) output the sum is at most a constant times
\begin{equation*}
   \sum_{i:A_i(x)<\tau} A_i(x)
        \sum_{y:\chi_Y(y)=i,\ B_{\chi_X(x)}(y)<\tau}B_{\chi_X(x)}(y).
\end{equation*}
These formulas use the union definition of the entries, with at most two possible specified endpoints, and remain upper bounds when some pairs are canceled.

All charges tend to zero.
Lemma~\ref{lem:avoid} with twice the mass products as weights applies since there are at most eight coordinates per event.
The resulting bijection has no conflicts.
This contradicts the choice of the failing sequence and proves Theorem~\ref{thm:main}.

\section{Paired blocks at several scales}\label{sec:examples}

We illustrate why a bound on the defect of uncovered vertices cannot simply be followed by a much smaller exterior-degree cutoff.
Let \(m\ge4\) be an integer.
For \(P=Q=2^{2m}\) place \(2^r\) disjoint pairs of full lines at each \(4\le r\le m\).
In each line delete the cyclic distances \(1,\ldots,d/2\) from the clique and add the edges of offsets
\(2,\ldots,d+1\) to the partner, \(d=P/2^r\), directed from the first line for specifying the edges only.
The degrees are \(P-1\), and the number of paired lines is \(2^{m+2}-32\).
Use consecutive pairs, leaving the last line outside the pairs. A crossing row edge has cyclic column
distance at least two and row difference one, and vice versa for a crossing column edge.
The identity packs them, including with the last corner absent.
This argument also allows only one side paired and any number of the unused lines on that side isolated.
At one fixed level on \(B\) one may use \(\lfloor P/4\rfloor\) pairs, with the remaining columns isolated
except for one full column, to get a positive limiting fraction of vertices in paired blocks and a
positive mean defect.

The excess \(w-1/(P-1)\) at a paired vertex lies between
\begin{equation*}
 \frac{2d(P-1-2d)}{(P-1)^2}
 \quad\text{and}\quad
 \frac{(P-1)(P-2)-(P-1-d)(P-2-d)+Pd}{(P-1)^2}
 \le 4d/P.
\end{equation*}
The lower bound counts missing cross pairs in the neighborhood.
Each of the \(d\) neighbors in the opposite half misses at least \(P-1-2d\) of the same-line neighbors.
For the upper bound count just the edges among the \(P-1-d\) same-line neighbors and allow for \(Pd/2\) deletions.
Since \(P\ge16d\) and \(d\ge2\), the lower bound is at least \(d/P\).
Each level therefore contributes between \(2\) and \(8\) to the sum of the excesses divided by \(P\).
The full paired construction with all remaining lines cliques has vanishing mean defect and total excess in units of \(P\) of order \(m\).

Fix \(0<\rho\le1\) and take \(m\) sufficiently large in terms of \(\rho\).
If \(\rho/32\le d/P\le\rho/16\) and \(0\le\varepsilon\le\rho/100\), a putative part of exterior cap
\(\varepsilon P\) meeting this pair must use both halves and at least \(P-d-\varepsilon P\) from each.
This exceeds its permitted size \((1+\varepsilon)P\).
The untouched component retains defect below \(\rho\).

Even an exterior bound strictly below \(d\) forces more than \(P-2d\) vertices from each half. A whole half by itself attains \(d\).

A corresponding aggregate obstruction follows if \(0<\eta\le1\) and each admitted vertex needs \(\eta P-1\) internal neighbors.
Some half then contributes \(k\ge\eta P/3\) vertices.
For \(k\le3P/4\) the outgoing degree sum is at least \(k(P-k-d)\ge\eta P^2/16\).
For \(k>3P/4\) the regular crossing graph alone gives at least \(d(2k-(1+\varepsilon)P)\ge dP/3\).
The two lower bounds rule out total exterior degree at most \(\varepsilon P^2\) when also \(\varepsilon<\eta/16\).
This applies in particular to \(\rho_0\) at \(r=44\) for large \(m\).

In the extraction of \secref{extract} the two halves have identical defect by translation and reflection with exchange.
If their defect is at most \(s\), each half forms one core, since \(d/P=O(s)\), all members of that half
pass the clean membership test and all opposite members fail.
The crossing term for either column in \eqref{eq:neighbor} has weight \(d/Q\) on \(B\) and the core-to-\(S\) contribution is zero.
If the defect is above \(s\) the entire pair stays in the remainder and no core load is charged for it. A
split at the boundary in an irregular example may give weights \(d/Q\) at \(Q\) outside vertices instead.
This has sum \(d\) and is treated by the heavy join or the light tests.
The argument uses bounds per line and per object at every level, with no factor for the number of such pairs.
In this way the extraction can leave an intermediate-defect component in the remainder even when no partition of it meets a much smaller exterior cap.

\clearpage

\section{Packing with one fixed degree bound}\label{sec:fixed}

We turn to the second ingredient of Theorem~\ref{thm:orders}.
Apart from the notation, only the tiling lemma of \appref{tilings} and the elementary arguments of \appref{classical} will be needed from outside Sections~\ref{sec:fixed}--\ref{sec:embed}.
In particular, there is no large-degree hypothesis in this part.

\begin{theorem}[One fixed degree bound]\label{thm:fixed}
For each integer \(a\ge1\), a finite recursion gives an integer \(n_*(a)\) with the following property.
For all integers \(n\ge n_*(a)\) and \(b\ge0\), if \(G,B\) are simple graphs of order \(n\) with
\begin{equation*}
\Delta(G)\le a,\qquad \Delta(B)\le b,\qquad (a+1)(b+1)\le n+1,
\end{equation*}
then \(G\) and \(B\) pack.
\end{theorem}

\subsection{The endpoint and the two cases}\label{sec:endpoint}

In this part \(G\) is the graph to embed and \(H=\overline B\) is the host.
We use fresh notation \(r=a+1\) and \(P=\lfloor(n+1)/r\rfloor\).
Writing \(n+1=rP+j\) with \(0\le j<r\) and putting \(s=j-1\), we have
\begin{equation}\label{eq:fd-host}
n=rP+s,\qquad -1\le s\le r-2,\qquad
 |V(H)\setminus N_H(v)|=1+d_B(v)\le b+1\le P.
\end{equation}
Nonneighbors include the vertex itself.
Thus the minimum degree required of the host is precisely
\(n-P=\lceil(an-1)/(a+1)\rceil\).
The construction uses only this upper bound on the number of nonneighbors.

If \(r=2\), then \(G\) consists of a matching and isolated vertices, and
\(\delta(H)\ge\lfloor n/2\rfloor\).
For any two vertices left uncovered by a maximum matching \(M\), all their neighbors are covered and their combined degree is at most \(2|M|\).
Indeed, three incidences with one matched edge would give an augmenting path of length three.
This contradicts \(2|M|\le n-2<2\lfloor n/2\rfloor\).
Hence \(H\) contains a matching of size \(\lfloor n/2\rfloor\), which suffices.
Set \(n_*(1)=1\).

Suppose \(r\ge3\).
Each copy of \(K_r\) in \(G\) is a whole component.
Write
\begin{equation*}
G=\left(\bigsqcup_{i=1}^{K} K_r\right)\sqcup F,\qquad f=|V(F)| .
\end{equation*}
Thus \(K\) counts the complete components of order \(r\).
If \(f\) is small, we organize the host around sparse sets of size about \(P\).
For instance, a sparse part with \(P+2\) vertices may have to supply two vertices to each of two distinct cliques.
Its internal minimum degree pays for those two edges.
After balancing these parts, one potential parity problem occurs when the remaining cliques have size two.

For \(f\) large we use a different property of \(F\).
At a vertex with \(r-1\) neighbors, a uniformly random order gives each possible count of earlier neighbors probability \(1/r\).
Each earlier neighbor can rule out up to about \(1/r\) of the classes of a dense reduced graph.
Choosing the cheapest available classes thus nearly meets every cumulative demand in price order.
Nonadjacent neighbors give a strict gain at the difficult cuts in that order.
The first cut needs a separate argument at the \emph{end} of an induced three-vertex path.
We prove the strict gain, balance by continuity, repair integer discrepancies and give the embedding argument for the resulting regular pairs.

The order requirements below are collected in \secref{threshold}.
We first construct the regular pairs needed in both cases.

\subsection{Regular pairs and a reduced graph}\label{sec:regular}

A pair of disjoint sets \(V,W\) is \(\epsilon\)-regular if on every subpair of relative sizes at least \(\epsilon\) on both sides its edge density differs from the pair density by at most \(\epsilon\).
If the pair is \(\epsilon\)-regular of density at least \(d\) and \(T\subseteq W,\ |T|\ge\epsilon |W|\), fewer than \(\epsilon|V|\) vertices have fewer than \((d-\epsilon)|T|\) neighbors in \(T\).
Indeed, a set of at least \(\epsilon|V|\) such vertices together with \(T\) would contradict regularity.
We call the other vertices \emph{typical} into \(T\).

Given \(0<d<1/100\), \(0<\epsilon\le d^4\) and an integer \(m_0\ge 10/d\), define
\begin{equation}\label{eq:fd-reg}
\begin{split}
 T&=\lceil 4\epsilon^{-5}\rceil,\quad L(j)=\lceil100\epsilon^{-6}2^j\rceil,\\
 M_0&=2m_0,\quad M_{i+1}=4M_i L(M_i),\quad M=M_T,\\
 N_{\rm reg}&=\lceil100 M L(M)\epsilon^{-2}\rceil .
 \end{split}
\end{equation}
\begin{lemma}\label{lem:regular}
On \(v\ge N_{\rm reg}\) vertices a graph \(J\) has \(m_0\le m\le M\) disjoint classes of the same size \(N\), leaving out at most \(3\sqrt\epsilon\,v\) vertices.
Join two different classes in \(R\) when the pair is \(\epsilon\)-regular of density at least \(d\).
Then
\begin{equation}\label{eq:fd-deg}
\delta(R)/m\ge\delta(J)/v-5d .
\end{equation}
\end{lemma}
\begin{proof}
Start with \(2m_0\) equal classes and the leftover vertices as singletons.
Keep exceptions as singletons in every refinement.
The mean square of the cell densities in the ordered adjacency matrix, weighted by cell areas divided by \(v^2\), never decreases, by the variance identity.
With \(j\) equal classes of size \(N'\), if more than \(\epsilon j^2\) unordered pairs fail regularity, refine the sets by all witnesses, into at most \(2^j\) atoms per class.
Each failed ordered cell gains more than \(\epsilon^4\) in conditional mean square, by the subcell of relative area at least \(\epsilon^2\) and density gap greater than \(\epsilon\).
Cut each atom into pieces of size \(\lfloor N'/L(j)\rfloor\), making the remainders exceptional.
The remainders cost at most \(j2^j N^\prime/L(j)\le\epsilon^6v/100\) vertices per round.
Through \(T\) rounds the total exception is at most \(\epsilon v\), including the initial remainder.
The size bound in \eqref{eq:fd-reg} ensures \(N'\ge 2L(j)\) at every step, by induction.
Each old class yields at least one piece and at most \(2L(j)\) pieces, so the new count is between \(j\) and \(4jL(j)\).
Thus each refinement gains at least \(\epsilon^5/2\) in total energy, forcing termination since the energy is at most one.
At termination there are at most \(\epsilon j^2\) irregular pairs.
Discard classes incident to more than \(\sqrt\epsilon\,j\) irregular pairs, at most \(2\sqrt\epsilon\,j\) classes.
Averaging degrees out of a remaining class, the discarded vertices and initial exceptions cost at most \(3\sqrt\epsilon\,v\), irregular pairs at most \(\sqrt\epsilon\,v\), the class itself at most \(v/m_0\), and thin pairs at most \(dv\).
For a retained class the contribution of dense regular pairs is at most its reduced degree times \(N\).
Since \(4\sqrt\epsilon+1/m_0+d\le5d\) and \(mN\le v\), the claimed degree bound follows.
\end{proof}

\subsection{Embedding a small colored graph}\label{sec:smallgraph}

Fix
\begin{equation*}
d_s=(100r^2)^{-1},\quad \epsilon_s=(d_s/10)^{10r},\quad
 m_s=\lceil 10/d_s\rceil
\end{equation*}
and write \(M_s,N_s\) for the outputs of \eqref{eq:fd-reg} with \(d_s,\epsilon_s,m_s\) in place of \(d,\epsilon,m_0\).
The subscript here denotes this small-graph application and is independent of the remainder \(s\).

\begin{lemma}\label{lem:smallgraph}
Suppose \(2\le k\le r\), \(J\) has order \(v\ge N_s\) and \(\delta(J)/v\ge1-1/k-d_s\).
Then every properly \(k\)-colored graph of maximum degree at most \(r-1\) and order at most \(\epsilon_s v/(4M_s)\) embeds in \(J\).
\end{lemma}
\begin{proof}
By \eqref{eq:fd-deg} we find a \(K_k\) greedily since \((k-1)(1/k+6d_s)<1\).
Use one class for each color.
At each choice keep the intersections of the neighborhoods already required for every future vertex.
Choose an unused image typical into the intersections of all future neighbors.
Each intersection stays of size at least \((d_s/2)^r N\).
The used vertices and the fewer than \(r\epsilon_s N\) atypical choices cannot exhaust this, since \(N\ge v/(2M_s)\).
When only one color is used, independence alone suffices.
\end{proof}

\section{Few vertices outside complete components}\label{sec:few}

In this case the main task is to place the \(K\) copies of \(K_r\).
A sparse host part of size close to \(P\) can usually give one vertex to each clique.
The first issue is to count exactly how many rows need a second vertex or none at all.
The second is to arrange the vertices of \(F\) so that these row counts are feasible even when \(s=-1\).

Let \(C=10^6r^6\), as in Lemma~\ref{lem:dense}, and retain \(M_s,N_s,\epsilon_s\) from \secref{smallgraph}.
Define
\begin{equation}\label{eq:fd-sparse}
\begin{aligned}
 \beta_0&=1/C,\qquad c_j=(\beta_j/(2C))^{10r^2},\qquad
 \beta_{j+1}=c_j^{100}\quad (0\le j\le r),\\
 \delta&=\min\{\beta_{r+1}^2,\ \epsilon_s/(100r M_s)\}.
 \end{aligned}
\end{equation}
Assume throughout this section that \(f\le\delta n\).
Require \(P\ge\max\{c_r^{-200},4N_s\}\).

\subsection{Finding the sparse parts}\label{sec:parts}

Let \(q_j\) be the maximum number of disjoint sets of size \(\lceil(1-\beta_j)P\rceil\) spanning fewer than \(\beta_j P^2\) edges each in \(H\).
These \(r+2\) numbers are nonincreasing since a larger set can be trimmed.
Moreover \(0\le q_j\le r\), as \((r+1)(1-\beta_0)P>rP+r-2\ge n\).
Choose \(0\le j\le r\) with \(q_{j+1}=q_j=q\), and take a witnessing family \(A_1,\ldots,A_q\) for \(j+1\).
Write
\begin{equation*}
c=c_j,\quad \lambda=\beta_{j+1}=c^{100},\quad
 k=r-q,\quad \alpha=1/(100r),\quad \sigma=\alpha/(100r).
\end{equation*}
Form
\begin{equation*}
X_i=\{x:|N_H(x)\cap A_i|<\alpha P\},\qquad
 Y=V(H)\setminus\bigcup_i X_i .
\end{equation*}
The \(X_i\)'s are disjoint since membership costs at least \((1-\lambda-\alpha)P\) nonneighbors in \(A_i\).
The number lost from \(A_i\) is at most \(2\lambda P/\alpha\).
There are at most \(3\lambda P^2\) ordered nonneighbor incidences from \(A_i\) to its exterior, by summing \(P-|A_i|+d_{H[A_i]}(x)\) over \(x\in A_i\).
This bounds the additions by \(4\lambda P\).
Consequently
\begin{equation}\label{eq:fd-parts}
\begin{split}
 &|X_i\triangle A_i|\le 4\lambda P/\alpha,\quad
 \big||X_i|-P\big|\le 5\lambda P/\alpha,\\
 &x\in X_i\ \Longrightarrow\ |(V(H)\setminus X_i)\setminus N_H(x)|\le 2\alpha P,\\
 &x\notin X_i\ \Longrightarrow\ |N_H(x)\cap X_i|\ge \alpha P/2 .
 \end{split}
\end{equation}
Call a vertex \emph{good} if it misses at most \(\sigma P\) vertices in each \(X_i\) to which it does not belong.
Call all other vertices \emph{bad}.
All but at most \(20r\lambda P/(\alpha\sigma)\) vertices are good, by the preceding incidence bound and the changes of sets.
Indeed, for a fixed part one can exclude the vertices lost from \(A_i\) first.
Every other exterior vertex failing the test already missed at least \(\sigma P-4\lambda P/\alpha\ge\sigma P/2\) vertices of \(A_i\).
For \(k\ge1\),
\begin{equation}\label{eq:fd-rich}
S\subseteq Y,\quad |S|\ge(1-\beta_j/2)P
                   \ \Longrightarrow\ e_H(S)\ge(\beta_j/2)P^2 .
\end{equation}
Indeed, deleting the \(A_i\)'s from \(S\) leaves enough vertices to contradict \(q_j=q\) if the bound fails.
The removal costs at most \(2r\lambda P/\alpha<\beta_j P/2\), so we could take the remaining set trimmed to size \(\lceil(1-\beta_j)P\rceil\), using the trimmed \(A_i\)'s as the first \(q\) sets.

\subsection{Integer demands at the endpoint}\label{sec:rowdemands}

Set \(h_0=P-K\), so \(f=rh_0+s\), \(h_0\ge0\), and \(h_0\ge1\) if \(s=-1\).
Equitably \(r\)-color \(F\) by Lemma~\ref{lem:equitable}.
For \(s\ge0\) exactly \(s\) classes have size \(h_0+1\), the rest \(h_0\).
For \(s=-1\) one class has size \(h_0-1\), the rest \(h_0\).

Assign one color to each \(X_i\) and the other \(k\) colors to \(Y\). Write \(a_i\) for the size of the color class assigned to \(X_i\).
For \(s=-1,\ k\ge1\) put the short class in \(Y\).
For \(s=-1,\ k=0\) put it in an \(X_i\) of size at most \(P-1\), which exists by \eqref{eq:fd-host}.
For \(k=2,\ s>0\) put exactly one longer class in \(Y\), possible since \(s\le r-2=q\).
All other choices are free.
Denote by \(u=f-\sum a_i\) the number of vertices of \(F\) assigned to \(Y\).
In particular when \(k=2\)
\begin{equation}\label{eq:fd-parity}
u=2h_0+\operatorname{sgn}(s).
\end{equation}
A row represents one of the \(K\) complete components.
Giving \(X_i\) one vertex in each row plus its color of \(F\) would use \(K+a_i\) positions.
We account for any excess by taking two vertices of \(X_i\) in some rows and any deficit by omitting \(X_i\) in others.
The numbers of doubles and omissions are
\begin{equation*}
e_i=(|X_i|-K-a_i)_+,\quad l_i=(K+a_i-|X_i|)_+,\quad
        e=\sum e_i,\quad l=\sum l_i .
\end{equation*}
We have
\begin{equation}\label{eq:fd-counts}
|Y|=kK+u-e+l,\qquad
         e_i\le (|X_i|-P)_+ .
\end{equation}
Indeed if \(a_i\ge h_0\) then \(K+a_i\ge P\), while \(a_i=h_0-1\) entails \(|X_i|\le P-1=K+a_i\).
Assigning the short class to a part of order exactly \(P\) would demand a double even if that part had no internal edge.
If \(e_i>0\), the graph on \(X_i\) has minimum degree at least \(e_i\), hence contains a matching of size \(e_i\).
Indeed \(2e_i\le |X_i|\), and two vertices left uncovered by a smaller maximum matching contradict the augmentation test in \secref{endpoint}.
Fix these disjoint edges for double use of \(X_i\).

We bound the total number of exceptional choices.
From \eqref{eq:fd-host}, \eqref{eq:fd-sparse}, \eqref{eq:fd-parts} and \(1/P\le c^{200}\),
\begin{equation}\label{eq:fd-few}
f+|K-P|+e+l+\big||Y|-kP\big|+
                 \#\{\text{vertices not good}\}+r^2\le c^{60}P .
\end{equation}
For instance \(f\le 2r\lambda^2P,\ |K-P|\le f+1\), and \(e+l\le r(5\lambda P/\alpha+1)\).
Substitution bounds the left side by
\begin{equation*}
\left(10r^2+20r/\alpha+20r/(\alpha\sigma)\right)c^{100}P\le c^{60}P.
\end{equation*}
Thus deletions of at most \(10r^2\) times the left side still cost less than \(c^{40}P\).
In particular the demands below fit in the \(K\) distinct cliques stipulated whenever we use one exceptional demand per clique.

\subsection{Filling the residual part}\label{sec:residual}

An ordinary row has one vertex in each \(X_i\) and \(k\) in \(Y\).
Every double in \(X_i\) uses a fixed edge, and each omission there counts towards \(l_i\).
A partially filled row denotes a clique on the filled entries, with the remaining \(X\) entries still to be chosen.

If \(k=0\), then \(l=e+|Y|\).
Pair each fixed edge with one omission, on its own row.
They are in different parts because \(e_i l_i=0\).
Each vertex of \(Y\) occupies another row with one omission.
All other rows are ordinary.
There are no colors of \(F\) in \(Y\).

For \(k\ge1\) we use distinct rows for all \(e+l\) exceptions.
The table gives the demands in \(Y\). When \(q=0\), only the ordinary row occurs.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Row type & Number of rows & Vertices in the sparse parts & Vertices in \(Y\)\\
\midrule
One double & \(e\) & \(q+1\) & \(k-1\)\\
One omission & \(l\) & \(q-1\) & \(k+1\)\\
Ordinary & \(K-e-l\) & \(q\) & \(k\)\\
\bottomrule
\end{tabular}
\end{center}
For instance, take \(r=4\), \(n=4P-1\) and \(K=P-1\).
The three vertices of \(F\) receive colors of sizes \(1,1,1,0\).
If there are two sparse parts of sizes \(P+2\) and \(P-1\), each receives one of the singleton colors.
Then \(u=1\), \(e=2\) and \(l=1\).
Of the \(2P-2\) vertices of \(Y\), one goes to \(F\), two complete the double rows and three form the triangle in the omission row.
The remaining \(2(P-4)\) vertices must be paired.
This is the matching problem for which we will need the parity repair.

For general \(k\ge1\), first use only good vertices of \(Y\) in the following steps.

\begin{itemize}
\item Embed the subgraph of \(F\) on its \(k\) colors in \(Y\) by Lemma~\ref{lem:smallgraph} when \(k\ge2\).
The available order is at least \(kP-c^{40}P\), so the bound on nonneighbors gives its degree hypothesis and \eqref{eq:fd-sparse} gives \(u\le f\le\delta n\le\epsilon_s(kP-c^{40}P)/(4M_s)\).
For \(k=1\) use independence.
\item For each fixed edge take a \((k-1)\)-clique adjacent to both endpoints.
Greedy selection works, since before the last choice at least \(kP-c^{40}P-4\alpha P-(k-2)P\) choices remain when \(k\ge2\).
\item For each omission take a \((k+1)\)-clique.
After \(k-1\) greedy choices, at least \(P-c^{40}P\) common candidates remain and \eqref{eq:fd-rich} supplies an edge.

\end{itemize}

Next give every bad vertex of \(Y\) its own ordinary row and extend it to a \(k\)-clique with good unused vertices of \(Y\), greedily by \eqref{eq:fd-host}.
If \(b'\) vertices are handled this way, the remaining order is exactly
\begin{equation*}
|Y|-u-(k-1)e-(k+1)l-kb'=k(K-e-l-b')
\end{equation*}
by \eqref{eq:fd-counts}, and differs from \(kP\) by less than \(c^{40}P\) by \eqref{eq:fd-few}.
For \(k=1\) distribute the singletons.
For \(k\ge2\) apply Lemma~\ref{lem:dense} with \(\beta=\beta_j/2\) to the remaining graph, using \eqref{eq:fd-rich} and \eqref{eq:fd-few}.
The constant of the lemma is precisely \(c=c_j\), and \(P\ge c_r^{-200}\ge c^{-200}\).
This finishes the \(Y\) entries unless \(k=2\) and the odd cut occurs.

\subsection{Repairing an odd cut}\label{sec:oddcut}

Suppose the matching fails.
Undo \emph{all} assignments in \(Y\).
The failed matching supplied two disjoint sets \(U,V\) of good vertices with no edges across, each of size within \(2c^{40}P\) of \(P\).
Each vertex misses at most \(2c^{40}P\) in its own set, counting itself, by \eqref{eq:fd-host} and the other set.
The rest \(Z=Y\setminus(U\cup V)\) has size at most \(5c^{40}P\).
Assign each vertex of \(Z\) to a side where it has at least \(P/3\) neighbors in the original set \(U\) or \(V\), possible by \eqref{eq:fd-host}.
A vertex in \(Z\) will be matched to an original vertex on its side, with one possible exception described below.

There are \(e\) singletons adjacent to prescribed double edges, \(l\) triangles, and the \(u\)-vertex induced subgraph of \(F\) to be placed.
Each of these objects can be placed entirely inside \emph{either} original set.
This follows for a singleton by \eqref{eq:fd-parts}, and for the others by greedy embedding with at most \(r-1\) earlier neighbors per vertex in a set missing at most \(2c^{40}P\) per vertex.
The total used is at most \(c^{40}P\).
The remaining total order is \(2(K-e-l)\).
If \(e+l>0\) or \(u\) is odd, reserve one object of odd order and place every other object first.
Moving the last object from one side to the other flips both parities, so we can leave both enlarged sides even.
Greedily match their \(Z\) vertices as indicated.
At most \(6c^{40}P+2\) original vertices per side have been used, fewer than \(P/3\) by the bounds above.
Each remaining original side has even order and minimum degree exceeding half its order, so the augmentation argument of \secref{endpoint} gives a perfect matching.

If no odd object is available, \(e=l=0\) and \eqref{eq:fd-parity} gives \(s=0\), so \(|Y|=2P\).
If the enlarged sides are even use the same internal procedure.
If odd, one has size at least \(P\).
Any original vertex on the opposite side has a neighbor in the larger side since it already misses itself.
Use this pair first, on an ordinary row.
It has at most one endpoint in \(Z\).
Place the even object avoiding this pair, then match internally as before.
This resolves the cut including the case \(u=0\).

\subsection{Completing the sparse parts}\label{sec:fillparts}

Every row with a bad \(Y\) vertex has just one such vertex and no double.
Complete all these rows first.
For each required \(X_i\) there are at least \(\alpha P/2\) neighbors of that vertex there.
Each other filled vertex costs at most \(\sigma P\) if we choose good vertices as we proceed.
Avoid all used and reserved vertices of that part and all bad choices, costing less than \(c^{40}P\) in total by \eqref{eq:fd-few}.
At least \((\alpha/2-r\sigma-c^{40})P>0\) choices remain.

Now process the \(X_i\)'s in any order.
The open single entries in \(X_i\), together with its color of \(F\), are as numerous as the unused vertices of \(X_i\).
Indeed the total demand was \(K+e_i-l_i+a_i=|X_i|\).
Connect each position to the unused vertices adjacent to all its already placed neighbors.
A position loses at most \(2r\alpha P\) choices by \eqref{eq:fd-parts} and goodness of remaining \(Y\) entries, and the independence of the color.
An unused vertex loses at most \(2r\alpha P\) positions since it misses at most \(2\alpha P\) vertices outside \(X_i\), each used for a vertex of degree at most \(r-1\).
The common side size is at least \(P-c^{40}P\), after allowing for \eqref{eq:fd-parts}, doubles and the early rows.
Each minimum degree exceeds half the side size, so Lemma~\ref{lem:hall} fills the part.
This completes the proof for \(f\le\delta n\).

\section{Balancing the assignment to regular pairs}\label{sec:prices}

We now assume \(f>\delta n\), with \(\delta\) as in \eqref{eq:fd-sparse}.
We first assign each guest vertex to a class, apart from a small number sent directly to exceptional host vertices.
Two sorts of centers will be important.
Some can switch classes without moving any neighbor, so they will correct small errors in class sizes.
The others will be kept in reserve for the last matching.
The number of classes is determined only after applying the regularity argument.
We therefore choose all density and error parameters before that application.

Put
\begin{equation}\label{eq:fd-price}
\begin{split}
 g&=\frac{\delta}{10^8 r^6 (4r)!},\qquad
 \ell=g/100,\qquad \rho=\ell/1000,\qquad d=\rho/(1000r),\\
 t&=d/4,\quad \nu=t^{2r},\quad \gamma=\nu^4,\quad
 \omega=\gamma\nu^{2r+4},\quad \theta=\omega^4,\quad \tau=\theta^2,\\
 \epsilon&=2^{-\lceil\tau^{-3}\rceil},\quad m_0=\lceil10/d\rceil .
\end{split}
\end{equation}
Some useful size comparisons are
\begin{equation*}
\epsilon\le\tau^{20},\qquad \theta,\nu\ge\tau,\qquad
 100r^2\gamma<\min(\rho,\nu)/100,\qquad
 6r^4\gamma<\delta/2 .
\end{equation*}
Indeed \(\log(1/\tau)\le1/\tau\), \(\tau\le d\), \(\nu\le d\), and \(\gamma=\nu^4\le d^4\).
In particular \(\epsilon\le d^4\).
Let \(M,N_{\rm reg}\) be given by \eqref{eq:fd-reg} with these parameters.
We require
\begin{equation}\label{eq:fd-size}
n\ge\max\{N_{\rm reg},(100M/\tau)^{20}\}
\end{equation}
and the additional order bound in \secref{balance}.
By \eqref{eq:fd-reg} the class size lower bound \(n/(2M)\) exceeds \(\epsilon^{-2}\), so an additive one in the load estimate for exceptional centers below is absorbed by \(\sqrt\epsilon N\).
Partition \(H\) by \secref{regular} with classes \(V_i\), size \(N\), and reduced graph \(R\).
By \eqref{eq:fd-host}, \eqref{eq:fd-deg},
\begin{equation}\label{eq:fd-reduced}
m_0\le m\le M,\quad n/(2m)\le N\le n/m,\quad
    |[m]\setminus N_R(i)|\le(1/r+6d)m .
\end{equation}
In particular \((n+1)/(rn)\le 1/r+d\), so \eqref{eq:fd-reduced} absorbs the exact endpoint rounding.
All uses of regularity will be in the original classes, even after trimming.
The assignment constructed here will have exact class sizes, which we use to find the bijection in \secref{embed}.

\subsection{Prescribed centers and their neighbors}\label{sec:centers}

Every vertex in \(F\) either has degree at most \(r-2\) or has two nonadjacent neighbors.
In the latter case its full neighborhood cannot be a clique, since the resulting \(K_r\) would be a component.
Thus the neighbors of any such vertex can be put in at most \(r-2\) independent groups, by grouping just one nonadjacent pair if needed.
A selected vertex will be called a center.
Use centers at pairwise graph distance at least five, always chosen from \(F\).
A ball of radius four has at most \(2r^4\) vertices, so there are enough for the choices below.
The closed neighborhoods are disjoint, there are no edges between them, and no other center can be adjacent to a vertex of one of them.

Put
\begin{equation*}
A=\lfloor\gamma n/m\rfloor,\qquad
                    D=\lfloor\gamma n/m^2\rfloor .
\end{equation*}
Both are at least half their unrounded values by \eqref{eq:fd-size}.

\begin{enumerate}
\item Choose \(A\) buffer centers for each \(i\), assigned to \(i\).
For all buffers at \(i\) choose the same ordered \((r-2)\)-clique in \(N_R(i)\), assigning their neighbor groups to successive members.
Empty groups need no assignment.
\item For every ordered \(i\ne j\) choose \(D\) further centers, initially assigned to \(i\), with a common ordered \((r-2)\)-clique for their groups in \(N_R(i)\cap N_R(j)\).
Each center can later be moved alone to \(j\).
\item For each \(i\) remove from \(V_i\) every vertex with fewer than \((d-\epsilon)N\) neighbors in any one of the chosen \emph{buffer} classes for \(i\).
Write \(W_i\) for what remains.
At most \(r\epsilon N\) vertices leave each class.
The exceptional host vertices, including those left out by Lemma~\ref{lem:regular}, form a set \(E\) of size at most \(4\sqrt\epsilon\,n\).
Choose one further center for each \(w\in E\), mapped directly to \(w\).
Its neighbor groups use a clique of size \(r-2\) among the classes \(V_j\) in which \(w\) has at least \(dN\) neighbors.
Require those neighbors of the center to use images in \(W_j\cap N_H(w)\), of size at least \(dN/2\).
Call them restricted vertices.

\end{enumerate}

Here and below all assignments of neighbors are to classes.
In item 3 the excluded fraction of classes is at most
\begin{equation*}
\frac{1/r+d}{(1-d)(1-3\sqrt\epsilon)}\le 1/r+6d
\end{equation*}
by \eqref{eq:fd-host}, since each excluded class costs more than \((1-d)N\) nonneighbors and \(mN\ge(1-3\sqrt\epsilon)n\).
In all three items each successive clique choice has at least
\begin{equation}\label{eq:fd-options}
m\{1-(r-1)(1/r+6d)\}\ge m/(2r)
\end{equation}
options, even in item 2 where two neighborhoods are required in advance.

We specify a load bound on these choices.
Treat the three items separately.
Count every chosen clique member with weight \(A,D,1\), respectively, as each clique is built.
Before any one choice the cumulative weight sum in the corresponding item is at most \(r\gamma n,r\gamma n,4r\sqrt\epsilon\,n\), respectively.
Take a least loaded permissible member.
By \eqref{eq:fd-options} the final maximum in an item is at most \(2r/m\) times its total bound plus one weight.
Each member handles at most two neighbors per center.
The centers themselves from the first two items use at most \(A+(m-1)D\le 2\gamma n/m\) places per class.
Thus at most \(100r^2\gamma N\) guest vertices per class are prescribed, including the centers assigned to that class.
Of these, at most \(100r^2\sqrt\epsilon N\) are restricted.
In total there are at most \(3r\gamma n\) prescribed vertices, including the centers mapped directly into \(E\).
There are at most \(3\gamma n\) centers.
Their radius-four balls exclude at most \(6r^4\gamma n<\delta n/2\) vertices, so a greedy choice in \(F\) always meets the distance requirement.

Let \(I\) consist of the unprescribed vertices, \(v_0=|I|\), and let \(B_i\) be the number of places remaining in \(W_i\) after the initial prescriptions.
Then
\begin{equation}\label{eq:fd-demand}
\sum B_i=v_0,\qquad
          (1-\rho/10)/m \le B_i/v_0\le(1+\rho/10)/m .
\end{equation}
Indeed \(v_0\ge(1-3r\gamma)n\) and all the class losses, relative to \(n/m\), are at most \(3\sqrt\epsilon+r\epsilon+100r^2\gamma\).
No vertex of \(I\) has a neighbor mapped directly into \(E\).

\subsection{Prices and the random assignment}\label{sec:randomclasses}

Fix real prices \(w_1,\ldots,w_m\), and use independent uniform priorities in \([0,1]\) on \(I\), earlier meaning smaller.
Independently for each vertex and each class perturb its price by a uniform noise in \([-\chi,\chi]\), where
\begin{equation*}
\chi=\rho/(100 m^3).
\end{equation*}
In priority order, a vertex may use any class adjacent in \(R\) to all its previously assigned neighbors' classes, including prescribed classes.
Choose uniformly among the \(L=\lceil\ell m\rceil\) cheapest permissible classes in its own perturbed order.
Use independent random choices.
At least \(m/(2r)\) classes are always permissible by \eqref{eq:fd-reduced}.
This procedure sends each edge to an edge of \(R\) except for edges already handled by the restrictions in item 3.
Let \(p_i(w)\) be the expected fraction of \(I\) assigned to \(i\).
These are continuous functions of \(w\).
Indeed, at any fixed price vector all finitely many noisy comparisons are strict almost surely, so with all random choices coupled they remain unchanged for all sufficiently small changes of the price vector.
Quantitatively, if each price changes by at most \(u\), a comparison can flip only when its original noisy gap is at most \(2u\) in absolute value.
Conditioning on one noise, this has probability at most \(2u/\chi\).
A union bound over the finitely many comparisons justifies continuity of each expectation.

\subsection{Cumulative demands in price order}\label{sec:cumulative}

To find prices giving the right expected totals, we compare the expected number of vertices sent to each initial segment of the price order with the number of places there.
We prove a strict inequality across every gap large enough to survive the perturbations.
This will force a price vector with exactly the required expected totals.

Order the classes by nondecreasing unperturbed prices.
For any proper nonempty prefix \(S\) with gap greater than \(2\chi\) across its cut, put \(z=|S|/m\).
Each noisy order puts all of \(S\) first.
We claim
\begin{equation}\label{eq:fd-prefix}
\sum_{i\in S}\left(p_i(w)-B_i/v_0\right)\ge \rho/(2m).
\end{equation}
We prove this with constants to keep the first cut and the endpoint errors separate.

Call an unprescribed vertex clean if all its neighbors are unprescribed.
The fraction of \(I\) which is not clean is at most \(6r^2\gamma<\rho/10\).
At least \(\delta n/2\) vertices of \(F\) have no prescribed vertex within distance three, since at most \(6r^4\gamma n\) vertices are lost.
Among these, at least \(\delta n/4\) have degree at most \(r-2\), or at least \(\delta n/4\) have degree \(r-1\) and a nonadjacent pair of neighbors.
Use these two alternatives throughout the argument.

For a clean vertex of degree \(a'\), the number of earlier neighbors is uniform on \(\{0,\ldots,a'\}\).
If there are \(b'\) of them, membership in \(S\) is certain whenever
\begin{equation}\label{eq:fd-sure}
z\ge b'(1/r+6d)+ L/m .
\end{equation}
Here \(L/m\le 2\ell\) and \(6rd<\rho/100\).
For \(z\le4\ell\), the event of being earliest among itself and its neighbors gives probability at least
\(\min(1,zm/L)/r\) at every clean vertex.
If \(\zeta\le6r^2\gamma\) is the unclean fraction, the resulting average is at least
\begin{equation*}
(1-\zeta)\min(1,zm/L)/r\ge2z.
\end{equation*}
Here we used \(L/m\le2\ell\) and \(z\le4\ell\).
Keeping the factor \(1-\zeta\) is important for prefixes as short as one class.
For \(z\ge(r-1)/r+4\ell\) even an unclean vertex must use \(S\), by the same exclusion bound counting prescribed neighbors too.
For
\begin{equation*}
j/r+4\ell\le z\le (j+1)/r-\rho,\qquad 0\le j\le r-2,
\end{equation*}
every clean vertex has probability at least \((j+1)/r\).
All these bounds imply \eqref{eq:fd-prefix} by \eqref{eq:fd-demand}, using the lower bound on the complementary demand for the top range.

It remains to consider
\begin{equation}\label{eq:fd-cuts}
j/r-\rho\le z\le j/r+4\ell,\qquad 1\le j<r .
\end{equation}
The events with fewer than \(j\) earlier neighbors give probability at least \(j/r\) at clean vertices by \eqref{eq:fd-sure}.
If \(a'\le r-2\), they give at least \(\min(1,j/(r-1))\ge j/r+1/r^2\).
In the first alternative this already gives an average exceeding \(j/r+10g\), after the unclean loss.
We handle the second alternative by exhibiting extra events with exactly \(j\) earlier neighbors.

\subsubsection{Cuts after the first critical fraction}\label{sec:latercut}

Let \(2\le j<r\).

For each of the indicated degree \(r-1\) vertices \(x\), take nonadjacent neighbors \(y,z'\).
In the union of the three closed neighborhoods order \(y,z'\) first, then \(j-2\) other specified neighbors of \(x\), then \(x\), then the rest.
A specified such order has probability at least \(1/(4r)!\).
The first two class choices are independent with the same law \(\mu\), since neither vertex has an earlier neighbor.
Conditioning here is only on priorities, which leaves their price perturbations and uniform draws independent.
For a class \(i\) put \(D_i=[m]\setminus N_R(i)\), and let \(\pi_b=\Pr_{i\sim\mu}(b\in D_i)\).
For the two choices the expected fraction excluded by their union is
\begin{equation*}
m^{-1}\sum_b(2\pi_b-\pi_b^2)
           \le 2(1/r+6d)-(1/r+6d)^2 ,
\end{equation*}
by concavity and monotonicity on \([0,1]\).
Even allowing full exclusions by the other \(j-2\) predecessors, the expected excluded fraction is at most \(j/r-3/(4r^2)\).
Thus with probability at least \(1/(4r^2)\) it is at most \(j/r-1/(2r^2)\), since the excluded fraction is nonnegative and \(j/r\le1\).
On that event at least \(L\) members of \(S\) are permissible by \eqref{eq:fd-cuts}, so \(x\) uses \(S\).

\subsubsection{The first cut}\label{sec:firstcut}

At \(j=1\) there cannot be two earlier neighbors to give us an overlap.
Instead we change which vertex of the path makes the first choice.

From each of those same degree \(r-1\) vertices, now denoted by \(y\), take an induced path \(x,y,z'\) through it.
There are at least \(\delta n/(4r)\) distinct choices of endpoint \(x\), since it can be used by at most \(r-1\) middle vertices.
Keep one path per such endpoint.
These endpoints are clean.
In the union of the three closed neighborhoods we can prescribe either of two orders, each of probability at least \(1/(4r)!\).

\begin{itemize}
\item Start with \(y,x\), so \(y\) has no earlier neighbor.
\item Start with \(z',y,x\), so \(z'\) has no earlier neighbor and \(y\) has just \(z'\).

\end{itemize}

In both cases \(x\) has just \(y\) earlier among its neighbors.
Let \(\mu\) be the unrestricted first-choice distribution.
It is supported on \(S\), since \(|S|\ge L\), and every atom is at most \(1/L\).
With just one earlier neighbor colored \(i\) the probability that \(x\) uses \(S\) is
\begin{equation*}
Q(i)=\min(1,|N_R(i)\cap S|/L).
\end{equation*}
If \(\mathbb E_\mu Q\ge10^{-4}\) the first order suffices.
Otherwise set
\(T=\{i:|N_R(i)\cap S|<L/100\}\).
Then \(\mu(T)>0.99\).
Every \(i\in T\) misses at most
\begin{equation*}
(1/r+6d)m-|S|+L/100 < 0.012 L
\end{equation*}
vertices outside \(S\), by \eqref{eq:fd-cuts} and \eqref{eq:fd-price}.
Each \(b\in T\setminus S\) misses \(\mu\)-mass at least \(0.98\) inside \(T\), by the atom bound and support in \(S\).
Count the missing incidences between \(T\cap S\) and \(T\setminus S\), weighting the endpoint \(i\) in \(S\) by \(\mu(i)\).
This gives
\begin{equation*}
0.98|T\setminus S|\le\sum_{i\in S\cap T}\mu(i)
          |(T\setminus S)\setminus N_R(i)|<0.012L,
\end{equation*}
so \(|T\setminus S|<0.02L\).
In the second order, with probability greater than \(0.99\) the first choice lies in \(T\).
Then among the \(L\) options for \(y\) fewer than \(0.01L\) belong to \(S\) and fewer than \(0.02L\) to \(T\setminus S\).
With conditional probability at least \(0.97\) its choice therefore has \(Q\ge0.01\).
The resulting conditional probability of success is at least \(0.99\cdot0.97\cdot0.01>10^{-4}\).
This calculation conditions the second draw on the first.

\paragraph{Combining the gains.}
In the second alternative, for every cut in \eqref{eq:fd-cuts} the extra contribution averaged over \(I\) is thus at least
\begin{equation*}
\frac{\delta}{4r(4r)!}\min\{10^{-4},1/(4r^2)\}>20g .
\end{equation*}
It is disjoint at each benefiting vertex from the baseline event.
Subtracting the unclean loss gives at least \(j/r+10g\) in either alternative.
Since \(4\ell+\rho<10g\), \eqref{eq:fd-demand} proves \eqref{eq:fd-prefix}.

\subsection{From expected to exact class sizes}\label{sec:balance}

Write \(b_i=B_i/v_0\).
On the unit sphere of the zero-sum price space, the price range is at least \(1/\sqrt m\).
In the price order let \(\Delta_j\) be successive gaps.
By summation by parts and \eqref{eq:fd-prefix},
\begin{equation}\label{eq:fd-inward}
w\cdot(p(w)-b)
     =-\sum_{j<m}\Delta_j\sum_{i\le j}(p_i(w)-b_i)
     \le-\frac{\rho}{2m}(m^{-1/2}-2m\chi)+2m\chi <0 .
\end{equation}
The small gaps have sum at most \(2m\chi\) and need only the trivial bound one on the absolute cumulative difference.
For the strict sign one can even replace \(m^{-1/2}\) by \(1/m\), since \(2m\chi=\rho/(50m^2)\).
If \(p(w)-b\) never vanished in the closed unit ball of that space, normalizing it to length one would give a continuous self-map with no fixed point by \eqref{eq:fd-inward}.
Lemma~\ref{lem:ball} gives a contradiction.
Fix prices with \(p(w)=b\).

\paragraph{Concentration by truncation.}
For an explicit concentration estimate, set
\begin{equation}\label{eq:fd-trunc}
\begin{aligned}
 \eta&=\gamma/(20 M^2),\qquad
 l_0=\min\{j\ge1:r^j/(j+1)!\le\eta^2/(100M)\},\\
 n&\ge 100 M r^{2l_0+2}/\eta^2 .
\end{aligned}
\end{equation}
The extra order bound here is part of the threshold.
For each vertex, computing its choice on its radius \(l_0\) ball in \(G[I]\), retaining the prescribed boundary conditions, agrees with the full computation unless some path of length \(l_0\) from it has strictly decreasing priorities.
Indeed only earlier neighbors can affect a choice.
The latter event has probability at most \(r^{l_0}/(l_0+1)!\), by enumerating simple paths.
For two vertices at distance greater than \(2l_0\) these truncated computations are independent.
Thus for a fixed class the variance of its count divided by \(n^2\) is at most
\begin{equation*}
2r^{2l_0}/n +4\eta^2/(100M) .
\end{equation*}
The first term comes from at most \(2nr^{2l_0}\) ordered close pairs, including equal vertices. For a more distant pair, replacing the two indicators in the covariance costs at most four times the error probability.
By Chebyshev and a union bound, the probability of any deviation at least \(\eta n\) from \(B_i\) is at most \(2/(100r^2)+4/100<1\). Fix an assignment avoiding all such deviations.

Send the surplus of each class to deficit classes in any integer transportation plan.
Each pair needs at most the surplus of its source class, less than \(\eta n\).
By \eqref{eq:fd-size} and \eqref{eq:fd-trunc}, \(D\ge\gamma n/(2m^2)\ge10\eta n\).
For a transfer from \(i\) to \(j\) change the class of one of the centers in item 2 of \secref{centers} from \(i\) to \(j\).
All its neighbors were prescribed within the common neighborhood and no two centers are adjacent.
The resulting class preimages, denoted \(X'_i\), have exactly \(|W_i|\) vertices.
Each guest edge not incident with a center mapped to \(E\) goes across a regular pair of density at least \(d\).
The buffer prescriptions and all restrictions are unchanged.

\section{Embedding with the prescribed class sizes}\label{sec:embed}

We give the embedding details because the number of regular pairs at a class can be large.
The error tolerance in \eqref{eq:fd-price} was chosen before that number was known.
We keep the full set of possible images of a guest vertex separate from the images still unused.
All applications of typicality below concern at most \(3r\) tests at an individual choice.

Map the exceptional centers as prescribed.
For each remaining vertex \(x\) in \(X'_i\), its full candidate set \(C_x\) starts as \(W_i\), or the prescribed restricted subset of size at least \(dN/2\).
Whenever another neighbor is embedded, intersect \(C_x\) with the neighborhood of its image.
Write \(U_i\) for the unused part of \(W_i\), \(A_x=C_x\cap U_i\).
At a step embedding \(x\), take a uniform choice from \(A_x\) among images with at least fraction \(t\) of neighbors in \emph{each} of \(C_y,A_y\) for each still unembedded neighbor \(y\) of \(x\).
Whenever the tested sets have size at least \(\epsilon N\), fewer than \(2r\epsilon N\) choices are lost.
In particular
\begin{equation}\label{eq:fd-full}
|C_x|\ge\nu N
\end{equation}
throughout, since the starting size is at least \(dN/2\) and there are at most \(r-1\) intersections.

\subsection{The queue and deterministic lower bounds}\label{sec:schedule}

First embed the neighbors of all buffer centers, one center's group of neighbors at a time, in a fixed order.
This uses at most \(100r^2\gamma N\) vertices of any class.
Thus \eqref{eq:fd-full} and \(|A_x|\ge \nu N/2\) hold by induction through this phase.
The buffers themselves stay unembedded.

Thereafter, following each step put every unembedded vertex with \(|A_x|<\theta N\) in a queue if it is not there yet, including buffers.
Serve the queue before making any other choice, breaking ties by a fixed rule.
With empty queue, if a nonbuffer remains, choose the first such vertex in a fixed order.
Stop successfully with an empty queue when only buffers remain.
For analysis stop prematurely on the first insertion bringing the number of distinct vertices ever queued in some class to \(\lceil\tau N\rceil\), processing simultaneous insertions in a fixed order.
All probability estimates below include prefixes up to this stopping rule.

For any queued vertex, the step that caused its entry began with at least \(\theta N\) available choices.
From that time to service or stopping, at most \(r-1\) intersections occur, each retaining fraction at least \(t\), and at most \(1+\lceil\tau N\rceil\) choices are lost to usage of that class, since all subsequent steps while waiting serve queued vertices.
Hence the size stays at least
\begin{equation}\label{eq:fd-queue}
\theta t^r N-1-\lceil\tau N\rceil
                         \ge \theta\nu N/2 .
\end{equation}
The inequality uses \(t^r=\sqrt\nu\), \(\tau=\theta^2\) and \eqref{eq:fd-size}, with room for the two rounding losses.
This verifies inductively the typicality assumptions for the selection rule, since \(2r\epsilon<\theta\nu/4\) by \eqref{eq:fd-price}.
In both phases there are at least \(\theta\nu N/4\) eligible images at each step.
Also, at every prefix, even at premature stopping,
\begin{equation}\label{eq:fd-left}
|U_i|\ge A-\lceil\tau N\rceil
                                       \ge \gamma N/3
\end{equation}
because only queued buffer centers can have been embedded.

\subsection{Many buffers for each host vertex}\label{sec:buffer}

Fix \(i\) and \(w\in W_i\).
During the first phase, for any one buffer \(x\) at \(i\), conditional on the preceding blocks, the probability that \(w\in C_x\) after its neighbors are embedded is at least \(\nu^r\).
We use the full set \(C_x\), regardless of whether \(w\) has been used.
This lets us make the estimate before we know which vertices will be left over.
Before this block, no neighbor of \(x\) has an embedded neighbor, by the center distances, and none is restricted.
In each of their classes \(w\) has at least \((d-\epsilon-r\epsilon)N\ge dN/2\) neighbors in the trimmed set by item 3 of \secref{centers}.
During this block ask each chosen image to belong to \(N_H(w)\) and to be typical also into the intersections with \(N_H(w)\) of the full candidate sets for its still unembedded neighbors in the block.
On previous successes these intersections have size at least \((d/2)t^{r-1}N\) or larger at every relevant step.
The usage bound and at most \(3r\epsilon N\) lost choices leave at least \(\nu N\) choices meeting all requests.
Thus each requested step has conditional probability at least \(\nu\).
The empty block succeeds automatically.

The conditional lower-tail estimate of \secref{probability} and a union bound give, with failure probability at most
\begin{equation*}
n\exp(-\nu^{2r} A/8),
\end{equation*}
at least \(\nu^r A/2\) such buffers for every \(i,w\).
In applying the estimate to the blocks for one class one may reveal all intervening choices before each such block.
Buffer full sets do not change after the first phase until service.

\subsection{Counting distinct witnesses over the whole process}\label{sec:witness}

Fix a class \(i\) and \(T\subseteq W_i\) with \(|T|\ge\omega N\).
Count \emph{distinct} vertices \(x\in X'_i\) for which, at some time while still unembedded, we have
\begin{equation}\label{eq:fd-missed}
|C_x\cap T|<t^r |T|.
\end{equation}
We show that with probability at least \(1-me^{-N}\) this count is below \(\tau N/2\) simultaneously for every \(i,T\).
A vertex is counted even if its only failure was at a much earlier time.
This distinction allows us to use the eventual set of unused vertices in the test at each earlier queue entry.

Restricted vertices account for at most \(100r^2\sqrt\epsilon N<\tau N/8\).
An unrestricted vertex satisfying \eqref{eq:fd-missed} had some earlier neighbor whose embedding retained less than fraction \(t\) in the then current \(C_x\cap T\), at a time when the latter had size at least \(t^r |T|\).
Take the first such step.
For specified \(x\) and neighbor \(y\), the conditional probability of this failure at the step for \(y\), provided \(x\) is still pending and the size holds, is at most
\begin{equation}\label{eq:fd-prob}
p_* =4\epsilon/(\theta\nu)
\end{equation}
by regularity and \eqref{eq:fd-queue}, since \(t^r|T|\ge t^r\omega N\ge\epsilon N\).
If the asserted bound on distinct vertices fails, greedily take
\(b_*=\lfloor\tau N/(4r^2)\rfloor\) unrestricted vertices with disjoint open neighborhoods from the union of the offenders over all times.
Each choice excludes at most \(1+(r-1)^2\) candidates, and there are at least \(3\tau N/8\) unrestricted offenders if the assertion fails.
Specify one offending neighbor per chosen vertex.
For fixed specifications the probability of all witnesses is at most \(p_*^{b_*}\).
Indeed the witness steps are distinct, and just before the next such step its identity is decided by the history.
If the process stops before a required step, the event fails.
Iterated conditioning on the next witness step gives the product, without fixing a permutation of these steps.
Equivalently, after \(j\) successful witnesses, partition continuations by the time and identity of the next designated step.
Each part is determined before its image is drawn, and the conditional chance of the required failure there is at most \(p_*\).
The total probability of these parts is at most one, even when the step never occurs.
Induction gives the asserted product.

There are at most \(2^N\) choices each for \(T\) and the vertex subset, and at most \(r^{b_*}\) specifications.
Thus the failure probability is at most
\begin{equation*}
m4^N(r p_*)^{b_*}\le m e^{-N}.
\end{equation*}
For the last inequality use \(b_*\ge\tau N/(8r^2)\) and
\(\log(1/(r p_*))\ge\tau^{-3}/3\), from \eqref{eq:fd-price}--\eqref{eq:fd-size}. Indeed \(\log(4r/(\theta\nu))\le4r+2/\tau<\tau^{-3}/6\), so the logarithm of \(4^N(rp_*)^{b_*}\) is at most \(N(\log 4-1/(24r^2\tau^2))\le-N\).
Both this bound and that in \secref{buffer} are less than \(1/4\), since \(N\ge n/(2M),\ A\ge\gamma n/(2M)\) and \(n^{1/2}\ge(100M/\tau)^{10}\).
Fix a realization satisfying both conclusions.

\subsection{Excluding early stopping and matching the buffers}\label{sec:finalmatch}

At a premature stop take \(T=U_i\) for a class reaching the queue threshold.
By \eqref{eq:fd-left} it has size at least \(\omega N\).
This set was unused throughout.
At entry each vertex ever queued in that class therefore had \(|C_x\cap T|<\theta N<t^r|T|\).
This contradicts the distinct-vertex bound.
Hence the process stops successfully.

For each \(i\) the remaining buffers and unused vertices have equal size.
Join a buffer to its available images.
Each buffer has at least \(\theta N\) neighbors, and each unused vertex has at least \(\nu^r A/2-\lceil\tau N\rceil\ge\omega N\) neighbors by \secref{buffer}.
Suppose a set \(S\) of the remaining buffers \(L_i\) violates Hall's inequality.
Then \(|S|>\theta N\).
The complement \(T=U_i\setminus N(S)\) is nonempty, and all the neighbors of any one of its vertices belong to \(L_i\setminus S\).
Thus \(|T|>|L_i\setminus S|\ge\omega N\).
Every \(x\in S\) has \(C_x\cap T=\varnothing\), contradicting \secref{witness} since \(|S|>\tau N/2\).
By Lemma~\ref{lem:hall} we can match in each class independently.
Buffers are pairwise nonadjacent, so all required edges are present.
This finishes the case \(f>\delta n\).

\subsection{The order threshold}\label{sec:threshold}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:fixed}]
For \(a=1\) we have proved the assertion with \(n_*(1)=1\).
For \(a\ge2\), put \(r=a+1\).
First evaluate \eqref{eq:fd-reg} at the parameters of \secref{smallgraph} to obtain \(M_s,N_s\).
Next compute \eqref{eq:fd-sparse} and \eqref{eq:fd-price}, and evaluate \eqref{eq:fd-reg} a second time with these new parameters to obtain \(M,N_{\rm reg}\).
Finally compute \(\eta,l_0\) in \eqref{eq:fd-trunc}.
Take
\begin{equation}\label{eq:fd-threshold}
n_*(a)=\left\lceil\max\left\{
  r\big(2+\max(c_r^{-200},4N_s)\big),\
  N_{\rm reg},\ (100M/\tau)^{20},\
  \frac{100 M r^{2l_0+2}}{\eta^2}
                  \right\}\right\rceil .
\end{equation}
The recursion is finite because the factorial in \eqref{eq:fd-trunc} eventually dominates the exponential.
The first term ensures that \(P=\lfloor(n+1)/r\rfloor\ge\max(c_r^{-200},4N_s)\).
The others give \eqref{eq:fd-size} and \eqref{eq:fd-trunc}.
For \(f\le\delta n\), \secref{few} constructs the embedding.
For \(f>\delta n\), \secref{prices} supplies the exact class sizes and \secref{finalmatch} completes the embedding.
At equality \(n=(a+1)(b+1)-1\) we have \(P=b+1\) and \(s=-1\), already included in both cases.
\end{proof}

\section{Scope of the finite checks}\label{sec:verification}

The accompanying Python program uses integer and rational arithmetic to check finite constructions and selected algebraic estimates.
The proofs of the general packing results are analytic.
We describe the separate Lean~4 formalization in \secref{formalization}.

\subsection{Large degree bounds}

The first group of tests checks finite graph identities, array packings, loss bounds, exact deletion kernels
and multi-step laws, conditional single-step distances, mixed integer counts, signed transfers and some
exponent inequalities.
For ten polynomial inequalities it also checks nonnegativity of all mixed forward differences at the
origin in \(d-2,P-16d\) through degree three, with positive constant term.
These suffice since the displayed expressions are polynomials of degree at most three in each variable and
the products of the two binomial bases are nonnegative on the integer quadrant.
For large symbolic sizes it uses integer inequalities rather than materializing arrays.
The full dyadic grids are built for \(m=4,5\), whereas the symbolic checks extend to \(m=100\).
The exhaustive subset check concerns the block \(P=10,d=2\).
The marginal calculations use rational arithmetic and include full deletion paths in 32 divisible instances.
The signed-transfer examples test the cut criterion for the generated profiles only.

\subsection{One fixed degree bound}

For 24 scalar inequalities the program clears powers of \(r\), substitutes \(r=3+x\) and verifies positivity by checking the coefficients and the constant term.
The multi-affine row identities are determined by their values on the Boolean cube.
For the parity decision, the numbers \(e,l\) each range over zero, a positive odd value and a positive even value.
The checks use all three signs of \(s\) and both side parities.

The program checks every remainder for \(2\le r\le128\) at six values of \(P\).
It tests the row counts at \(P=83\) for \(3\le r\le8\), \(0\le h_0\le2\) and \(-2\le |X_i|-P\le2\), up to permutations within a class size.
It constructs 1,460 example packings, of which 99 attain equality at the actual maximum degrees.
The sparse parts in these examples have complete cross pairs.
The argument of \secref{fillparts} allows missing edges.

For \((r,m)=(3,6),(3,9),(4,8),(5,10)\) the program enumerates the patterns of nonedges incident to the first \(m/r\) classes under the exact nonneighbor bound.
It tests the two path orders and the formula for the union of exclusions with a strict price order and no noise.
The continuity, truncation and queue arguments are proved in Sections~\ref{sec:prices}--\ref{sec:embed}.

The small graph search covers all admissible positive degree bounds through order ten, all pairs with both bounds at least two through order twelve, and \((2,2)\) through order fifteen.
Each graph extends to an edge-maximal graph under its degree bound.
Its deficient vertices form a clique.
Listing those vertices first, the search gives consecutive names to newly encountered neighbors, since unseen vertices have identical exposed incidences.
An independent recursion counts labeled graphs by residual degree sequences.
For each tested pair the program checks that the returned map is a permutation and that every edge maps to a nonedge.
The 304,393 graph pairs tested include repeated isomorphism types.

\section{Formalization}\label{sec:formalization}

The Lean~4 companion proves finite cases in both degree ranges, with packing as in \secref{intro}.
The full statements of Theorems~\ref{thm:main}, \ref{thm:orders} and~\ref{thm:fixed} remain outside the formalization.
In particular, the large-degree construction, existence of the regular partition, sparse completion, price balancing and probabilistic spanning embedding remain analytic.
The 34 modules, including one import module, contain 384 explicitly stated theorems.
The checked export has 19,115 declarations including dependencies and generated auxiliaries.
Its only axioms are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\paragraph{Finite packing.}
Let \(G,B\) have order \(n\) and maximum degrees \(a,b\), respectively.
Lean proves packing for \(2ab<n\) and, under the product bound, whenever \(\min(a,b)\le2\) or either graph has a vertex cover of size at most \(\min(a,b)\).
For the cover case, place the cover in an independent set of the other graph.
The forbidden positions for the remaining vertices lie in a union of rectangles whose projection and area bounds give Hall's inequalities.
If \(G\) is \(d\)-degenerate, Lean also proves packing for \((a+d)b<n\).
Under the product bound it therefore suffices that \(db<a+b\).

\paragraph{Matching and rotation.}
The formal proof of the rotation step of Lemma~\ref{lem:rotation} assumes \(\eta m\ge1\).
The remaining case has \(\Delta(A')=0\).
In both cases the degree and common-neighbor bounds give a perfect matching of \(F\).
To pack the residual graphs, the proof minimizes conflicts and uses rotations.
It requires the safe row minimum and the loss bounds of the lemma for \emph{every} perfect matching of \(F\).
With the other hypotheses retained, \(\Delta(A')\Delta(B')\le\eta m\) and row minimum at least \((c+\eta)m\) in \(F\) imply these tests.

\paragraph{Correcting class sizes.}
Start with a homomorphism to the reduced graph and an independent set of centers.
The prescribed sizes must sum to the order of the graph.
For each class with surplus \(s\) and each deficit class, at least \(s\) centers in the former must be eligible to move to the latter.
A center is eligible if the destination is adjacent to every neighbor's old label.
Hall's theorem selects distinct centers even when the lists overlap, giving the prescribed sizes.
For example, if the reduced graph is \(R\) and each vertex of \(B\) has at most \(d\) forbidden neighbors in each class adjacent to its own, the corrected assignment yields a packing by swaps within classes provided each target class has size greater than \((\Delta(R)+1)ad\).

\paragraph{Small embeddings.}
In \texttt{Greedy.lean} the host \(J\) is nonempty and the clusters have common size \(N>0\).
The hypothesis \texttt{hmap} requires the endpoints of every guest edge to be assigned to adjacent vertices of the reduced graph.
The labels must be distinct. Their sets must satisfy the \(\epsilon\)-regularity inequalities and have density at least \(d\), but this step does not require disjointness.
For \(\Delta(G)\le r\), \(0<d-\epsilon\le1\), \(0<\epsilon\le(d-\epsilon)^r\) and \(|V(G)|+r\epsilon N<(d-\epsilon)^rN\), the proof gives an injective embedding respecting the assignment.
For Lemma~\ref{lem:smallgraph}, \texttt{small\_colored} assumes disjoint equal classes with the prescribed size and count bounds.
It allows at most \(3d_s^2v\) uncovered vertices and, for each class, at most \(d_s^2v\) vertices in classes forming irregular pairs with it.
These bounds follow from the pruning in Lemma~\ref{lem:regular} since \(\sqrt{\epsilon_s}\le d_s^2\).
The proof finds a reduced clique and derives \texttt{hmap} from the proper coloring.

\paragraph{Deletion and arithmetic.}
Let \(S\subseteq V(G)\) have size divisible by an integer \(D>\Delta(G)\).
Stationary deletion gives a law on independent subsets of \(S\) of size \(|S|/D\) with inclusion probability \(1/D\) at each vertex of \(S\).
Lean also proves the exclusion identity for two independent draws, the ten polynomial inequalities for integers \(d\ge2,\ P\ge16d\) and positivity of all 24 Laurent expressions for every real \(r\ge3\).

\paragraph{Python checks.}
For \(3\le r\le128\), \texttt{verify.py} checks \(r\sigma<\alpha/2\) and \(2r\alpha<1/4\) without counting them.
The 8,127 reduced-clique tests count \((r,k)\) with \(2\le k\le r\) in this range.
In \texttt{examples.py}, both graphs on \(\mathbb Z/512\mathbb Z\) consist of the pairs \(\{2i,2i+1\}\), \(0\le i<256\).
Row \(x\) excludes only \(x+2\).
The identity has 256 common edges and the unit shift has none.
For any two perfect matchings, composing their mate maps with the placement gives a bijection, so the loss is at most one per row and column.

\clearpage
\appendix

\section{Packing by repeated exclusions}\label{sec:reduction}

We prove both assertions used in \secref{reducer}.
The graphs in this appendix have arbitrary positive degree bounds \(a,b\).
Put \(\lambda_{\rm prod}=ab/n\).
The defects are measured with these degree bounds.
All auxiliary parameters of the probabilistic argument are local to this appendix.

\begin{proposition}\label{prop:reduction}
For sufficiently large \(\min(a,b)\), depending only on the indicated fixed positive parameter, the graphs pack in either of the following situations.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(\lambda_{\rm prod}\le 1-\varepsilon\).
\item \(\Omega=\min\{\min_x w_A(x)+W_B,\min_y w_B(y)+W_A\}\ge\rho\) and \(\lambda_{\rm prod}\le1+\delta(\rho)\), for some \(\delta(\rho)>0\).
\end{enumerate}
\end{proposition}

The gain in (ii) comes from two placed neighbors of a vertex ruling out the same destination.
First we produce many such coincidences.
During the extension we reserve enough of them to finish even at rows whose random counts are atypical.
Part (i) uses the same extension with the empty initial placement.

\subsection{The individual move test}\label{sec:move}

Let \(p\) denote a current bijection and call a pair an edge conflict if both it and its image are edges.
A possible destination for the vertex \(x\), now named by the current preimage \(z\) of that destination,
passes the test
\begin{equation*}
 x\longrightarrow z\quad\Longleftrightarrow\quad
 N_B(p(z))\cap p(N_A(x))=\varnothing.
\end{equation*}
This test checks against the old images.
To move several vertices simultaneously we shall require an independent set of sources.
Each partial assignment \(u\mapsto v\) rules out the rectangle \(N_A(u)\times N_B(v)\). A repeated
exclusion can thus create a positive margin, provided its two witnesses survive.

\subsection{Deterministic ingredients}\label{sec:det}

\subsubsection{A dense factor}\label{sec:dense}

In a balanced bipartite graph with \(m\) vertices per side and all degrees in \([d m,(d+v)m]\), where
\(d>3/4\), one can take a spanning \(k\)-regular subgraph whenever \(k\ge0\) is an integer and
\begin{equation*}
          k/m\le d- 2(1-d)v/(2d-1).
\end{equation*}
For the integral flow test it suffices to have \(e(S,T)\ge k(|S|+|T|-m)\) for all pairs of sets on opposite sides.
This follows by putting capacity \(k\) on arcs from the source and to the sink, and unit capacity on graph edges.
Each cut gives precisely that inequality.
Augment along residual paths until none exists, when the reachable cut certifies optimality.
All augmentations are integral.

Let \(x,y\) be the fractions omitted from \(S,T\) respectively, with \(x+y<1\).
If \(y\ge 1-d\), the lower degrees at \(T\) give \(e(S,T)/m^2\ge (1-y)(d-x)\ge d(1-y-x)\).
By symmetry we may assume both omissions below \(1-d\).
Subtracting edges from \(S\) to the omitted columns gives \(e(S,T)/m^2\ge d(1-x-y)-v y\).
Since \(y/(1-x-y)\le (1-d)/(2d-1)\), this suffices.

\subsubsection{A robust matching and rotation lemma}\label{sec:rotation}

The following lemma will also be used to fill the last few slots of each palette in \secref{reserve}.
In a bipartite graph of choices, a common column of two rows allows us to redirect assignments.
Many common columns give a short rotation, even if a small set of rows has only a minimum degree guarantee.

\begin{lemma}[Matching and rotation]\label{lem:rotation}
Fix \(0<c<1/4\), \(0<\eta<c^{10}/10^5\) and an integer \(m\ge1\).
Suppose \(U\) is a bipartite graph on \(m\) rows and \(m\) columns, contained in a graph \(F\).
For some \(c\le q\le1\),

\begin{enumerate}

\item all columns and all except at most \(\eta m\) rows of \(U\) have degrees \((q\pm\eta)m\),
\item except for at most \(\eta m^2\) ordered pairs of distinct rows, the rows have at least \(c m\) common columns in \(U\),
\item every row of \(F\) has degree at least \(c m\).
\end{enumerate}

Then \(F\) has a perfect matching.
Further, let \(A'\) and \(B'\) be the residual graphs on the two sides.
For \emph{any} perfect matching \(p\) of \(F\) let a cell \((x,y)\) be unsafe if \(y\in N_{B'}(p(N_{A'}(x)))\), using the union of open neighborhoods.
Suppose deleting unsafe cells costs at most \(\eta m\) entries per column of \(U\) and per nonexceptional
row of \(U\), and leaves at least \(c m\) choices per row of \(F\).
Suppose also that \(\Delta(A')\le \eta m\).
There is a perfect matching in \(F\) packing \(A'\) with \(B'\).

\end{lemma}
\begin{proof}
For any \(S,T\) with row fraction \(s\) and column fraction \(t\), count common columns of ordered pairs
in \(S\times S^c\) according to whether the column belongs to \(T\).
This gives
\begin{equation*}
 e_U(S,T)+e_U(S^c,T^c)\ge [c s(1-s)-2\eta]m^2.
\end{equation*}
Indeed each contributing edge is counted at most \(m\) times.
The difference of these edge counts equals the sum of degrees at \(S\) minus the sum at \(T^c\), within \(3\eta m^2\) of \(q(s+t-1)m^2\).
In particular for \(c/3\le s\le1-c/3\) and \(s+t\ge1\),
\begin{equation}
                   e_U(S,T)\ge (c^2/20)m^2.                 \label{eq:a1}
\end{equation}
A violation of Lemma~\ref{lem:hall} in \(F\) would give an empty rectangle with \(s+t>1\).
Both sets are nonempty.
The column minimum degree gives \(s\le1-c+\eta\), and the row minimum degree gives \(t\le1-c\), hence \(s>c\).
This contradicts \eqref{eq:a1}.

If \(\eta m<1\), then \(A'\) is edgeless and the matching already suffices.
Assume henceforth that \(\eta m\ge1\).
Choose \(p\) minimizing the number of conflicts.
Suppose \(x\) is an endpoint of one.
Form a digraph with arc \(u\to v\) when \((u,p(v))\) is safe in \(F\).
It has outdegree at least \(cm\), indegree at least \((c-2\eta)m\), and \(x\) has no loop.
For any vertex set \(S\) in the middle range in \eqref{eq:a1}, take \(T=p(S^c)\).
At least \((c^2/20-\eta)m^2\) arcs go from \(S\) to its complement.

Starting at \(x\), keep for each reached vertex one simple directed path from \(x\) with independent vertex set in \(A'\).
The first step reaches at least \((c-\eta)m\) vertices other than \(x\).
Reaching an in-neighbor of \(x\) closes an independent directed cycle.
Otherwise the reached set omits at least \((c-2\eta)m\) vertices.
In one more step, each saved path disallows at most its number of vertices times \((1+\Delta(A'))\) possible extensions.
For paths with at most \(100/c^2\) vertices the total number of discarded arcs is at most
\[
  m(100/c^2)(1+\Delta(A'))\le 200\eta m^2/c^2<c^2m^2/100.
\]
At least \(c^2m/40\) new endpoints are reached.
This cannot persist for \(\lceil 50/c^2\rceil\) steps.
Rotate \(p\) around the resulting cycle.
Edges to unchanged vertices are safe, no two moved vertices are adjacent, and the conflict at \(x\) is gone.
This contradicts minimality.
\end{proof}

\subsubsection{The small-product bound}\label{sec:swap}

For \(n>2ab\), start with a placement minimizing conflicts.
At a conflicted vertex \(x\), at most \(ab\) choices \(z\) fail the move test in \secref{move} and at most
\(ab\) fail its reverse. A \(z\) passing both differs from \(x\).
The edge \(xz\), if present, keeps the same unordered image under a swap. A conflicted neighbor \(z\) itself may pass both tests, so this raw count needs care.
In fact if \(x\) has \(k\) conflicted neighbors then \(x\) is counted \(k\) times in each of the two
bounds by length-two walks, with one further overlap between the bounds.
Their union has size at most \(2ab-2k+1\).
At least \(n-2ab+2k-1>k\) choices remain.
Choose one outside the \(k\) neighbors.
The swap strictly improves.
This standard elementary bound covers the small-product range.

\subsection{A preliminary packing with repeated exclusions}\label{sec:start}

We prove the following start lemma.
It will only be needed for Proposition~\ref{prop:reduction}(ii).
All constants denoted by \(O\) in this section are absolute unless subscripted.
Choose a sufficiently small fixed \(\tau_0\) in terms of \(\rho\), then take the two degree bounds sufficiently large in terms of \(\tau_0\) and \(\rho\).
Assume \(1/2\le\lambda_{\rm prod}\le 2\) and \(\Omega\ge\rho\).

First enlarge the graphs as in \secref{completion}, with an arbitrarily small relative increase in the degree bounds.
All the conclusions of this lemma refer to those enlarged graphs and bounds.
There is a partial packing of \(s n\) pairs with \(\tau_0/2<s<2\tau_0\) having the following properties.
Residual neighbor counts are taken at every vertex, including those already placed.

\begin{itemize}

\item All residual neighbor counts are at most \((1-s+\xi)a\) and \((1-s+\xi)b\), where \(\xi\) can be
made arbitrarily small \emph{after} \(\tau_0\) is chosen.
\item For each row \(x\) there is a set \(T_x\) of at least \(g n\) unused columns.
Every column in it has at least two neighbors in \(B\) among images of already placed \(A\)-neighbors of \(x\).
\item On the remaining sets of size \(m=(1-s)n\), the graph of assignments compatible with the partial
packing contains a regular spanning subgraph of degree \(q_0m\), with
\begin{equation}
                 q_0\ge 1-\lambda_{\rm prod} s+g,\qquad q_0\ge 0.9.       \label{eq:a2}
\end{equation}
Here \(g>0\) depends only on \(\rho,\tau_0\).
\end{itemize}

One subtle point is that for bounded smaller degree the random preliminary packing need not have extremely precise residual counts at every vertex.
Below we explain how to obtain the arbitrarily small tolerance and uniformity required for the next phase.

\subsubsection{Completing the degrees}\label{sec:completion}

We may work in supergraphs with bounds \(a_*,b_*\) inflated by arbitrarily small relative amounts, degrees
within an arbitrarily small relative tolerance of those bounds, and \(\Omega_*\ge\rho/2\).
We give details because local sparsity need not survive arbitrary edge additions.

For one graph of bound \(d\), choose an even integer \(d_*\) between \((1+\beta)d\) and \((1+2\beta)d\), for a fixed small \(\beta>0\).
Supply each vertex with \(d_*-d(v)\) stubs and pair all stubs.
The total is even and at least \(\beta nd\).
Throughout, \(d/n\le 2/\min(a,b)\) can be made sufficiently small.
We require loss from simplification at most \(\beta d\) per vertex and an increase of at most \(O(\beta)d^2\) in the number of edges in each neighborhood.

If \(d<n^{1/20}\), start by minimizing the number of extra loops and surplus copies of edges, counting
originals as compulsory. A bad extra edge \(uv\) can be switched with an extra edge \(wz\) far from
\(u\),\(v\), replacing them by \(uw\),\(vz\).
Endpoints of the second edge can avoid both closed neighborhoods since only \(O(d^2)\) edges meet them.
Even if both edges were loops, two loops become at worst one surplus copy.
Thus a simple completion exists.
Among simple completions minimize triangles using an added edge.
If \(uv\) is added and in a triangle, choose \(wz\) added with both ends outside the distance-two balls of
\(u\),\(v\), possible since only \(O(d^3)\) edges are excluded.
The switch creates no triangle (the two new edges have disjoint ends) and destroys one.
Thus all triangles are old.

For \(d\ge n^{1/20}\) pair uniformly.
At a fixed \(x\) expose its incident stub pairs first.
At each of at most \(2d\) draws the conditional probability of a loop or a repeated or old neighbor is \(O(d/(\beta n))\). A loop can cost two stubs.
For a new neighbor \(z\) the expected number of original edges from \(z\) into the currently exposed
neighborhood, including all original neighbors, is \(O(d^2/(\beta n))\), by summing at most \(2d^2\)
original incidences with point probabilities \(O(1/(\beta n))\).
Each increment is at most \(2d\).

Finally expose the remaining stubs in that neighborhood, at most \(4d^2\) draws, to count added internal edges.
Each hit has conditional probability \(O(d/(\beta n))\), since the remaining stub pool still has size at least \(\beta nd/2\) for sufficiently small \(d/n\).
The same denominator works in the first exposure.
For variables in \([0,1]\) of conditional mean at most \(p\), the exponential moment of their sum over
\(h\) trials is at most \(\exp((e-1)hp)\) at argument one, by convexity and iteration.
Scale the original-edge increments by \(2d\).
Taking \(d/n\) sufficiently small in terms of \(\beta\) gives all required bounds except with probability
\(O(\exp(-c_\beta d))\) per vertex. A union bound works.
Erase loops and extra copies.
This proves the completion claims, since edges in a neighborhood count triangles at its center.

Use the inflated degree bounds and supergraphs for \emph{all subsequent steps}, also when tracking
intersections and early duplicate sets. A packing of them suffices.
In the proof of the start lemma we temporarily write \(a,b\) for these bounds and \(\lambda_{\rm prod}\)
for the inflated product ratio, allowing it to be at most 3.
We will account for the change when returning to the original bounds.
Order the sides so \(a\le b\).

\subsubsection{The sampling rule and local counts}\label{sec:sampling}

Denote the row and column vertex sets by \(L\) and \(R\) locally.
Choose a uniform bijection \(\pi:L\to R\), and mark each row independently with probability \(\tau_0\).
View the mark as belonging to the pair \((u,\pi(u))\), so the column marks also form an independent product sample independent of the inverse permutation.
Keep exactly the marked pairs that conflict with no other marked pair.
They form a partial packing.

We describe counts at a fixed row \(x\).
At a column use the inverse experiment, interchanging \(a\) and \(b\).
Put \(\mathsf N_x=N_A(x)\).
Write \(P_x\) for the number of retained rows in \(\mathsf N_x\) and \(s_* = \tau_0\exp(-\lambda_{\rm prod} \tau_0)\).
Uniformly in \(x\), for any prescribed \(\nu>0\), we will obtain
\begin{equation}
 |P_x/a-s_*|\le\nu,\qquad
 J_2\le C \tau_0^2 n,\qquad
 |T_x|\ge h n, \quad h=\rho \tau_0^2/1000,                       \label{eq:a3}
\end{equation}
where \(C\) is absolute, \(T_x\) consists of unmarked columns hit by at least two retained neighbors of
\(x\), and \(J_k\) counts ordered distinct marked \(u_1,\ldots,u_k\in \mathsf N_x\) and a common neighbor
\(y\) of their images in \(B\).
Marked columns discarded in the sampling rule are unused, but are unnecessary in \(T_x\).

For control of \(P_x\) let \(\mathsf C_j\) count a marked \(u\in \mathsf N_x\) and an unordered \(j\)-set
of other marked rows adjacent to \(u\) whose images neighbor \(\pi(u)\).
In particular \(\mathsf C_0\) counts marked rows in \(\mathsf N_x\).
Inclusion-exclusion through odd and even truncations bounds \(P_x\) from below and above respectively,
since for \(k\) conflicts the sum through \(l\) terms of \(\sum_j(-1)^j\binom{k}{j}\) is
\((-1)^l\binom{k-1}l\) when \(k>0\).
With \((z)_j\) denoting falling factorials,
\begin{equation*}
 \mathbb E \mathsf C_j=\tau_0^{j+1}\sum_{u\in \mathsf N_x}\binom{d_A(u)}j
       \frac{\sum_v(d_B(v))_j}{n(n-1)_j}.
\end{equation*}
For fixed \(j\) this divided by \(a\) differs from \(\tau_0(\lambda_{\rm prod} \tau_0)^j/j!\) by \(O_j(\beta+1/a+1/b)\).
Choose fixed odd and even truncations making both exponential tails smaller than \(\nu/8\), then choose \(\beta\) small and the minimum degree bound large.
This allows arbitrarily accurate estimates, including when the smaller degree is constant but sufficiently large.

Let \(J_2^+\) count only pairs in \(J_2\) for which the two marked pairs do not conflict.
Put \(p_x=2e(A[\mathsf N_x])/a^2\) and \(p'_y=2e(B[N_B(y)])/b^2\).
Then
\begin{equation}
 \mathbb E J_2^+
 = \frac{\tau_0^2}{(n)_2}
 \left[(|\mathsf N_x|)_2\sum_y(d_B(y))_2
          -a^2 p_x b^2\sum_y p'_y\right].                    \label{eq:a4}
\end{equation}
Write \(\bar p'=n^{-1}\sum_y p'_y\).
Since \(1-p_x\bar p'\ge ((1-p_x)+(1-\bar p'))/2\ge\rho/4\), this is at least \(\rho \tau_0^2 n/32\) for
sufficiently small completion error and large minimum bound.
We used \(\lambda_{\rm prod}\ge1/2\).
The same formula without the subtraction gives \(\mathbb E J_2=O(\tau_0^2 n)\), and \(\mathbb E J_3=O(\tau_0^3 n)\) by counting ordered triples.

Let \(\mathsf K\) count the choices of a term of \(J_2\) and a third distinct marked row \(z\) conflicting with the first of the two rows.
Let \(\mathsf M\) count terms of \(J_2\) whose center \(y\) is marked.
Conditional on the two specified pairs, at most \(a\) choices of \(z\) each have conflict probability at most \(b/(n-2)\) and mark probability \(\tau_0\).
The center is different from both images.
Consequently
\begin{equation*}
          \mathbb E \mathsf K\le \tau_0 ab\,\mathbb E J_2/(n-2),\quad
          \mathbb E \mathsf M=\tau_0\mathbb E J_2.
\end{equation*}
Deterministically
\begin{equation}
            2|T_x|\ge J_2^+ -2\mathsf K-J_3-\mathsf M.                        \label{eq:a5}
\end{equation}
At a center with \(l\) at least three marked hits, \((l)_3\ge(l)_2\).
With exactly two, the two orders can be lost through a mark at the center or a conflict with a third row.
The factor two at \(\mathsf K\) covers either end.
The identity and bounds apply even for a center whose preimage is \(x\).

In particular \eqref{eq:a3} follows if the finitely many counts are within sufficiently small fixed
tolerances of expectation, in units \(a\) for \(\mathsf C_j\) and \(n\) for the others.
We choose \(\tau_0\) small enough that the errors of order \(\tau_0^3\) in \eqref{eq:a5} are at most \(\rho \tau_0^2/128\).
Tolerances for the \(\mathsf C\) counts may be far smaller.
In one application below we omit \(\mathsf M\) at small-degree roots, first obtaining at least \(4hn\)
distinct centers hit by two retained neighbors, before excluding marked centers.
The same calculation without \(\mathsf M\) gives that stronger intermediate bound.

\subsubsection{A moment estimate for the counts}\label{sec:moments}

Here are details to handle all degree ratios without assuming \(a\gg\log n\).
Use \(a\) as the bound at the root and \(b\) on the opposite side in this subsection, regardless of their order.
For each fixed even \(r\) and each variable
\begin{equation*}
     Z\in\{\mathsf C_j, J_2/b, J_2^+/b, J_3/b, \mathsf K/b, \mathsf M/b\},
\end{equation*}
we have
\begin{equation}
             \mathbb E|Z-\mathbb E Z|^r\le C_{r,j} a^{r/2}.   \label{eq:a6}
\end{equation}
For the variables other than \(\mathsf M\), the same bound about the unconditional mean holds conditional on \emph{any one} specified mapping \(i\mapsto v\).
Constants can depend on the fixed list of pattern sizes.
We give a counting proof.

Expand \(Z\) as a sum of indicators of partial bijections with all specified pairs marked.
Give each term its weight, either 1 or \(1/b\), retaining multiplicity from auxiliary centers.
For \(\mathsf M\) include the pair with image \(y\) as an extra specified pair.
Use a fixed order for an unordered selection, or divide by its factorial.
If a term \(\mathcal H\) has \(k\) pairs, its probability is \(\tau_0^k/(n)_k\).
We need two bounds for sums with weight \(n^{-k}\) in place of this probability.

\begin{itemize}

\item All terms together have weighted sum \(O(a)\).
\item For a fixed list \(H\) of boundedly many cells, terms touching any row or column of \(H\) have
weighted sum \(O_H(1)\) when counted with \(n^{-|\mathcal H\setminus H|}\).
Here a shared cell costs no factor, and sharing just a row or just a column still costs \(1/n\). \(H\) need not be consistent.
\end{itemize}

For clarity, first count the initial pair \((u,v)\) with \(u\in \mathsf N_x\).
It costs at most \(a\) summed over all choices.
Each added conflicting pair has at most \(ab\) choices of cost \(1/n\) each.
In the \(J\) counts one can choose the center among \(b\) neighbors of \(v\), canceling the normalizing
factor, and each further hit has at most \(ab\) choices. A marked-center pair at a fixed center costs at
most one in total.

These arguments also work if some pairs are prescribed free, with a bounded factor for choosing which entries of \(H\) are used.
If the initial pair itself is fixed, the first factor is now \(O(1)\).
If a conflicting leaf is fixed, start with its parent restricted to \(\mathsf N_x\) and to neighbors of the fixed image, again at cost \(ab/n\).
In \(\mathsf K\) that parent is one of the hits and can be taken first.
If any hit is fixed, start at it.
If only the center pair is fixed, start with the fixed center and each hit costs at most \(ab/n\).
Finally, when just a row or column is prescribed with no shared cell, sum the corresponding
single-pinned-cell estimate over at most \(n\) choices with the factor \(1/n\) restored.
If there is also a shared cell we already have the required estimate.
This proves both bounds.

For an \(r\)-tuple of terms connect two when they share a row or column.
Suppose there are \(l\) isolated terms and \(f\) other connected components.
The absolute centered joint expectation is bounded by
\begin{equation}
      O_r(1) n^{-|\cup_i \mathcal H_i|}\,n^{-\lceil l/2\rceil}.         \label{eq:a7}
\end{equation}
To see the extra factor, expand the centered indicators of all nonisolated terms first.
An inconsistent selected collection has zero joint probability.
For a consistent selected union of \(h\) cells, the \(l\) isolated terms have disjoint cells and vertices outside it.
Factor out their unconditional individual probabilities.
In the remaining alternating sum over subsets \(I\) of isolates, the probability ratio is
\begin{equation*}
            \frac{\prod_{i\in I}(n)_{k_i}}
                 {(n-h)_{\sum_{i\in I}k_i}}.
\end{equation*}
In its logarithm the coefficient of \(n^{-d}\), \(d\ge1\), equals
\begin{equation*}
 \frac1d\left[\sum_{j=0}^{\sum_{i\in I} k_i-1}(h+j)^d
             -\sum_{i\in I}\sum_{j=0}^{k_i-1}j^d\right].
\end{equation*}
It is a polynomial of degree at most \(d+1\) in the membership bits of \(I\), since a sum of \(d\)-th
powers is a polynomial of degree at most \(d+1\) (also immediate in the falling factorial basis).
Exponentiating the series gives degree at most \(2d\) at order \(d\).
All degrees below \(l\) cancel in the alternating sum.
Taylor remainders are uniform since the tuple sizes are bounded.
The other probability factors cost at most a constant times \(n^{-|\cup \mathcal H_i|}\) including terms replaced by individual means.
This proves \eqref{eq:a7}, even with inconsistencies among nonisolated terms.

Sum by connected-component orders, adding one touching term at a time.
The two weighted bounds give \(O_r(a^{l+f})\) before the extra cancellation.
Since \(2f+l\le r\) and \(a\le n\), \eqref{eq:a6} follows.
Under one pinned mapping treat its cell as an additional permanent component of cost one.
Isolated terms for the cancellation must also avoid the pinned row and column.
Components attached to the pin cost \(O(1)\) for their first touching term and each subsequent term.
In the ratio above \(h\) includes the pin, whose mark is not prescribed. A term touching the pin but
incompatible with it can occur only via its subtracted mean.
More explicitly, with \(H\) the singleton pin, the probability factor in \eqref{eq:a7} uses \(n^{-|(\cup_i
\mathcal H_i)\setminus H|}\), and the weighted summation starts with \(H\) already present.
This is the same \(O_{r,j}(a^{r/2})\) bound about the unconditional mean.

\subsubsection{Simultaneity at unequal degrees}\label{sec:simult}

Return to \(a\le b\).
Whenever \(a\ge n^{1/20}\), \eqref{eq:a6} with a sufficiently large fixed \(r\) and Markov's inequality
give \eqref{eq:a3} simultaneously on both sides by a union bound.
Suppose now \(a<n^{1/20}\).
The following argument is needed since the threshold on \(\min(a,b)\) is independent of \(n\).

At each row use the tests leading to \eqref{eq:a3} \emph{except} \(\mathsf M\).
All these tests depend only on the marks and mappings in a set \(S_x\) of at most \(1+a+a^2\) rows at distance at most two from \(x\).
Each row belongs to at most this many such sets.
By \eqref{eq:a6} and a sufficiently large fixed moment, the probability of failure at any root is at most \(a^{-30}\), even given any one mapping.
Split a failure into atomic events, each specifying the injection of \(S_x\) and its marks.
Connect atoms with intersecting row sets or intersecting image sets.

Here is a direct local lemma argument.
For a fixed atom \(E\), planting its mappings in an unconditional uniform permutation by successive swaps
with the desired images gives a uniform permutation conditional on the specified injection.
This follows at each step by equal fiber sizes on the remaining permutations.
Plant the required marks as well.
Every formerly occurring nonneighbor atom still occurs since it uses neither the planted rows nor the planted columns.
Thus the probability of \(E\) conditional on avoiding any set of nonneighbors is at most its unconditional probability.
For a fixed row, the sum of probabilities of atoms involving it is \(O(a^2 a^{-30})\).
For a fixed column \(v\), sum over roots \(x\) and rows \(i\) in \(S_x\) the probability
\(n^{-1}\Pr(\text{failure at }x\mid \pi(i)=v)\) to obtain the same bound.
Consequently the sum at neighbors of any atom is \(O(a^4 a^{-30})\).

Assign each atom weight twice its probability.
For a sufficiently large minimum bound the product of one minus the weights of its neighbors is at least one half, by the union bound for products.
Induct on the size of a conditioning set of avoided atoms.
First avoid the nonneighbors, and divide the conditional upper bound on the atom's probability by the conditional probability of avoiding the neighbors.
The latter is at least the product of their one-minus-weights by the induction hypothesis applied successively.
This proves that every conditional probability in the induction is at most its weight, and hence that simultaneous avoidance has probability at least
\begin{equation}
                       \exp(-4n a^{-30}).                       \label{eq:a8}
\end{equation}

For the omitted row condition, expose the local injection and its marks.
The set of centers hit twice by retained neighbors is now known because survival of those neighbors is local.
At most \(1+a+a^2\) such centers have preimages in the exposure.
Conditional even on the rest of the permutation, remaining marks are independent.
If there are at least \(4hn\) centers, the probability of fewer than \(hn\) unmarked ones is
\(\exp(-\Omega_h(n))\) for \(\tau_0\) small, by the elementary exponential moment bound for independent
bits.
Take a union bound over roots.
This is an unconditional bound for passing the local tests but failing the unmarked-center conclusion at some root.

On the large-degree side use bounded differences under the original unconditional distribution.
For a column \(y\) track directly the number of retained neighbors, the number of unmarked common centers
with at least two retained hits, and \(J_2\) there. A transposition of the permutation or a single mark
change affects retention for at most \(2+2a\) rows, since only these rows or their \(A\)-neighbors change
their conflict tests.
This changes the retained count by \(O(a)\) and the number of unmarked centers by \(O(a^2)\), including changed marks at centers.
For \(J_2\), the subset of marked preimages of neighbors of \(y\) changes by at most four vertices, and each vertex contributes at most \(2a^2\) ordered paths.

The expectation of the retained count is within \(\nu b/2\) of \(s_* b\) by the truncation argument.
The expected center count is at least \(4hn\) by \eqref{eq:a4}--\eqref{eq:a5}, and \(\mathbb E J_2=O(\tau_0^2n)\).
Exposing marks and then the permutation, each martingale increment is bounded by the corresponding change
bound, using the transposition coupling for the next image.
The bounded-increment exponential estimate therefore gives total failure probability at most
\begin{equation*}
             O(n)\exp(-c_{\tau_0,\rho,\nu} n/a^4),
\end{equation*}
since \(b\ge n/(2a)\).
For example, the estimate follows by iterating \(\mathbb E(e^{zX}\mid\mathcal F)\le e^{z^2 L^2/2}\) for
centered increments in \([-L,L]\), which follows from convexity and \(\cosh u\le e^{u^2/2}\).
Both global failure bounds together are strictly less than \eqref{eq:a8} for sufficiently large \(a\) and \(n\) in the stated range.
This proves \eqref{eq:a3} on both sides simultaneously, with the same chosen partial packing.

\subsubsection{From counts to the factor}\label{sec:factor}

Summing \(P_x\) over all row roots counts each retained row with its degree.
Thus \(s=s_*+O(\nu+\beta)\).
By decreasing the two errors we have \(s\in(\tau_0/2,2\tau_0)\) and all residual neighbor counts within
\(\xi\) times the degree bound of \((1-s)\) times that bound, for arbitrary fixed \(\xi>0\).
This includes vertices already placed.

For a row \(x\) the sum of the residual \(B\)-degrees of the images of its retained neighbors is
\begin{equation*}
             \lambda_{\rm prod} s(1-s)n + O(\xi n).
\end{equation*}
The number of distinct excluded unused columns is this sum minus the saving from repetitions.
The saving is at least \(hn\) by \eqref{eq:a3} and at most \(J_2/2\), because multiplicity \(l\) saves \(l-1\le\binom l2\) for positive \(l\).
The same statements hold at columns.
Taking \(\xi\) small enough gives minimum allowed density at least \(d=1-\lambda_{\rm prod} s+h/2\) on each side and maximum at most \(d+O(\tau_0^2)\).
By \secref{dense} a regular spanning subgraph exists of density at least \(d-O(\tau_0^3)-1/m\).
Choosing \(\tau_0\) sufficiently small in terms of \(\rho\) gives \eqref{eq:a2}, for example with \(g=h/8\).
The duplicate sets have at least this size in units of \(n\) as well.

For clarity, the conclusion concerns the completed graphs and their inflated bounds.
Starting from the original pair, the relative inflation \(2\beta\) is arbitrarily small, and all
subsequent applications use the inflated \(\lambda_{\rm prod}\).
No duplicate is credited in a graph from which its supporting edge has been removed.

\subsection{Continuing a partial packing}\label{sec:continue}

We give this step separately. It makes the result for arbitrary graphs with fixed slack independent of the more involved preliminary packing argument.

\subsubsection{Inputs and constants}\label{sec:inputs}

Assume \(1/2\le\lambda_{\rm prod}\le2\), \(a\le b\), and the smaller bound is sufficiently large. A partial packing of \(sn\) vertices is given.
On the remaining \(m_0=(1-s)n\) vertices per side take a regular graph of compatible cells of density \(q_0\ge0.9\).
Suppose \(s\le1/4\), and at all vertices the residual neighbor counts are at most \((1-s+\xi)a\) and \((1-s+\xi)b\).
Let \(T_x\) be any set of initially unused columns, each already excluded at least twice by the partial packing at row \(x\).
Empty sets are allowed.
Suppose for some fixed \(0<\sigma_{\rm ext}<1/10\)
\begin{equation}
 q_0-\lambda_{\rm prod}(1-s)\ge 4\sigma_{\rm ext},\qquad
 1-\lambda_{\rm prod}+|T_x|/n\ge4\sigma_{\rm ext}\quad(\text{every }x).            \label{eq:a9}
\end{equation}
We prove completion whenever \(\xi\) is sufficiently small depending only on \(\sigma_{\rm ext}\).

Set \(c=\sigma_{\rm ext}^2/10\) and choose \(\eta\) as in \secref{rotation}.
Choose a small constant \(r_{\min}<\eta/1000\).
Stop when \(m=\lceil r_{\min} n\rceil\) vertices remain per side.
At step \(i\), starting with \(i=0\), write
\begin{equation*}
 m_i=m_0-i,\quad r_i=m_i/n,\quad
 \lambda_{+}=\lambda_{\rm prod}+\sigma_{\rm ext},\quad q_i=q_0-\lambda_{+} i/n,\quad H_i=\lambda_{+}/(n q_i).
\end{equation*}
Thus \(q_i\ge3\sigma_{\rm ext}\) throughout.
In this section constants in estimates may depend on \(\sigma_{\rm ext},r_{\min}\).
We use a small error threshold \(\alpha_{\rm stop}\), chosen after \(r_{\min}\), and a still smaller noise
tolerance \(\theta_{\rm err}\), chosen after \(\alpha_{\rm stop}\).
The preliminary tolerance \(\xi\) can be taken at most \(\theta_{\rm err}\).
All choices precede the final lower bound on the two degrees.
These choices are uniform for the initial data satisfying \eqref{eq:a9}.

\subsubsection{The common deletion probability}\label{sec:hazards}

Write \(U\) for the current graph of live cells, \(E\) for its number of edges, \(d_x,d_y\) for row and column degrees in \(U\).
Choose one live cell \((u,v)\) uniformly, add it to the partial packing, remove its row and column and every cell in \(N_A(u)\times N_B(v)\).
For each live cell \(xy\) the probability of this last kind of removal is exactly
\begin{equation}
        h_{xy}=e_U(N_A(x),N_B(y))/E.                           \label{eq:a10}
\end{equation}
The sets in the numerator are intersected with the current sides.
This event is disjoint from removal of either endpoint of \(xy\), because the two graphs have no loops.
Thin further so that the unconditional probability given the current state of deletion \emph{apart from endpoints} is
\begin{equation*}
                  h'_{xy}=\max(h_{xy},H_i).
\end{equation*}
Specifically, on surviving both tests remove \(xy\) independently with probability
\begin{equation*}
 \frac{(H_i-h_{xy})_+}{1-(d_x+d_y-1)/E-h_{xy}}.
\end{equation*}
All estimates below are made while \(E\ge\sigma_{\rm ext} m_i^2\), which will hold up to the stopping boundary used in the proof.
The denominator is then \(1-O(1/n)\) by \(ab\le2n\).
The extra coins can be coupled below independent flags of probability \(C/n\).
No simultaneous independence of natural deletions is assumed.

\subsubsection{Variables and drift estimates}\label{sec:drift}

In this subsection put \(m=m_i,r=r_i,q=q_i\). Track the following normalized quantities.

\begin{itemize}

\item At each current row and column track \(d_x/m,d_y/m\) against \(q\).
\item At \emph{every} original vertex track the fraction of its neighbors still present, dividing by the corresponding degree bound \(a\) or \(b\).
Write these as \(f_x,f_y\).
Their comparison values are their initial values times \(m/m_0\).
Thus without errors the upper bounds are \(r+2\xi\).
\item For every \(T_x\) track \(|T_x\cap R_i|/m\) against \(|T_x|/m_0\), where \(R_i\) is the remaining column set.
\item At pairs of distinct current rows track \(z_{xx'}=|N_U(x)\cap N_U(x')|/m\) from below. Its initial value is at least \(2q_0-1\).
\end{itemize}

Stop each individual comparison of a degree or a common-neighbor count at removal of a required row or column.
On the step removing that endpoint freeze its normalized value and comparison value, so the change of their difference then is zero.
Neighbor fractions and set counts continue even after the named vertex is removed.

Write \(e_x\) for the sum of the absolute degree-density and neighbor-fraction errors at row \(x\), and
\(e_*\) for the maximum absolute error over the column quantities and all set fractions.
Write \(\bar e=n^{-1}\sum_x e_x\) using all original rows.
At a row absent from the initial residual graph the degree-density error is set to zero.
The analogous convention applies to columns.
Operate until \(e_*>\alpha_{\rm stop}\) or the prescribed end.
On all steps before this stopping boundary,
\begin{equation}
 E=(q\pm e_*)m^2,\qquad
 h_{xy}\le \frac{ab(r+2\xi+e_x)(r+2\xi+e_*)}{(q-e_*)m^2}.
                                                                  \label{eq:a11}
\end{equation}
By taking \(\alpha_{\rm stop},\xi\) sufficiently small, when \(e_x=0\) the upper bound is at most \(H_i\), by the fixed margin \(\sigma_{\rm ext}\).
Thus for \emph{every} row
\begin{equation*}
             0\le h'_{xy}-H_i\le C e_x/n.
\end{equation*}
In particular any selection of a column has point probabilities \((1+O(e_*))/m\).
At a row \(u\) they are \((1+O(e_*+e_u))/m\).
The expected change of the signed error in \(f_x\) therefore has absolute value at most
\begin{equation*}
          \frac Cn\left(e_x+e_*+\frac1a\sum_{u\in N_A(x)}e_u\right).
\end{equation*}
Indeed under uniform sampling its expected decrement is \(f_x/m\), and this identity holds for the comparison value as well.
We keep the local sum because errors could concentrate in a single neighborhood.
For \(f_y\) and all set fractions the corresponding bound is \(C e_*/n\), since both use column selection.

For row \(x\) the expected change of the signed error of its normalized degree is \(O((e_x+e_*)/n+1/n^2)\).
The expected loss from choosing a column in its live neighborhood while keeping \(x\) is
\begin{equation*}
                 \sum_{y\in N_U(x)} (d_y-1)/E=d_x/m+O(e_*+1/n).
\end{equation*}
The expectation of the other loss times the indicator that \(x\) is not chosen is \(H_i d_x+O(e_x)\).
Renormalizing on a surviving step adds \((1-d_x/E)d_x/m\) before division by \(m-1\).
Use \(H_i q=\lambda_{+}/n\).
Freezing the comparison at endpoint removal changes the expected decrement by \(O(1/n^2)\).
For a column the same calculation gives \(O((e_*+\bar e)/n+1/n^2)\), since the sum of row errors over any subset is at most \(n\bar e\).

For a pair of rows the analogous calculation before either has been removed gives
\begin{equation}
       \mathbb E(\Delta z_{xx'}\mid\mathcal F_i)
                  \ge -2H_i z_{xx'}-O((e_*+e_x+e_{x'})/n+1/n^2).  \label{eq:a12}
\end{equation}
The loss of common columns from choosing a column, while keeping both rows, has expectation at most \(z_{xx'}+O(e_*)\).
The two nonendpoint hazards cost at most twice \(H_i\) plus the excesses per common column by the union bound.
The denominator change cancels the first main term as before.
Correlated deletions can improve this lower estimate.

\subsubsection{Random errors and their propagation}\label{sec:noise}

For each tracked signed error and each pair count, subtract its one-step conditional mean change from the actual change and sum.
These give martingales starting at zero, stopped as specified above.
For any fixed small \(\theta_{\rm err}>0\), the probability that the maximum absolute martingale value exceeds \(\theta_{\rm err}\) is at most
\begin{equation}
   2\exp(-c_{\theta_{\rm err}} a)\quad\text{at a row or pair of rows},\qquad
   2\exp(-c_{\theta_{\rm err}} b)\quad\text{at a column or set}.             \label{eq:a13}
\end{equation}
Here and below the exponents may be decreased by fixed constants. We supply the tail argument, including the thinning noise.

For a row variable or pair take \(k=a\). A one-step absolute change is bounded by \(C/n+(C/k)I+C Z/n\),
where \(I\) is the indicator that the selected row belongs to the relevant one or two \(A\)-neighborhoods,
of conditional probability at most \(Ck/n\).
At most \(2b\) cells of the rows can be lost to that natural deletion and \(b/n\le2/a\).
The variable \(Z\) counts dominating independent flags among at most \(2n\) coins of probability \(C/n\),
with uniformly bounded exponential moments of any fixed order.
These flags may be drawn independently of \(I\).
For column variables interchange \(a\) and \(b\).
For a set fraction the absolute change is just \(O(1/n)\), so \(k\) may be \(b\).
The bounds include the comparison changes and permit freezing.

For a centered increment \(X\) the same bound holds after enlarging \(C\). For \(|z|\le c_0 k\),
\begin{equation*}
 \mathbb E[X^2 e^{|zX|}\mid\mathcal F_i]\le C_1/(nk),\qquad
 \mathbb E[e^{zX}\mid\mathcal F_i]\le\exp(C_1 z^2/(nk)).
\end{equation*}
The first inequality follows by squaring the three-term bound, using the probability of \(I\) and the bounded exponential moments of \(Z\).
The second follows by Taylor's inequality.
Multiply these conditional bounds along the path, stopping at the first crossing of \(\theta_{\rm err}\) or the end.
The probability of a positive crossing is at most \(\exp(-z\theta_{\rm err}+C_1z^2/k)\) for positive \(z\) in range.
Choose a sufficiently small positive multiple of \(k\) and repeat with negative sign.
This proves \eqref{eq:a13}.

As \(b\ge\sqrt{n/2}\), the union bound handles all column and set martingales.
By expectation and Markov's inequality there is a common outcome in which they are all within
\(\theta_{\rm err}\), the number of original rows exceeding \(\theta_{\rm err}\) in either martingale is
at most \(\theta_{\rm err}^2 n/a\), and at most \(\theta_{\rm err} n^2\) pair martingales exceed it.
Indeed \(a\exp(-c_{\theta_{\rm err}} a)\) tends to zero.
These bounds refer to martingale maxima, including the steps up to a possible stop.
No conditioning is used in \eqref{eq:a11}--\eqref{eq:a13}.

We now propagate errors on this outcome.
This also explains why a rare row failure need not spoil its whole neighborhood.
Let \(v(i)\) have coordinates \((e_x)_x,e_*\) at step \(i\).
Define a nonnegative linear operator \(\mathcal T\) by
\begin{equation*}
 (\mathcal T v)_x=v_x+v_*+a^{-1}\sum_{u\in N_A(x)}v_u,\qquad
 (\mathcal T v)_*=v_*+n^{-1}\sum_x v_x.
\end{equation*}
It has norm at most 3 both in the maximum norm and in \(\|v\|_1'=|v_*|+n^{-1}\sum_x |v_x|\).
In the latter use the maximum degree bound in summing over \(x\).
With \(b_{\rm exc}\) the indicator vector of the exceptional \emph{martingale} rows, zero in the star
coordinate, the preceding drift estimates give, coordinatewise up to and including the stopping step,
\begin{equation}
 v(i)\le C(\theta_{\rm err}+1/n)\mathbf{1}+C b_{\rm exc}+
                  (C/n)\sum_{j<i}\mathcal T v(j).                         \label{eq:a14}
\end{equation}
For exceptional rows simply use the deterministic bound on the errors, which are at most two.
This avoids needing any bound on the size of their noise.
For other rows both martingales are bounded and their signed drifts have the bounds just proved.

Iterating \eqref{eq:a14} gives \(v(i)\le \exp(C\mathcal T)[C(\theta_{\rm err}+1/n)\mathbf{1}+C b_{\rm
exc}]\), by the binomial expansion for \((I+C\mathcal T/n)^i\).
The matrix exponential majorizes the binomial expansion entrywise because \(\mathcal T\) is nonnegative and \(i\le n\).
The first term is uniformly \(O(\theta_{\rm err}+1/n)\).
The second is a \emph{single time-independent} nonnegative vector of primed norm \(O(\theta_{\rm err}^2/a)\).
Hence the star error never reaches \(\alpha_{\rm stop}\) for small \(\theta_{\rm err}\), and outside a
fixed set of at most \(C'\theta_{\rm err} n/a\) rows all errors are \(O(\theta_{\rm err})\) for all steps.
Call those outside this set good.
All constants here are independent of \(\theta_{\rm err}\) for sufficiently small \(\theta_{\rm err}\) with \(n\ge 1/\theta_{\rm err}\).

For any two final good rows whose pair martingale stays within tolerance, iterate \eqref{eq:a12}.
The product of the factors \(1-2H_i\) through the end equals \((q_{\rm end}/q_0)^2+O(1/n)\), since \(q_{i+1}/q_i=1-H_i\) and \(\sum H_i^2=O(1/n)\).
In summing martingale differences against products of subsequent factors, the weights increase from a number in \([0,1]\) to 1.
Summation by parts bounds the noise by \(2\theta_{\rm err}\).
Thus at the end
\begin{equation}
       z_{xx'}\ge(2q_0-1)(q_{\rm end}/q_0)^2-O(\theta_{\rm err}+1/n)>c.      \label{eq:a15}
\end{equation}
Only surviving pairs enter this conclusion.
The stopping and freezing conventions in the martingales require no assertion about probabilities conditional on survival.

\subsubsection{Finishing with atypical rows}\label{sec:atypical}

Write \(m=rn\) at the end of the process.
All remaining edges of \(U\) are compatible with the partial packing.
Let \(F\) include \emph{all} individually compatible cells for these two remaining sets, restoring any artificially deleted ones.
We check \secref{rotation}.

The column and good-row degrees of \(U\) are \((q_{\rm end}\pm O(\theta_{\rm err}))m\).
By \eqref{eq:a15} all except at most \(\theta_{\rm err} n^2+2C'\theta_{\rm err} n^2/a\) ordered pairs have the required common choices.
Take \(\theta_{\rm err}\) small enough compared with \(\eta,r_{\min}\).
Every vertex on the \(B\) side has residual \(B\)-degree at most \((r+O(\theta_{\rm err}+\xi))b\), including previously assigned vertices.
An arbitrary full bijection extending the partial packing, even one creating conflicts, excludes at most
\begin{equation}
         a(r+O(\theta_{\rm err}+\xi))b
                  - (|T_x|/m_0-O(\theta_{\rm err}))m                      \label{eq:a16}
\end{equation}
of the final columns at each row \(x\) when applying the test in \secref{move}.
Indeed, add up the residual degrees of the images of all its neighbors.
Each surviving member of \(T_x\) is counted at least twice, with witnesses fixed at the start.
Since \(m_0\le n\), \eqref{eq:a9} leaves at least \(cm\) choices by taking \((\theta_{\rm err}+\xi)/r_{\min}\) small.
These are all in \(F\).
This proves its minimum row degree and the stronger safe-choice requirement, independently of any matching selection.

For a good row the number of unsafe cells from the residual graphs is at most \((r+O(\theta_{\rm err}+\xi))^2 ab\). For any column it is at most
\begin{equation*}
           (r+O(\theta_{\rm err}+\xi))^2 ab + a(C'\theta_{\rm err} n/a).
\end{equation*}
For the latter sum the residual \(A\)-degrees at preimages of the remaining \(B\)-neighbors, allowing degree \(a\) at every exceptional row.
Both bounds are below \(\eta m\) by the choices of \(r_{\min}\) and \(\theta_{\rm err}\).
Also \(a\le\sqrt{2n}\le\eta m\) for large \(n\). \secref{rotation} supplies a perfect packing of the remaining graphs compatible with the fixed pairs.
This proves the completion assertion.

\subsection{Proof of the reduction}\label{sec:deduce}

If \(ab<n/2\), use \secref{swap}.
Otherwise for Proposition~\ref{prop:reduction}(i) order the graphs so \(a\le b\) and begin with \(s=0,q_0=1\) and all \(T_x\) empty.
The two margins in \eqref{eq:a9} equal \(1-\lambda_{\rm prod}\ge\varepsilon\).
Take \(\sigma_{\rm ext}<\min(1/10,\varepsilon/5)\) and use \secref{continue} with \(\xi=0\).

For Proposition~\ref{prop:reduction}(ii) choose \(\tau_0\) small in terms of \(\rho\) as in \secref{start}, hence \(g=\rho \tau_0^2/8000\).
Choose \(\delta=g/16\) and \(\sigma_{\rm ext}=g/10\). \secref{continue} fixes the required tolerances in terms of this margin alone.
Choose the errors of \secref{start} accordingly, with degree inflation so small that the \emph{inflated} ratio is at most \(1+g/4\).
Increase the lower threshold on \(\min(a,b)\) last to meet all bounds.
For that ratio both margins in \eqref{eq:a9} are at least \(1-\lambda_{\rm prod}+g\ge3g/4\).
The completed graphs pack, so deleting the auxiliary edges proves the assertion for the given graphs.

\section{The integer margins at the endpoint}\label{sec:margins}

We prove the assertion used in \secref{counts} for the small case.
Recall \(k=P-q\), \(l=Q-p\), \(M=n-PQ+kl\) and the hole margins in \eqref{eq:b4}.
An offset is a count minus the baseline \(k\) or \(l\) appropriate to its side. A positive offset at a large deficiency can create a cut obstruction.
We therefore keep a small fraction of the labels out of reach of positive offsets when the sum of the offsets is small.
The choice of labels otherwise remains available to the coloring argument.

\subsection{Balanced counts and signed offsets}\label{sec:mrules}

The following rules specify the counts for \(M\ge-1\) and the auxiliary counts used when \(M<-1\).
Use the bounded and large cases specified in \secref{targets}.
We may pass to a subsequence fixing these alternatives.
Except where specified, use floor and ceiling of the mean, with their exact multiplicities. A bounded side
of mean exactly two may replace two sizes two by one and three if its degree scale exceeds its number of
colors.
This option will be used only if a perfect matching fails in the complement.
In that case \(l\le1\) for \(X\), since \(q<P\) and \(2q=|X|\ge lP-1\), and similarly for \(Y\).

Only the numbers of classes of the different sizes have to be decided first.
On a bounded side the labels may be permuted subject to the exclusions below.
On a large side fix any permitted counts before the bisections of \secref{propagate}.
All statements about the hole set apply to \emph{every} labeling allowed by these rules, for sufficiently late members of the chosen subsequence.

Here are the rules when \(M\ge-1\).

\begin{itemize}

\item If \(0\le (M+D_A)/q<10^{-5}\), put positive \(b_j'\) only outside the largest \(\zeta q\) entries of
\(f\), rounding the excluded number down and breaking ties arbitrarily.
Here \(\zeta=10^{-5}\).
The transpose uses \(0\le(M+D_B)/p<10^{-5}\) and \(d_i\).
Pass to subsequences so ratios have limits in the extended half-line.
In this rule the offsets are zero or one.
The optional parity change cannot occur in this regime.
\item A sum of offsets equal to \(-1\) requires one short color.
For \(X\) this means \(M=-1,D_A=0,l\ge1\).
Then \(D_B\ge1\) provided \(k\le0\), as follows from \(|Y|\ge0\).
In fact \(k\le0\) follows from \(D\ge-1\) and \(l\ge1\).
Put the short color at a positive \(f_j\).
The transposed rule applies if \(M+D_B=-1\).
Both exceptions cannot occur together.
\end{itemize}

For \(M<-1\), interchange the sides so \(k=-K_0<0,\ l\ge1\), and put \(c_0=-M\). Then
\begin{equation*}
 2\le c_0\le K_0l+1,\qquad D_B\ge K_0p+c_0 .
\end{equation*}

When \(M<-1\), remove \(r_j\) units from \(f_j\) with \(0\le r_j\le\min(f_j,l)\) and \(\sum r_j=c_0\). Indeed
\begin{equation*}
 \sum_j\min(f_j,l)\ge \min(1,l/\max f_j)D_B\ge c_0
\end{equation*}
for all sufficiently late indices.
In fact \(D_B\ge K_0p+c_0\) and \(\max_j f_j\le t^{0.9} Q\), so the capacity inequality already holds at fixed small \(t\).
The stronger estimate \(\max_j f_j=o(Q)\) holds along the diagonal.
Apply the rules for \(M=0\) to the auxiliary data
\begin{equation*}
 f_j^*=f_j-r_j,\qquad (b_j')^*\text{ balanced of sum }D_A,
 \qquad h_j=l-r_j+(b_j')^* .
\end{equation*}
The \(a_i'\) sum is \(\sum f_j^*\).
The new sum of column offsets is \(D_A\), and \(D_A+\sum f_j^*=H\).
The two margins in \eqref{eq:b4} are given by the same formulas using \(f^*,(b')^*\).
The counts are nonnegative.
Writing \(\bar h=|X|/q\), the maximum count on this side is at most
\begin{equation}
                 \bar h+1+c_0/q\le (1+o(1))\bar h+2                \label{eq:b5}
\end{equation}
since \(K_0=o(P)\) and \(lP\le |X|+1\).
Ordinary large counts satisfy \eqref{eq:b5} as well.
Throughout the small case the maximum counts are \(o(Q),o(P)\) on the respective sides.

\subsection{Choice of the transfer support}\label{sec:transfers}

Write \(b^*=(b^\prime)^*\) for the balanced offsets of the auxiliary problem.
The row offsets have sum \(D_B-c_0\) and are at least \(K_0\).
This changes neither physical margin.
In the bounded case \(l=O_t(1)\), \(K_0=o(P)\), so \(c_0=o(q)\).
Write \(b_j^*\in\{b,b+1\}\) with \(b=\lfloor D_A/q\rfloor\).
On the support of \(r\) put as many of the smaller values as possible.
If \(l\le2\), choose the transfer at distinct positive columns from the start.
This is possible since \(D_B/\max f_j\ge K_0p/(t^{0.9}Q)>2K_0+1\) eventually.
For larger \(l\), use the sparse support described in \secref{targets}.

Use an absolute constant \(c_*=\zeta=10^{-5}\).
On either side apply the positive-offset exclusion above whenever the nonnegative offset sum divided by the number of labels is below \(c_*\).
Use the adjusted data in the transfer case.
In particular if \(D_A/q<c_*\) then \(b=0\) and all forced labels get offset zero in \(b^*\), so the
positive adjusted offsets remain free to avoid the largest deficiencies.
The two unary charges in \secref{perm} are at most \(2\mathrm e\zeta+o(1)\) and \(2\mathrm e c_*+o(1)\).
This convention makes the choices valid on every later diagonal with a zero limiting offset ratio.

\subsection{Repairs when an unforced class has size two}\label{sec:repairs}

The orientation used here concerns the transfer only.
When the forced side is large, the coloring order in \secref{targets} is unchanged.
Suppose now that the forced side \(X\) is bounded.
Color it first.
On its \(o(q)\) forced labels choose independently sampled ordered cliques of the required sizes in
\(\overline{G_X}\), using \secref{perm} for the disjointness and weight tests.
Every forced size is at most \(l+b\), and \(|X|=(l+b)P+\gamma P+o(P)\) with \(0\le\gamma\le1\) after a subsequence.
Stationary deletion gives the required \(O_t(1/P)\) individual inclusion probabilities, with empty classes allowed.
The remaining sizes are two consecutive integers, and the number of remaining labels is \(P+o(P)\).
Apply \secref{exact} at fixed scales, using the actual unforced mean and \secref{rounding} for the small sizes.
If its integer limit is two and the perfect matching fails after greedy removals, an unforced exceptional class of size one or three permits the usual repair.
The all-two case needs a separate repair.

If all unforced sizes are two there are just two possibilities.
For \(l+b=2\) all adjusted offsets must equal \(b\), since we first use the smaller values at forced labels.
All transfers are single units since \(l\le2\).
Thus a forced singleton exists.
For \(l+b=1\), necessarily \(l=1,b=0\), and each forced class is either a singleton or empty.
If there is no forced singleton, move one adjusted offset of one from an ordinary label to a forced label,
changing an empty class and an ordinary two to two singletons.
This is permitted since \(D_A/q=(q-c_0)/q\to1\).
The singleton and matching argument of \secref{rounding} now applies to the still unassigned vertices.
In particular the exchange requires no vertex of a previously chosen nonempty forced class.

A forced singleton used for restoration can change its vertex as in \appref{tilings}.
Its change adds at most one maximum weight to a test in \eqref{eq:budget}.
In this case \eqref{eq:neighbor} follows directly from three times the largest intercolumn row sum.
In the offset exchange give one of the two resulting singletons its new forced label.
An arbitrary singleton at that one label costs at most one maximum weight.
When a formerly unforced label is given a different size its label is chosen in the final permutation.
Thus no step prescribes a large collection of individual vertices.
The other side has no forced short labels.
It uses Sections~\ref{sec:bounded}--\ref{sec:propagate}, including the ordinary parity option.
In particular if \(|Y|=2p\) and \(p<Q\), then \(k=-K_0<0\), so the offset at a singleton is still positive.

\subsection{The cut inequalities}\label{sec:cut}

We now work on the diagonal. All margins are nonnegative under these rules. The unit-capacity row-to-column flow criterion is
\begin{equation}
 M+d(I^c)+f(J^c)+ij-a'(I)-b'(J)\ge0,\qquad i=|I|,\quad j=|J|,      \label{eq:b6}
\end{equation}
where arguments of arrays denote sums.
This is \(H-e(I)-z(J)+ij\ge0\).
It follows by considering all cuts of the network with source capacities \(e_i\), unit arcs and sink capacities \(z_j\).
Integral augmentations along residual paths prove sufficiency.
Use the auxiliary data in the changed case.
Empty sets cause no difficulty. A violating cut must have \(i<\max z_j=o(Q)\) and \(j<\max e_i=o(P)\).

After the possible transfer we have \(M\ge-1\). Write \(\Psi=M+d(I^c)+f(J^c)\). Since each offset exceeds its mean by at most one,
\begin{equation*}
 a'(I)\le i+o(1)(ij+\Psi_++1),\qquad b'(J)\le j+o(1)(ij+\Psi_++1),
\end{equation*}
using \(f(J)\le j\,o(Q)\) and its transpose.
If \(i,j\ge2\) and \(ij\to\infty\), this excludes a violation.
For bounded \(i,j\) a violation requires bounded \(\Psi\), so both offset sums divided by their numbers of colors tend to zero.
The only possible violation by integrality is \(i=j=2,\Psi=-1\), with all four offsets one.
But all positive deficiencies then lie in \(I,J\), and a positive \(d_i\) forbids an offset one there by the exclusion rule.
If \(D_A=0\), the column offset sum is \(-1\) instead.
This excludes the violation.

Let \(i=1\), the other case being symmetric. A violation implies \(\Psi\le 1+o(j+1)\), so \(M+D_A=o(q)\) or is \(-1\).
Put \(\ell_0=j-b'(J)\ge0\).
At most \(\ell_0\) indices in \(J\) can be among the excluded largest \(\lfloor\zeta q\rfloor\) entries of \(f\).
Hence
\begin{equation*}
 f(J)\le \ell_0\,o(Q)+\frac{j f(J^c)}{\lfloor\zeta q\rfloor-j}.
\end{equation*}
It follows that \(a'(I)\le 1+o(1)(\ell_0+\Psi_++1)\).
The strict inequality \(\Psi+\ell_0<a'(I)\) forces \(\Psi+\ell_0\le0\), by integrality.
If \(\ell_0=0\), then \(f(J)=0\) since \(f(J^c)\le1\).
The offset sum \(M+D_B\le \Psi\).
For \(\Psi=0\) the row offset is nonpositive.
For \(\Psi=-1\) its sum is \(-1\), and the short row is the unique possible positive-deficiency row, in \(I\).
If \(\ell_0=1,\Psi=-1\), then \(D_B=o(Q)\) by the bound on \(f(J)\). A positive \(d_i\) in the one row forces a nonpositive offset there.
Otherwise \(D_A=0\), so the unique short column must hit a positive deficiency, necessarily in \(J\), using at least two units and contradicting \(j-b'(J)=1\).
These checks give \eqref{eq:b6}.

\section{Absorption and the matching exception}\label{sec:tilings}

\subsection{A clique tiling lemma with explicit tolerances}\label{sec:absorbers}

Both degree ranges require a tiling result for dense graphs of order close to \(hP\).
For the large-degree argument, only the conclusion for a fixed size of clique and fixed density gap matters.
For \secref{residual} we keep the tolerance explicit.
The constrained tiling in \secref{exact} uses the same absorbing blocks and a different distribution for deleting cliques.

\begin{lemma}\label{lem:dense}
Fix an integer \(r\ge3\) and put \(C=10^6r^6\).
Let \(2\le h\le r,\ 0<\beta\le 1/C,\ c=(\beta/C)^{10r^2}\), and \(P\ge c^{-200}\).
Suppose \(J\) has order \(v\) divisible by \(h\), \(|v-hP|\le c^{10}P\), at most \(P\) nonneighbors per vertex, and
\begin{equation}\label{eq:fd-dense}
|S|\ge(1-\beta)P\quad\Longrightarrow\quad e_J(S)\ge\beta P^2 .
\end{equation}
If \(h\ge3\), there is a \(K_h\)-factor.
For \(h=2\), either there is a perfect matching or the graph splits into two odd sets with no edge between them, each of size between \(v-P+1\) and \(P-1\).
\end{lemma}

Here nonneighbors include the vertex itself, and a \(K_h\)-factor is a partition into \(h\)-cliques.
In particular, for fixed \(h\ge2\), fixed \(\beta>0\) and order \(hP+o(P)\) divisible by \(h\), the conclusions hold for large \(P\) under the same nonneighbor and edge conditions.
Indeed, take \(r=\max(3,h)\) and decrease \(\beta\) to \(1/C\) if necessary, which preserves \eqref{eq:fd-dense}.

\begin{proof}
\emph{The case of pairs.}
Suppose \(h=2\) and a perfect matching fails.
Enlarge \(J\) on the same vertex set to an edge-maximal graph without a perfect matching.
Let \(U\) be the universal vertices, \(u=|U|\).
Each component outside \(U\) is a clique.
Otherwise take an induced path \(a,b,d\) there and a nonneighbor \(z\ne b\) of \(b\).
Adding \(ad\) or \(bz\) separately gives two perfect matchings using those edges.
In their alternating union the added edges must be on one cycle, since on different cycles one can avoid both.
Removing them leaves two even-length paths joining the two endpoint pairs across to one another.
Match \(b\) to the endpoint in \(\{a,d\}\) on the other path, and pair along the remaining paths.
This is again a contradiction.

There must be at least \(u+2\) odd components outside \(U\), by parity and the option of pairing one vertex of each odd component into \(U\).
Representatives are independent in \(J\), so \(u+2<(1-\beta)P\).
Each component has size at least \(v-P-u+1\).
For \(1\le u\le (1-\beta)P-2\) the concave quadratic
\begin{equation*}
(u+2)(v-P-u+1)-(v-u)
\end{equation*}
is positive at both endpoints, hence throughout.
At the first endpoint it is \(2v-3P+1\), and at the second the first product is at least \((1-\beta)P(\beta-c^{10})P\).
Thus \(u=0\), and there are exactly two components in the enlargement by the size bound.
The asserted cut exists in the original graph.

\emph{Absorbing blocks for \(h\ge3\).}

For any ordered \(h\)-tuple of distinct targets \(x_i\), choose disjointly and away from it an ordered \(h\)-clique \(w_1,\ldots,w_h\), then an ordered \((h-1)\)-clique \(D_i\) in \(N(x_i)\cap N(w_i)\) for each \(i\).
These \(h^2\) vertices tile alone by \(w_i D_i\), or together with the tuple by \(x_i D_i\) and the \(w\)-clique.
For the \(w\)'s and the first \(h-3\) choices of each \(D_i\) there are at least \(P/2\) choices at each step.
For the last edge of each \(D_i\) at least \(v-(h-1)P-2r^2\ge (1-\beta)P\) candidates remain and \eqref{eq:fd-dense} applies.
For a uniformly random ordered block of \(h^2\) distinct vertices, the \(h^2-2h\) single choices cost a factor at most \(4r\) each.
For each of the \(h\) oriented edges there are at least \(2\beta P^2\) choices.
Thus the probability of success is at least
\begin{equation*}
(4r)^{-(h^2-2h)}\left(\frac{2\beta}{(2r)^2}\right)^h
       =(4r)^{-h^2}(8\beta)^h\ge c.
\end{equation*}

Sample \(\lfloor c^4 P\rfloor\) independent blocks.
With probability greater than \(3/4\) every tuple has at least \(c^5P/4\) suitable blocks, by the bound in \secref{probability} and a union bound of at most \((2rP)^r\exp(-c^6P/32)\).
The expected number of intersecting pairs is at most \(r^4 c^8 P\), so we can also require fewer than \(c^5P/8\) such pairs.
Delete one block per intersection and discard blocks lacking the internal tiling.
The disjoint family covers at most \(r^2 c^4 P\) vertices and can absorb any leftover of size at most \(c^6P\) divisible by \(h\), disjoint from it, by assigning successive \(h\)-tuples distinct suitable blocks.

\emph{A distribution with equal inclusion probabilities.}

Write \(b_0=\beta/3,\ \xi=b_0/(1000r^2)\).
For integer \(R_0\), on \(hR_0\) vertices with at most \((1+\xi)R_0\) nonneighbors per vertex and independence number at most \((1-b_0)R_0\), where \(R_0\ge c^6P/(2r)\), there is a probability distribution on \(h\)-cliques giving each vertex inclusion probability \(1/R_0\).

Order vertices by decreasing arbitrary real weight.
Greedy clique selection takes its \(i\)-th vertex within rank \(1+(i-1)(1+\xi)R_0\).
In variant \(j\), \(1\le j<h\), after \(j-1\) greedy choices take an edge available inside the prefix of length \(\lfloor(j-b_0/2)R_0\rfloor\).
This is possible since at least \((1-b_0/2-(j-1)\xi)R_0-1>(1-b_0)R_0\) of that prefix remain available.
Resume greedy selection.
Give each variant probability \(p=b_0/(8h)\), using ordinary greedy otherwise.
In every nonfull prefix of size \(D=jR_0+w,\ 0\le j<h,\ 0\le w<R_0\), the expected count is at least \(D/R_0\).
Indeed, if \(w<1+j\xi R_0\) and \(j>0\), every choice gives at least \(j\) and variant \(j\) gives one extra, with \(p\ge1/R_0+j\xi\).
For \(j=0\) this range is empty except for \(D=0\).
Otherwise choices give at least \(j+1\), with the possible exception of variant \(j+1\) when it exists, losing at most one and only before its edge prefix.
There \(w/R_0<1-b_0/2\).
The full prefix is automatic.
Here \(1/R_0\le2rc^{194}\), and in the exceptional range the expected loss \(p\) is less than \(b_0/2\).
Summing the successive weight gaps gives a clique of weight at least the weight sum divided by \(R_0\).
The final term cancels even for negative weights since the two total masses are \(h\).
This yields one distribution valid for all vertices.
Indeed let \(z\) have every coordinate \(1/R_0\), and let \(u\) be its nearest point in the convex hull of clique incidence vectors.
For any point \(v\) of that hull, minimizing squared distance on the segment from \(u\) to \(v\) gives \((z-u)\cdot(v-u)\le0\).
If \(z\ne u\), the score vector \(z-u\) therefore gives every clique a strictly smaller score than \(z\), a contradiction.
This proves the distribution claim.

\emph{Deletion and absorption.}
To preserve the independence bound during deletion we track a fixed family of sets.
Starting with \(J\), for a given independent set inspect a maximum-degree vertex of the current induced graph, with fixed tie breaks, while at least \((1-\beta)P\) vertices remain.
If it belongs to the independent set, record it and delete its closed neighborhood.
Otherwise delete it alone.
A recording removes at least \(\beta P/r\) vertices by \eqref{eq:fd-dense}.
The recorded list of length at most \(2r^2/\beta\) determines the process.
Its union with the final remaining set contains the independent set.
This produces at most \((2rP)^{4r^2/\beta}\) containers of size at most \((1-\beta)P+2r^2/\beta\).

Remove the absorbing family.
The fractions occupied by original nonneighbor sets and by containers in the current graph are respectively at most \((1+\xi/2)/h\) and \((1-2b_0)/h\), by the size bounds.
While more than \(c^6P\) vertices remain, stop if either fraction bound with \(\xi,b_0\) in place of \(\xi/2,2b_0\) fails.
Otherwise remove an \(h\)-clique with the distribution just proved, using the current order divided by \(h\) for \(R_0\).
At each such step the independence bound follows since every remaining independent set is contained in an original container.
Each fraction is a martingale up to stopping since every vertex has the same deletion probability.
The increments are bounded by \(4r/(c^6P)\) over at most \(2rP\) steps.
A premature stop requires a change of at least \(\xi/(2r)\) in one of the fractions.
Freeze the fractions on stopping.
By \secref{probability} the probability of any premature failure is at most
\begin{equation*}
2(2rP)^{4r^2/\beta+2}
                  \exp\{-\xi^2 c^{12}P/(1000r^5)\}<1 .
\end{equation*}
For example \(\log(2rP)\le\sqrt P\) and \(P^{1/2}\ge c^{-100}\) suffice.
Hence a choice exists leaving at most \(c^6P\) vertices.
Their number is divisible by \(h\), so the reserved blocks absorb all of them.
\end{proof}

\subsection{Nonedge density and the exception for pairs}\label{sec:pairs}

Let \(G\) be any graph with degree bound \(P-1\) and local defect at least \(\rho\) at each vertex, and take \(J=\overline G\).
The closed nonneighbor bound is \(P\).
We justify the density condition of \secref{absorbers}.
Choose \(\beta=\rho/1000\).
In a subset of size \(m=\lceil(1-\beta)P\rceil\) spanning fewer than \(\beta P^2\) edges of \(J\), some vertex has at most \(3\beta P\) neighbors there in \(J\).
In \(G\) its neighborhood therefore spans at least \(\binom{m-1-\lfloor3\beta P\rfloor}{2}-\beta P^2\) edges, contradicting the defect bound for large \(P\).
Larger sets follow by restriction.

For \(h=2\) suppose the density hypothesis holds on the remaining vertices, with a fixed positive parameter, and let the even order after any greedy removals be \(N=2P+o(P)\).
If a perfect matching fails, Lemma~\ref{lem:dense} gives a partition into two odd sets \(E,F\)
with no edges across and each of size \((1+o(1))P\).
As the opposite side already consists of nonneighbors, each vertex misses only \(o(P)\) vertices on its own side.

If singletons were removed, restore one of them.
It has a neighbor in one of \(E,F\), say \(E\), by the nonneighbor bound applied to their union.
Match it there and take a replacement singleton from \(F\).
If triples were removed, restore one removed triangle, match two of its vertices together and the third to
a neighbor in \(E\), interchanging the names if necessary.
Take a replacement triangle in \(F\).
In either case the remaining two sets have even order and internal minimum degree greater than half their
order, so they have perfect matchings by the length-three augmentation argument in \secref{objects}.
This proves the required sizes in every case.

\subsection{Rounding the small class sizes}\label{sec:rounding}

These arguments apply when all classes have size at most three.
Use row-side notation and transpose if necessary.
Write \(J=\overline{G_X}\).
Every vertex has at most \(P\) closed nonneighbors.
By the neighborhood gap every set of size at least \((1-\beta)P\) spans at least \(\beta P^2\) edges of
\(J\) for \(\beta=\rho/2000\), by the count in \secref{pairs}.
Here \(\rho=s^2\) and the limit of \(|X|/q\) is in \([0,3]\) in the application to small classes.
Use the number of unassigned colors and remaining vertices after any preliminary classes.
We seek \(q\) classes, including empty ones.

If the limit is not an integer put \(b=\lceil |X|/q\rceil\), eventually constant.
For \(b=1\) use singletons and empty classes.
Otherwise add \(bq-|X|\) dummy vertices, independent of each other in \(J\) and complete to the original vertices.
Their count lies between \(\gamma P\) and \((1-\gamma)P\) for fixed \(\gamma>0\).
The closed nonneighbor bound persists and so does the density assertion for some smaller fixed \(\beta'>0\).
Indeed a set of at least \((1-\beta')P\) vertices either contains \((1-\beta)P\) originals or has at least
\((\beta-\beta')P\) dummies and \((\gamma-\beta')P\) originals.
Apply Lemma~\ref{lem:dense} for \(b\ge3\).
For \(b=2\) its matching argument works because the augmented graph is connected, excluding the only possible obstruction.
Removing dummies gives the balanced sizes.

For integer limit \(b=0\) use singletons and empty classes.
For \(b\ge1\) take \(|\,|X|-bq\,|=o(P)\) disjoint cliques of size \(b+1\) or \(b-1\) according to the sign of the difference.
They exist greedily.
For the largest size, after \(b-1\) greedy choices at least \(P-o(P)\) vertices are available for a final edge.
For the smaller size the greedy bound alone suffices. A zero-size clique means an empty class.
The remaining order is a multiple of \(b\) and is \(bP+o(P)\).
Use \secref{absorbers} for \(b\ge3\) or singletons for \(b=1\).

For \(b=2\) a failure of the perfect matching leaves two odd sets with no edge between them and internal minimum degrees \((1-o(1))P\), by \secref{pairs}.
With an exceptional singleton or triple present use the restoration argument there, changing at most one exceptional class.
With no exceptional class the order is \(2q\). A failure implies \(q<P\), since otherwise the minimum
degree is at least half the order and the length-three matching argument gives a perfect matching.
Take a singleton in one odd set and a triangle in the other, then perfect matchings in the remaining sets.
Indeed each set has internal minimum degree above half its order even after these removals, so an edge has
a common neighbor before the removals and the matching argument applies afterwards.
This is precisely the parity option of \secref{targets}.

\section{Bisection with no forbidden assignments}\label{sec:plain}

Here \(T\) is the common smaller parent size at a split, \(T_*\) a node size, \(\rho=s^2\) the local defect bound and \(L=L(s)\).

For a side of mean class size \(\bar h\) the sorted divisions in \secref{capacities} give every node of \(T\) colors total capacity
\begin{equation}
                     \bar h(T+O(1)),                               \label{eq:d10}
\end{equation}
Indeed the largest root count is at most \(2\bar h\) by \eqref{eq:b5} or the balanced rule. A child
receives half the parent capacity with error at most \(2\bar h\), by telescoping successive differences
and allowing an odd leftover.
The discrepancy from \(\bar h\) times its size is therefore at most half the parent discrepancy plus \(3\bar h\).
Iterate from the root.
At each level bisect the palettes as equally as possible, stopping the whole procedure when the smallest has fewer than \(2L\) colors.
Parent sizes at a splitting level are \(T\) or \(T+1\).
Final sizes are in \([L,2L]\).
By \eqref{eq:d10} each child requires a proportion \(1/2+O(1/T)\) of the parent population.

\subsection{Simultaneous estimates for one split}\label{sec:simplebisect}

All vertices of the current side have already been assigned to parent palettes of the exact total capacities.
Split each parent's vertices into blocks of sizes between \(T^{1/5}/2\) and \(2T^{1/5}\).
In each block select a uniform subset for the left child and send the rest right, independently between blocks.
Use the required fraction of the block size rounded up or down, choosing the roundings deterministically so the child total is exact.
Each marginal differs from \(1/2\) by \(O(T^{-1/5})\).

The following conclusions can be imposed simultaneously for sufficiently large \(T\).

\begin{itemize}

\item For a finite family of nonnegative linear forms in the left indicators with coefficients at most
one, row sums and column sums of the coefficient matrix at most \(T^{20}\), each form of total coefficient
sum \(s_{\rm lin}\) has value
\begin{equation}
                  s_{\rm lin}/2\ \pm\ C(T^{-1/10}s_{\rm lin}+T^{1/2}).                \label{eq:d11}
\end{equation}
The same then holds for the right indicators. Variables in different parents can occur in one form.
\item Within each parent assume the induced maximum degree of the graph being colored is at most \(3T\).
For each vertex belonging to that parent, let \(E\) count the edges among its neighbors there.
The number among those neighbors sent to either child is at most \(E/4+CT^{2-1/10}\).
\end{itemize}

Here and below constants in the bisection estimates can be absolute after increasing the lower bound on \(L\).
We give details of simultaneity because the number of forms can be very large compared with the palette size.

In a form treat coefficients in \((2^{-r-1},2^{-r}]\) as one level, \(r\ge0\).
For \(N>0\) such coefficients rescale by \(2^r\).
For the sum of the rescaled indicators the sum of squared block change bounds is at most \(2T^{1/5}N\), using the number of involved vertices per block.
The exponential bounded-difference estimate at deviation
\begin{equation*}
                  T^{-1/10}N+T^{1/2}2^{r/2}
\end{equation*}
bounds the failure probability by \(2\exp(-c[T^{-2/5}N+T^{1/5}2^{r/2}])\).
This estimate follows by revealing independent blocks and iterating the centered-increment exponential bound in \secref{simult}.
For the edge count the expectation is at most \(E(1/4+O(T^{-1/5}))\), since the two endpoints in one block
have nonpositive covariance. A block with \(m'\) involved neighbors changes the count by at most \(3Tm'\),
so the sum of squared changes is \(O(T^{3+1/5})\).
The failure probability for a large enough constant in the asserted estimate is at most \(2\exp(-cT^{3/5})\).

Use the square root of these upper bounds as event weights, with adjacency by shared block.
At each block at most \(O(T^{21}2^r)\) linear tests of level \(r\) occur by the column bound.
The edge tests there number \(O(T^2)\) by the parent degrees.
Thus the sum of weights at any block is at most \(\exp(-c'T^{1/5})\). A linear test touches at most \(N\) blocks, an edge test at most \(3T\).
Since \(\log(1-z)\ge-2z\) for \(0\le z\le1/2\), the avoidance principle applies, even for arbitrarily large \(N\).
Summing the rescaled tolerances over \(r\), including the marginal errors, proves \eqref{eq:d11}.

\subsection{Tests and their propagation}\label{sec:plaindeg}

We detail all the tests, writing \(X\) for the side currently split unless a test explicitly concerns the other coloring.
For a count in a palette of size \(T'\in\{T,T+1\}\) satisfying \eqref{eq:d11}, division by the child size gives the recurrence for the normalized count
\begin{equation}
 z_{\rm child}\le(1+O(T^{-1/10}))z_{\rm parent}+O(T^{-1/2}).         \label{eq:d12}
\end{equation}
The product of these factors down to size \(T_*\ge L\) is \(1+O(T_*^{-1/10})\), and the sum of propagated errors is \(O(T_*^{-1/2})\), by geometric summation.
For edge counts divided by the square of palette size the additive error is \(O(T^{-1/10})\).

\emph{Degrees and neighborhoods.} Include the indicators of the neighbors of each vertex in its parent as one form, and use the edge tests.
From the local gap and \(q/P\to1\), at every palette \(C\) of size \(T_*\) the maximum degree inside it is at most \((1+o(1)+O(T_*^{-1/10}))T_*\).
This justifies the bound \(3T\) by induction, with the small difference of parent sizes absorbed.
Twice the neighborhood edge count divided by \(T_*^2\) is at most \(1-\rho/2+o(1)+O(T_*^{-1/10})\).

\emph{External edges.} If \(\mathcal W\) is nonzero divide it by its largest row sum to get a symmetric nonnegative matrix \(U\) of row sums at most one.
For a vertex \(x\) and each color \(j\) in its current palette \(\mathcal P(x)\), track
\begin{equation}
 Z_{xj}=\sum_{v\sim x}\frac{\sum_{k\in \mathcal P(v)} U_{jk}}{|\mathcal P(v)|}.        \label{eq:d13}
\end{equation}
The neighbors here are in the full graph of objects.
Initially \(Z_{xj}\le(P-1)/q\).
In the expression for the next value, each neighbor's contribution is the average over its left or its right child.
Apply \eqref{eq:d11} separately to the two nonnegative forms, rescaling the child averages by \(T/4\).
Both have coefficients at most one.
Their unscaled total before this split is \(O(Z_{xj})\).
Their half-sum differs from \(Z_{xj}\) by \(O(Z_{xj}/T)\), since child sizes differ by at most one.
Thus every retained test has
\begin{equation*}
 Z'_{xj}\le(1+O(T^{-1/10}))Z_{xj}+O(T^{-1/2}),
\end{equation*}
so all values stay bounded by three.
To justify the column-sum condition, at \(v\) the sum of the parent averages over \(x\sim v,\ j\in
\mathcal P(x)\) is at most \(2\sum_{k\in \mathcal P(v)}Z_{vk}\) by symmetry and comparable sizes.
The child averages cost at most four times as much.
Even after rescaling this is \(O(T^2)\).
The evaluation of the tests on actual colors is in \secref{linear}.

For the board weight test write \(H(x)\) for the marks at \(x\).

For each \(i\) track
\begin{equation*}
 Z_i=\sum_{x:\ i\in H(x)}\frac{\sum_{j\in \mathcal P(x)}w_j}{|\mathcal P(x)|}
\end{equation*}
across all palettes together.
Use the initial bound in \secref{linear}.
As in \eqref{eq:d13}, test the left and right averages separately, this time dividing coefficients by
\begin{equation*}
        u_T=\max\{T^{-4},\ \min(\max_j w_j,8/(\theta T))\}.
\end{equation*}
This bounds the child averages. Provided \(Z_i\le1\) the divided row sums are \(O(T^4)\) and the column sums are at most \(4/\theta\). Hence
\begin{equation*}
 Z_i'\le (1+O(T^{-1/10}))Z_i+O(\sqrt T\,u_T).
\end{equation*}

\section{Exact splits in the presence of a forbidden board}\label{sec:board}

Here \(p\) is the number of row labels, \(m_Y=|Y|\), and \(\bar h=m_Y/p\).
The symbol \(g_i\) denotes the fractional target after the averaging in \secref{capacities}.
Let \(\xi_{\rm cap}=\max_i|g_i/\bar h-1|=O(1/L)+o(1)\).
We use \(b=1/100\), \(\chi=L^{-0.005}/10\), and a bound \(\epsilon_0\le L^{-800}\) on the root forbidden fractions.
Constants in this appendix are uniform for leaf means comparable to \(\bar h\).

\subsection{Choosing and pruning the color tree}\label{sec:prune}

Bisect the colors down to sizes in \([L,2L]\) as in \appref{plain}.
At a node of size \(T\) sort by capacity and choose one of each consecutive pair for each child
independently and uniformly, with an odd leftover going to the larger child.
Child capacity fractions are \(1/2+O(1/T)\) by telescoping the consecutive differences.
For a fixed vertex the forbidden fraction changes by at most \(T^{-1/8}\) in both children except with
probability \(\exp(-\Omega(T^{3/4}))\), by bounded differences.
Thus at every node one can choose the division so that for all but a fraction \(\exp(-\Omega(T^{3/4}))\) of \emph{all} vertices both changes have this bound.
Choose the tree successively using this average estimate.
Along any fixed path, summing the exceptions and the changes geometrically shows that at a node of size
\(T_*\) all but at most \(T_*^{-2000}|Y|\) vertices have forbidden fraction at most
\(\epsilon_0+O(T_*^{-1/8})\).
Increasing \(L\) absorbs the constants.

Put \(b=1/100\).
For each vertex individually discard terminal palettes where its forbidden fraction exceeds the cutoff \(\chi\) of \secref{capacities}.
Work upwards.
At an internal node of size \(T_*\) discard the node if its surviving fraction of colors there is less than \(T_*^{-b}\).
Denote the resulting fraction, considering just that subtree, by \(f_y(C)\). A discarded node has fraction zero.
At a node of size \(T_*\) the lost fraction is at most the original forbidden fraction times
\begin{equation*}
          \chi^{-1}\prod_{s}(1-s^{-b})^{-1}\le 2/\chi ,
\end{equation*}
where the factors used can be bounded by the largest product on a descending path through the internal sizes \(s\) down to \(L\).
Indeed discarding a parent raises its lost fraction from more than \(1-T_*^{-b}\) to one.
The bound follows by induction and geometric summation with \(L\) large enough.
Consequently the root survives for every vertex with \(1-f\le2\epsilon_0/\chi\).
This term can persist for arbitrarily large order at fixed \(L\).
Define \(E_C\) at size \(T_*\) by
\begin{equation*}
                     f_y(C)<1-2\epsilon_0/\chi-T_*^{-b}.
\end{equation*}
Then \(|E_C|\le T_*^{-2000}|Y|\), since the path estimate bounds the forbidden fraction by \(\epsilon_0+O(T_*^{-1/8})\) outside that many exceptions.
This version works without any rate assumption on \(\epsilon_0\).

\subsection{Matrix correction at the root and in each child}\label{sec:matrix}

For a fixed vertex, view the surviving leaves as a subset of colors.
Once a node survives, its fraction is the average of its two children's fractions weighted by their sizes.
To obtain balanced expected totals we use a correction at the root, with no loss growing in the depth.

For each color \(i\), the fraction of vertices for which that color belongs to a discarded node is at most
the sum of \(T_*^{-2000}\) along its path, since every discarded node belongs to the exceptional test just
proved.
The same reasoning gives a bound \(O(T_*^{-2000})\) for loss \emph{above or at} a specified node of size \(T_*\).
Hence the total weighted mass directed into that node under the vertex distributions uniform on surviving
colors might appear to differ from its capacity by a fixed small fraction.
We correct this before splitting.
The following explicit construction replaces the uniform distributions and keeps all bisection estimates valid.

Put \(a_i^*=p g_i/m_Y=1\pm\xi_{\rm cap}\).
Let \(I_y\) denote the colors in surviving terminal palettes, and \(\widehat F_y=\sum_{i\in I_y}a_i^*/p=1-O(\epsilon_0/\chi)\).
Start with probabilities \(a_i^*/(p\widehat F_y)\) on \(I_y\).
By the path estimate for each color and the normalization bound, the color sums differ from \(g_i\) by at most \(O(L^{-2000}+\epsilon_0/\chi)m_Y/p\).
Move mass from surplus colors to deficient ones in any transportation plan.
For each transfer from \(i\) to \(j\) distribute it equally among the at least \(m_Y/2\) vertices with both colors surviving.
Total change per entry is \(O(L^{-2000}+\epsilon_0/\chi)/p\).
Thus the resulting probabilities \(p_{yi}\) are positive on the support, zero off it, and have exact color sums.
Define
\begin{equation*}
        F_y(C)=\frac{p}{|C|}\sum_{i\in C}p_{yi}.
\end{equation*}
Only use this function for vertices admitted to \(C\).
At the root it is one, elsewhere it is between \(\tfrac12 |C|^{-b}\) and \(1+\upsilon\), with \(\upsilon=O(\xi_{\rm cap}+L^{-2000}+\epsilon_0/\chi)\).
In particular at an admitted terminal palette it is \(1\pm\upsilon\).
For a parent \(C\) of size \(T\) the ideal left probability is
\begin{equation}
         p_y^0=|C_{\rm left}| F_y(C_{\rm left})/(T F_y(C)).       \label{eq:e10}
\end{equation}
If a child is not admitted, its probability and its contribution to every child test are zero.
We divide by a value of \(F_y\) only on admitted nodes.
Inverse factors \(1/F_y(C)\) will compensate for bias in the upper estimates.
To enforce exact totals without accumulating a fixed error over the depth of the tree we correct a matrix of probabilities at every split.

At the start of each split there is a nonnegative matrix on its assigned vertices and colors with row sums
one and column sums \(g_i\), supported on the surviving colors of these vertices in the node.
Initially it is the matrix just constructed.
Use the left mass in this matrix as the actual desired probability.
In a child first restrict each received row to that child and renormalize.
For each color, require its received sum to be within \(O(T^{-1/20})\bar h\) of its target.
Before block rounding, the probability of receiving a row cancels its renormalization factor, so the expected sum is exactly \(g_i\).
Rounding in \secref{flips} preserves zero probabilities and changes each positive probability by a relative \(O(T^{-1/10+b})\), since it was at least a constant times \(T^{-b}\).
Thus the bias is \(O(T^{-1/10+b})\bar h\).
Each normalized entry is \(O(T^{-1+b})\).
Apply the linear test there after scaling by \(T^{1-b}/(C\bar h)\) for a large absolute \(C\).
Undoing the scaling gives an additive error \(O(T^{-1/2+b})\bar h\) and a relative error \(O(T^{-1/20})\), as required.

The transfer construction works within the child as well.
Track the following two kinds of fixed subsets by inverse-weight linear tests divided by \(\bar h\).

\begin{itemize}

\item For every descendant \(D\) (including the current node), track membership of \(E_D\).
\item For every color below the current node track the vertices with that color excluded from \(I_y\).
\end{itemize}

Only tests on the selected path of a color or node need to be retained.
As shown below, at size \(T_*\) their unweighted fractions among the assigned vertices are
\(O(T_*^{-1/3}+T_*^{-2000})\) for \(E_C\) with \(C\) that node or its immediate child, and
\(O(L^{-2000}+T_*^{-1/3})\) for an excluded color.
Thus each pair of colors has at least half the vertices in common support and all but a small fraction of
rows at the parent have both probabilities between \(1/4\) and \(3/4\).
For the latter use \(E_D\) for the two children and the bounds on matrix entries below.

Correct the color totals by equal transfers over common support.
The change per entry is \(O(T^{-1/20})/T\), a relative change \(O(T^{-1/20})\) at every positive entry.
These corrections accumulate to \(1+O(T_*^{-1/20})\) in relative ratios at size \(T_*\) because
restricting and renormalizing leaves ratios within the row unchanged.
Equivalently the matrix row at \(C\) differs by these relative factors from the restriction and renormalization of the original \(p_{yi}\).
Its positive entries are at least \(1/(3T)\) and at most \(O(T^{-1+b})\).
Hence the actual child probability above is within a factor \(1+O(T^{-1/20})\) of \(p_y^0\), with zeros preserved.
These assertions hold initially and the estimates give their inductive justification.
No fixed root error is accumulated.

\subsection{Simultaneous split estimates}\label{sec:flips}

Here are details justifying the induction, including the quadratic tests needed later.
At a level all sizes are \(T\) or \(T+1\).
Use independent blocks within each parent of sizes between \(T^{1/5}/2\) and \(2T^{1/5}\), spreading the
rows with both probabilities in \([1/4,3/4]\) so that at least half each block consists of such rows.
Independently sample the prescribed bits within each block.
To attain the left total rounded up or down from the block expectation, flip uniformly chosen bits of the
required sign among the flexible rows, using deterministic roundings with the exact parent total.
If insufficient such bits are available, resample the whole block by any deterministic feasible assignment with that total respecting deterministic bits.
Such an assignment exists because the target lies between the numbers forced and allowed.

The failure probability for having a linear supply of flexible bits of each sign, or for a deviation exceeding that supply, is \(\exp(-\Omega(T^{1/5}))\).
By the expected absolute deviation bound every marginal changes by \(O(T^{-1/10})\).
So does any two-bit probability compared to the independent product.
The smallest nonzero probability of either child is \(\Omega(T^{-b})\).
Consequently for one or two \emph{distinct} vertices the desired joint probabilities using \(p_y^0\) are
upper bounded after rounding by a factor \(1+O(T^{-1/20})\) times the ideal product, and likewise below.
Impossible choices remain impossible.
For downward estimates the lower comparison is used only on nonzero products.

We state the concentration estimate used at one level.
For each real function of the independent blocks let \(c_j\) bound the change on varying block \(j\).
Suppose \(\max c_j\le C T^{1/5+2b}\), and the sums of \(c_j\) over tests at one block and over blocks at
one test are at most \(T^{\Lambda}\) for any fixed sufficiently large \(\Lambda\).
Then all tests can be kept within
\begin{equation}
            O\big(T^{-1/10}\textstyle\sum_j c_j+T^{1/2}\big)      \label{eq:e11}
\end{equation}
of expectation simultaneously.
To prove this put \(B=C T^{1/5+2b}\), grouping positive changes into \((B2^{-r-1},B2^{-r}]\).
For a test reveal the involved blocks by increasing \(r\).
If \(N_r\) is the number in a level and \(M_r=\sum_{l\le r} N_l\), the increment of the conditional
expectation over that level has conditional bounded-difference tail with squared denominator at most \(B^2
2^{-2r}N_r\).
This follows by exposing the level one block at a time.
For nonempty levels use tolerance
\begin{equation*}
        T^{-1/10} B2^{-r}\sqrt{N_r M_r}+T^{1/2}2^{-r/2}.
\end{equation*}
Its failure probability is at most \(2\exp[-c(T^{-1/5} M_r+ T^{1/5-2b}2^{r/2})]\), by using the square and the cross term.
It depends on at most \(M_r\) blocks.
At one block the number of such tests of level \(r\) involving it, including earlier exposures, is at most \(2^{r+1}T^{\Lambda}/B\).
Taking square roots of the probability bounds as weights proves simultaneous avoidance by \secref{avoid}.
The sum of the first tolerances has the claimed size because \(\sum 2^{-r}M_r=2\sum 2^{-r} N_r\) and Cauchy--Schwarz applies.
This proves \eqref{eq:e11} without assuming comparable scales.

For the uses below a parent contribution of one vertex is divided by \(F_y(\mathcal P(y))\), where \(\mathcal P(y)\) is its current palette.
For two vertices divide by both factors.
Use change bounds given by the sums of the absolute possible contributions involving a block.
For ordinary nonnegative linear and quadratic sums with parent total \(S\) and unchanged underlying
coefficients, this costs \(O(T^{2b} S)\) in total by the denominator bounds.
The child tests with averages below have the same property since a child average of a nonnegative array is at most three times the parent average.
Thus the error for upper propagation is \(O(T^{-1/20} S+T^{1/2})\), including the probability error.
The same bounds apply to the matrix column tests by scaling as in \secref{matrix}.
In those tests the sum of change bounds is at most \(O(T^b)\) times the scaled expectation, using the smallest nonzero probability.
For edge counts with a fixed center in its parent divide by \(T\) first, so the additive error before division is \(O(T^{3/2})\).

In particular the sum for a fixed subset with factors \(1/(\bar h F_y(C))\), divided by palette size, propagates as
\begin{equation}
         z_{\rm child}\le (1+O(T^{-1/20}))z_{\rm parent}
                                      +O(T^{-1/2}).              \label{eq:e12}
\end{equation}
The product down to \(T_*\) is \(1+O(T_*^{-1/20})\), the total additive error \(O(T_*^{-1/2})\).
Applying this to the two families in \secref{matrix} proves the claimed small fractions, using the
original global bounds for the named sets and \(|Y_C|\asymp \bar h T_*\) for a current palette.
For a column of the forbidden board, multiply the subset coefficients by \(L^{600}\) as in \secref{capacities}.
This is admissible since \(\bar h\ge L^{9900}\).
Dividing back gives terminal fraction \(O(L^{-800}+L^{-600-1/2})\).
At any time \(O(T)\) descendant sets, colors and matrix tests involve a vertex.
The per-vertex bounds are \(O(1/\bar h)\) for scaled matrix entries and \(O(T^b/\bar h)\) for ordinary subsets.
For a board column the bound becomes \(O(L^{600}T^b/\bar h)=O(T^b)\).
Thus a block changes any of these tests by \(O(T^{1/5+b})\), and the sums of change bounds are polynomial in \(T\).

\subsection{Degree, interaction and input estimates}\label{sec:boarddeg}

Track degrees and neighborhood edges for every vertex within its current palette, as in \appref{plain},
with inverse factors on counted neighbors (not the center).
By \eqref{eq:e12} and the version normalized by \(T_*^2\) for edges, at the leaves the degree divided by
\(T_*\) is at most \(1+O(L^{-1/20})+\upsilon+o(1)\) up to an absolute constant on the error.
Twice the edge count divided by \(T_*^2\) is bounded away from one by the initial gap minus \(O(L^{-1/20}+\upsilon)+o(1)\).
In particular the degree is at most \(3T\) in every parent, by induction.
Each neighbor contribution changes by \(O(T^{2b})\) after the edge scaling, and there are \(O(T)\) centers per vertex.

For the extra mixed tests we use the nonnegative arrays \(\mathcal U\) and \(\mathcal R\) from \secref{private}.

As in \secref{plaindeg} track for every \(y\) and \(i\in \mathcal P(y)\)
\begin{equation*}
 Z_{yi}=\sum_{z\sim y}\frac{\avg_{l\in \mathcal P(z)}\mathcal U_{il}}{F_z(\mathcal P(z))}.
\end{equation*}
Their initial bounds are \(1+o(1)\).
Averaging over the two child choices cancels the inverse factors on surviving children.
The resulting upper bound is the parent average up to the relative errors above, since omitted children would contribute nonnegative terms.
Apply the concentration test to the sum multiplied by \(T/4\).
The block changes are admissible since \(\mathcal U\) has row sums at most one.
At a vertex \(z\), summing the parent averages over \(y\sim z,\ i\in \mathcal P(y)\) costs \(O(\sum_{l\in
\mathcal P(z)}Z_{zl})\) by symmetry and comparable palette sizes.
Thus column charges are polynomial, and the recurrence with additive \(O(T^{-1/2})\) keeps all \(Z_{yi}\le3\).

Each row of each array sums to at most one.
Moreover, \(\sum_{u\in C_i} \mathcal R_{u,l}\le P \mathcal U_{il}\).
For each input \(u\in C_i\) let \(C\) be the current palette containing color \(i\).
Track
\begin{equation*}
  H_u=\frac1P\sum_{y:\mathcal P(y)=C}\sum_{z\sim y}
    \frac{\avg_{l\in \mathcal P(z)} \mathcal R_{u,l}}
         {F_y(C)F_z(\mathcal P(z))}.
\end{equation*}
Initially \(H_u=O(p)\).
At the next step \(y\) must follow \(i\), and \(z\) contributes its new average.
The endpoints are distinct, so the two-bit bound gives an expectation at most \(H_u\) times the child size fraction times \(1+O(T^{-1/20})\).

For this quadratic test the contribution before inverse factors incident with a single \(y\) in the first
role is \(O(1)\), since each palette of \(z\)'s contains \(O(PT)\) vertices and the sum of the averages
over palettes is \(O(1/T)\).
The contribution at a single \(z\) in the second role is \(O(1)\) by the parent population bound and the average bound \(O(1/T)\).
Across tests at \(y\) in the first role the sum is \(O(\sum_{i\in \mathcal P(y)} Z_{yi})\) before inverse
factors by \(\sum_{u\in C_i} \mathcal R_{u,l}\le P \mathcal U_{il}\).
At \(z\) in the second role use the same inequality and the symmetric column bound for the preceding \(Z\) tests.
Thus the block changes satisfy \eqref{eq:e11}, including the per-block polynomial bound.
Recurrence \eqref{eq:e12} for \(H_u/|C|\) keeps it bounded.

\section{Sparse placement with weighted constraints}\label{sec:sparse}

For \secref{place}, let \(u\in Z\) range over source vertices and \(v\) over the \(m\) allowed target vertices.
For a test indexed by \(\ell\), write \(b_\ell(u,v)\) for its coefficient.
The tests here are nonnegative functions of a single input and its image, summed over inputs.
Equation \eqref{eq:f3} is the set of bounds on these coefficients, using \(m\) target vertices.

\begin{equation}
 \max b_\ell(u,v)=o(1),\qquad
 \max_\ell\sum_{u,v} b_\ell(u,v)/m=o(1),\qquad
 \max_u\sum_{\ell,v} b_\ell(u,v)/m=O(1).                              \label{eq:f3}
\end{equation}

In this argument an error denoted by \(o(1)\) may also tend to zero on the diagonal of \secref{place}.
Test-specific tolerances are allowed when the resulting sums of incident weights go to zero.

\subsection{Certificates for the tests}\label{sec:certs}

Split the construction into two partial placements.
For a fixed small tolerance \(\epsilon'>0\) require at most \(\epsilon'\) per test in each placement.
Put coefficients in levels \((2^{-j-1},2^{-j}]\), \(j\ge0\).
Let \(B_{\ell j}\) be their sum divided by \(m\).
At a given level rule out any
\begin{equation*}
 h_{\ell j}=\left\lceil 2^j\big(C B_{\ell j}+
                    \epsilon'/(4(j+1)^2)\big)\right\rceil
\end{equation*}
distinct inputs taking specified values of that level in test \(\ell\).
Here \(h=h_{\ell j}\) on the level under consideration and \(C\) is a sufficiently large fixed constant.
Avoidance implies the required bound by \eqref{eq:f3}.
For every fixed \(K_1\ge1\), choosing \(C>100\mathrm e(K_1+1)\), the sum of weights \((K_1/m)^h\) of these
forbidden prescriptions involving a given input is \(o(1)\).
To see this, pin the claim at that input and use the counting argument of Lemma~\ref{lem:certificate}.
The remaining sum is at most
\begin{equation*}
 \frac{(K_1\,2^{j+1}B_{\ell j})^{h-1}}{(h-1)!}\le 4^{1-h}
\end{equation*}
eventually, since the minimum occupied \(j\) tends to infinity and \(h\ge 2^j\epsilon'/(4(j+1)^2)\).
The total pinned charge at level \(j\) is \(O(K_1\,2^j)\) by the third estimate of \eqref{eq:f3}.
Summing proves the assertion.
No factor for the number of target vertices is required.
The constant \(K_1\) below depends only on the positive margin established in \secref{tickets}.
For the fixed-image neighborhood tests of \secref{place}, the per-input total in \eqref{eq:f3} restricted to those tests is at most one.
For all other tests the hypotheses there give a uniform constant.
Hence we can use the two separate tolerances of \secref{place} by summing the resulting charges.

\subsection{A positive margin from common neighbors}\label{sec:tickets}

For the application in \secref{place} take \(T\) to be the sampled input set and \(G=A[Z]\). Use the completed target \(F^+\) with cap \(Q'\) and \(d=m/Q'\).

Give every member of \(T\) an independent uniform proposal in \(F^+\).
We will prohibit collisions.
Also discard, for the preliminary placement, each proposed vertex having a conflict with any other
proposed vertex, meaning an edge of \(G[T]\) with adjacent images.
Write \(\phi\) for the proposal map.
For a high-degree \(x\) put \(U=N(x)\cap T\).
At each unordered pair \(uv\) in \(U\) whose proposals are distinct and nonadjacent, take one ticket for each common neighbor \(z\) of their proposals.
Give the ticket mass \(1/Q'\).
Take the maximum total mass of a fractional selection of tickets with mass at each input at most one and mass at each center \(z\) at most \(1/Q'\).
Fractions between zero and one are allowed.

Its expectation is at least \(c_1\mu^2 d\).
Indeed the lower bound for the unconstrained expectation per pair follows from the mean defect calculation in \secref{place}.
At a center with \(k\) proposing neighbors, discard all tickets if \(k\ge3\).
This costs in expectation \(O(m\mu^3/Q')=O(\mu^3d)\) in total by the third falling factorial.
At an input \(u\), for \(v\in U\setminus\{u\}\) write \(w_v=|N_{F^+}(\phi(u))\cap N_{F^+}(\phi(v))|/Q'\) temporarily for proposal overlap.
Conditional on the proposal of \(u\), these weights are independent for different \(v\), at most one, of means at most \(Q'/m\).
For \(s=\sum_v w_v>1\), \(s-1\le s^2-\sum_v w_v^2\).
Thus the expected cost of trimming the input capacities, summed over \(U\), is \(O(\mu^3d)\).
This proves the lower bound.
Changing one proposal changes the maximum by at most one, since its tickets can be dropped.
Except with probability \(\exp(-\Omega_{\mu,\omega}(d))\), the maximum is at least \(b=c_1\mu^2 d/2\).

We detail the loss from conflicts because mere concentration of a count with a distance-two dependency set is insufficient in some degree ratios.
Suppose a feasible selection loses at least \(b/2\) to conflicts.
For each affected pair orient it so that its first member \(u\) conflicts with one specified \(z'\in T\) outside the pair.
Such a witness exists since its proposals cannot conflict.
Some division of the inputs into two sets leaves mass at least \(b/16\) with both pair members on the
first side and their witness on the second, by independent fair bits.
For \(k=\lfloor b/100\rfloor\), the sum of products of the selected pair masses over ordered lists of \(k\) disjoint such pairs is at least \((b/32)^k\).
Each previous pair removes at most two units by the input capacities.

Consequently the indicator of this loss event is bounded above by the following nonnegative sum.
Take all ordered lists of \(k\) disjoint oriented pairs in \(U\) and choices of witnesses \(z'\) adjacent
to the corresponding first members in \(G[T]\), outside \emph{all} the pair members, allowing repeated
witnesses.
Sum the products of the \(k\) overlap weights times the conflict indicators, divided by \((b/32)^k\).
Each summand uses at most \(3k\) independent variables.
Condition first on all witness proposals.
For each pair the expectation of the indicated product for that pair is at most \((Q'/m)^2\), first averaging its second member and then its first.
There are at most \((2\mu d)^{3k}\) choices.
Thus the expected sum is at most \((c_2\mu)^k\).
Fix \(\mu\) small enough.
Both root failures now have exponentially small upper bounds expressed by nonnegative functions of at most
\(O(d)\) proposals per summand. A loss event may be defined using the maximum loss among feasible
selections.
The argument already covers it.

These root conclusions can be imposed together with the tests of \secref{certs} and absence of collisions.
Here is the precise conditional argument.
Give every collision of two inputs weight \(4/m\), each forbidden prescription weight \((K_1/m)^h\) with
\(K_1\ge4\), and each root failure weight \(\exp(-c_3d)\) for a sufficiently small fixed \(c_3>0\). A
proposal is in at most \(O(d^2)\) root supports, since each lies within distance two of its root.
Its total incident weight is \(o(1)\) by \eqref{eq:f3}, \secref{certs} and \(|T|=o(m)\).

Induct on the number of other events avoided, bounding the conditional probability of each event by its weight.
For any nonnegative function on \(r\) inputs, conditioning on avoidance of events disjoint from these inputs leaves the expectation unchanged.
The remaining avoidance costs at most \(\exp(o(1)r)\) by the inductive bounds, multiplying successive complements as in \secref{avoid}.
If no remaining event needs to be avoided, independence suffices directly.
Apply this to each summand separately, so the exponential root estimates cost \(\exp(o(d))\), even though their full support can have order \(d^2\).
This proves the induction and simultaneous avoidance.

Keep the unconflicted proposals.
The surviving weight at least \(b/2\) needs at least \(b Q'/2\) centers.
Thus one can take \(g_0=c_1\mu^2/4>0\) as asserted.
For every vertex not yet placed and every legal extension, the number of target vertices excluded by
images of already placed neighbors is at most \(d_G(x)Q'-g_0m\) at high-degree vertices, by repeated
counting, and at most \(0.9d Q'\) at other vertices.
After also excluding used vertices there are at least \(2\gamma m\) choices for some fixed \(\gamma>0\).

\subsection{Completing the placement while preserving the tests}\label{sec:extension}

Keep the first placement fixed and impose the certificates of \secref{certs} afresh on the remaining inputs, with \(K_1\ge\max(4,1/\gamma)\).
Let \(N(I)\) count valid extensions on a subset \(I\) of such inputs.
For \(x\in I\) we have \(N(I)\ge\gamma m N(I-\{x\})\).
Indeed, assuming the assertion for all smaller sets, start with \(2\gamma m N(I-\{x\})\) choices. A failed
certificate of size \(h\) including \(x\) accounts for at most \(N(I-\{x\})(\gamma m)^{1-h}\), by
forgetting all specified inputs and iterating the induction.
The total loss is \(o(m)N(I-\{x\})\) by \secref{certs}.
This proves the extension claim.
Combining two placements costs at most twice the prescribed tolerance.

\section{Elementary tools used in the proof}\label{sec:classical}

We give the probability estimates and three classical arguments used in the proof.
The parameters in this appendix are local.

\subsection{Probability estimates}\label{sec:probability}

For \(X\ge0\), taking expectations in \(X\ge z\mathbf1_{\{X\ge z\}}\) gives Markov's bound for \(z>0\).
Applied to a squared deviation it gives Chebyshev's bound.
If the increments \(X_j\) of a martingale satisfy \(|X_j|\le d_j\) for deterministic \(d_j\), then
\[
 \Pr\left(\max_{k\le m}\sum_{j\le k}X_j\ge z\right)
           \le\exp\left(-\frac{z^2}{2\sum_{j\le m}d_j^2}\right)
\]
whenever the denominator is positive.
Indeed, stop at the first crossing and put subsequent increments equal to zero.
Conditional on the past, convexity bounds the exponential moment at \(t>0\) by
\(\cosh(td_j)\le\exp(t^2d_j^2/2)\), the last inequality following term by term.
Iterate, apply Markov's bound to the exponential, and set \(t=z/\sum d_j^2\).
Negating the increments gives the lower tail.
In particular, for indicators with conditional means at least \(p_j\) we can bound a shortfall from \(\sum p_j\) by taking \(d_j=1\) after centering at the actual conditional means.

For functions of independent choices we expose the choices successively and take conditional expectations.
If changing choice \(j\) changes the function by at most \(d_j\), coupling the remaining choices identically bounds the corresponding increment by \(d_j\).
For sampling without replacement, interchanging two possible next images couples the two completions, so a bound on the change under that interchange suffices.

\subsection{Equitable coloring}\label{sec:equitable}

\begin{lemma}[Hajnal--Szemerédi]\label{lem:equitable}
If \(\Delta(J)<k\), then \(J\) admits a proper \(k\)-coloring in which the class sizes differ by at most one.
Empty classes are allowed.
\end{lemma}
\begin{proof}
We follow the cut argument of DeBiasio.
It suffices to prove the result for order \(km\).
Indeed, we may add a disjoint clique on fewer than \(k\) vertices to reach a multiple of \(k\).
Its vertices then occupy distinct classes, so removing it preserves equity.

Induct on \(k\). The cases \(k=1\) and \(m\le1\) are immediate.
Among partitions into two nonempty sets \(A,B\), maximize
\[
                 m e_J(A,B)-|A||B|.
\]
For a side \(C\) and an independent set \(\varnothing\ne I\subsetneq C\) with
\(d_{J[C]}(v)\ge d\) for all \(v\in I\), moving \(I\) to the other side gains at least
\(|I|(2d-k+1)\) crossing edges.
The product of the side sizes changes by \(|I|(2|C|-km-|I|)\).
Maximality gives
\begin{equation}\label{eq:cutclass}
       |I|\le 2(|C|-md)-m.
\end{equation}
In particular, if \(|C|=am+x\) with \(0\le x<m\), applying this to a singleton of maximum internal degree gives \(\Delta(J[C])\le a\).
If \(a\ge1\) and \(2x\le m\), we have \(\Delta(J[C])<a\).
For singleton sides the conclusions hold directly.

Write \(|A|=am+x\), \(|B|=bm+y\), where \(0\le x\le y<m\).
If \(x=y=0\), apply induction to the two sides with \(a,b\) disjoint colors respectively.
Otherwise \(x+y=m\) and \(a+b=k-1\).
We will remove one independent class of size \(m\), meeting the two sides in \(x,y\) vertices respectively.
On \(A\) the degree bound is already strict if \(a>0\).
On \(B\) we must cover or meet the neighborhood of every vertex of internal degree \(b\).

Choose \(T\) maximal independent among the vertices of degree \(b\) in \(J[B]\).
If \(\varnothing\ne T\subsetneq B\), then \eqref{eq:cutclass} gives \(|T|\le2y-m\le y\).
The same bound \(|T|\le y\) holds if \(T=\varnothing\) or \(T=B\), since in the latter case \(b=0\).
Extend \(T\) to an independent \(y\)-set \(I_B\) in \(B\) greedily, using
\(|B|\ge (b+1)y\) and \(\Delta(J[B])\le b\).
Every \(t\in T\) has at most \(k-1-b=a\) neighbors in \(A\).
Thus \(|A\setminus N_J(T)|\ge |A|-ay=(a+1)x\), enough for an independent \(x\)-set \(I_A\) there.

In \(I_A\cup I_B\), all vertices of \(T\) are isolated.
If an edge remains it crosses the partition.
The \(m\) closed neighborhoods of the selected vertices then cover at most \(km-2\) vertices, since each endpoint is counted twice.
Pick an uncovered vertex and replace the endpoint on its side by that vertex.
This decreases the number of edges while preserving the side sizes, independence within each side and all previously isolated vertices.
Iteration yields the desired independent class containing \(T\).
Every degree-\(b\) vertex of \(J[B]\) belongs to \(T\) or has a neighbor in \(T\).
The remaining sides have sizes \(am,bm\), and each nonempty side has maximum degree strictly less than its allotted number of colors.
Induction on each nonempty side completes the coloring.
\end{proof}

\subsection{Bipartite matchings}\label{sec:hall}

\begin{lemma}[Hall]\label{lem:hall}
A bipartite graph with left side \(L\) has a matching covering \(L\) if and only if
\(|N(S)|\ge |S|\) for every \(S\subseteq L\).
If the sides have equal size \(b\), minimum degree at least \(b/2\) suffices for a perfect matching.
\end{lemma}
\begin{proof}
Necessity follows by counting mates.
If a maximum matching misses \(x\in L\), start at \(x\), following unmatched edges to the right and matched edges to the left.
Every reached right vertex is matched, since otherwise reversing an alternating path enlarges the matching.
The reached left set has as neighbors precisely the reached right set, whose mates are precisely the reached left vertices other than \(x\).
This contradicts the inequality.
For equal sides and the stated degree bound, each nonempty left set of size at most \(b/2\) has at least \(b/2\) neighbors.
A larger set meets the neighborhood of every right vertex.
\end{proof}

\subsection{A fixed point for the price map}\label{sec:brouwer}

\begin{lemma}[Brouwer]\label{lem:ball}
Every continuous self-map of the closed unit ball in a finite-dimensional Euclidean space has a fixed point.
\end{lemma}
\begin{proof}
The assertion is immediate in dimension zero.
Enclose the ball in a simplex of dimension \(d\) in the same space.
Precompose the given map with \(x\mapsto x/\max(1,\|x\|)\) to get a simplex self-map \(F\).
Any fixed point of \(F\) lies in the ball.

Apply repeated barycentric subdivision, coning each face's subdivided boundary to its barycenter.
The maximum diameter decreases by a factor at most \(d/(d+1)\) per round.
Indeed, vertices of a new simplex are barycenters of nested faces, and the larger average gives weight at least \(1/(d+1)\) to the smaller one.
Write \(x_i,F_i(x)\) for barycentric coordinates, indexed from \(0\) to \(d\).
Unless a vertex \(x\) is fixed, label it by an index \(i\) with \(x_i>F_i(x)\).
Both coordinate sums are one, so such a label exists, and \(x_i>0\) makes it a label of the smallest face containing \(x\).

The number of small simplices carrying all labels is odd.
For dimension zero this is immediate for any labeling obeying the face rule.
In positive dimension count incidences between small simplices and their facets carrying \(0,\ldots,d-1\).
Interior facets count twice. A boundary facet of this kind can only lie opposite \(d\), where induction gives an odd count.
Each simplex contributes once if fully labeled, twice if it has the first \(d\) labels and a repetition among them, and zero otherwise.
This proves the parity assertion.

Take a fully labeled simplex at every stage.
By compactness and the diameter bound, along a subsequence their vertices converge to a common point \(x\).
Continuity gives \(x_i\ge F_i(x)\) for every \(i\). Equality of the sums gives \(F(x)=x\).
\end{proof}

\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed the manuscript, and take full responsibility for its content. \mbox{AI assistants (Antigravity and Codex)} contributed to proof exploration, verification scripting, Lean 4 formalization, and manuscript preparation and editing.

\clearpage
\phantomsection


\addcontentsline{toc}{section}{References}

\begin{thebibliography}{99}
\small\raggedright\setlength{\itemsep}{2pt}
\bibitem{AB}
M. Aigner and S. Brandt,
\href{https://doi.org/10.1112/jlms/s2-48.1.39}{Embedding arbitrary graphs of maximum degree two},
\emph{J. London Math. Soc.} (2) \textbf{48} (1993), no.~1, 39--51.

\bibitem{BE}
B. Bollobás and S. E. Eldridge,
\href{https://doi.org/10.1016/0095-8956(78)90030-8}{Packings of graphs and applications to computational complexity},
\emph{J. Combin. Theory Ser. B} \textbf{25} (1978), no.~2, 105--124.

\bibitem{Brouwer}
L. E. J. Brouwer,
\href{https://doi.org/10.1007/BF01456931}{Über Abbildung von Mannigfaltigkeiten},
\emph{Math. Ann.} \textbf{71} (1911), no.~1, 97--115.

\bibitem{Cat74}
P. A. Catlin,
\href{https://doi.org/10.1016/0012-365X(74)90119-8}{Subgraphs of graphs, I},
\emph{Discrete Math.} \textbf{10} (1974), no.~2, 225--233.

\bibitem{Cat}
P. A. Catlin,
\emph{Embedding subgraphs and coloring graphs under extremal degree conditions},
Ph.D. thesis, Ohio State University, 1976.

\bibitem{CSS}
B. Csaba, A. Shokoufandeh and E. Szemerédi,
\href{https://doi.org/10.1007/s00493-003-0013-4}{Proof of a conjecture of Bollobás and Eldridge for graphs of maximum degree three},
\emph{Combinatorica} \textbf{23} (2003), no.~1, 35--72.

\bibitem{Davis}
C. Davis,
\href{https://itsdavis.com/solved-conjectures/results/bec-matched-triangle-factors/triangle-stability/}{Stability for the Bollobás--Eldridge--Catlin packing conjecture},
online research note, 14 December 2026.

\bibitem{DavisGrid}
C. Davis,
\href{https://itsdavis.com/solved-conjectures/results/bec-matched-triangle-factors/mixed-axis-grid-capacity/}{Bollobás--Eldridge--Catlin: a common grid criterion for opposite count offsets},
online research note, 13 December 2026.

\bibitem{DavisPairs}
C. Davis,
\href{https://itsdavis.com/solved-conjectures/results/bec-matched-triangle-factors/undersized-capacitated-pairs/}{Bollobás--Eldridge--Catlin: undersized grids by capacitated pair coloring},
online research note, 13 December 2026.

\bibitem{DB}
L. DeBiasio,
\href{https://arxiv.org/abs/2612.15724}{A shortcut to the Hajnal--Szemerédi theorem},
arXiv:2612.15724, submitted 9 December 2026.

\bibitem{GHH}
L. Gan, J. Han and J. Hu,
\href{https://doi.org/10.1137/25M1777670}{A parameterized algorithm for \(K_r\)-factors in graphs of high minimum degree},
\emph{SIAM J. Discrete Math.} \textbf{40} (2026), no.~4, 1667--1698. Published online 5 October 2026.

\bibitem{HS}
A. Hajnal and E. Szemerédi,
Proof of a conjecture of P. Erdős,
in \emph{Combinatorial Theory and its Applications, II},
Colloq. Math. Soc. János Bolyai \textbf{4}, North-Holland, Amsterdam, 1970, 601--623.

\bibitem{Hall}
P. Hall,
\href{https://doi.org/10.1112/jlms/s1-10.37.26}{On representatives of subsets},
\emph{J. London Math. Soc.} (1) \textbf{10} (1935), no.~1, 26--30.

\bibitem{KKZ}
D. Y. Kang, J. Kim and L.-M. Zhang,
\href{https://arxiv.org/abs/2612.33206}{Graph packing and fractional chromatic number},
arXiv:2612.33206, submitted 20 December 2026.

\bibitem{KKY}
H. Kaul, A. V. Kostochka and G. Yu,
\href{https://doi.org/10.1007/s00493-008-2278-0}{On a graph packing conjecture by Bollobás, Eldridge and Catlin},
\emph{Combinatorica} \textbf{28} (2008), no.~4, 469--485.

\bibitem{Survey}
H. A. Kierstead, A. V. Kostochka and G. Yu,
\href{https://doi.org/10.1017/CBO9781107325975.006}{Extremal graph packing problems: Ore-type versus Dirac-type},
in \emph{Surveys in Combinatorics 2009}, London Math. Soc. Lecture Note Ser. \textbf{365}, Cambridge University Press, 2009, 113--136.

\bibitem{KL}
J. Kim and H. Liu,
\href{https://arxiv.org/abs/2612.10346}{The Bollobás--Eldridge--Catlin conjecture holds asymptotically},
arXiv:2612.10346, submitted 7 December 2026.

\bibitem{KX}
J. Kim and Z. Xiang,
\href{https://arxiv.org/abs/2612.29071}{Prescribing color class sizes under an Ore-type degree condition},
arXiv:2612.29071, submitted 17 December 2026.

\bibitem{Kun}
G. Kun, announcement on graph packing,
\href{https://www.math.cmu.edu/math/acoseminars/fall2009.html}{ACO Seminar, Carnegie Mellon University, Fall 2009}.
See also the \href{https://archive.dimacs.rutgers.edu/archive/Events/2010/abstracts/kun.html}{DIMACS seminar abstract}.

\bibitem{LY}
J. Lin and H. Yang,
\href{https://arxiv.org/abs/2612.05794}{Packing sufficiently large graphs with one bounded maximum degree},
arXiv:2612.05794, submitted 3 December 2026.

\bibitem{SS}
N. Sauer and J. Spencer,
\href{https://doi.org/10.1016/0095-8956(78)90005-9}{Edge disjoint placement of graphs},
\emph{J. Combin. Theory Ser. B} \textbf{25} (1978), no.~3, 295--302.
\end{thebibliography}
\end{document}